\documentclass[11pt,letterpaper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.23in,textheight=9.02in,
  headheight=16pt,headsep=18pt,footskip=28pt,centering]{geometry}
\usepackage{xcolor,tikz,etoolbox,flafter}
\usetikzlibrary{arrows.meta,calc}
\definecolor{printblue}{HTML}{1B3348}
\definecolor{teal}{HTML}{12615F}
\definecolor{brown}{HTML}{8A491D}
\usepackage[bookmarksdepth=2,bookmarksnumbered=true,hypertexnames=false,
  hidelinks]{hyperref}
\hypersetup{pdftitle={Convex modulation of the bilinear Hilbert transform and vertical sections of Wigner distributions},
 pdfsubject={Maximal bilinear singular integrals and Weyl operators},pdfkeywords={bilinear Hilbert transform, convex modulation, Wigner distribution, Weyl quantization},pdfauthor={}}
\allowdisplaybreaks[1]
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip20\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@12\p@}{}{}
\renewcommand\section{\@startsection{section}{1}\z@
  {1.75\baselineskip plus .35\baselineskip minus .35\baselineskip}
  {.72\baselineskip}{\normalfont\large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}\z@
  {1.05\baselineskip plus .25\baselineskip minus .15\baselineskip}
  {.38\baselineskip}{\normalfont\bfseries\raggedright}}
\def\ps@preprint{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\normalfont\footnotesize\scshape
    Convex modulation and Wigner distributions\hfil
    \normalfont\footnotesize\itshape\rightmark\hskip1.5em\normalfont\small\thepage}%
 \let\@evenhead\@oddhead}
\makeatother
\newcommand{\shorthead}[1]{\markboth{#1}{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dyad}{\mathcal D}
\newcommand{\HH}{\mathcal H}
\newcommand{\opw}{\operatorname{Op}^{\mathrm w}}
\newcommand{\hs}{\mathrm{HS}}

\newcommand{\dmu}{\dd\omega(\xi)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textnormal{arXiv:#1}}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}
\newcommand{\id}[1]{\texttt{\small\detokenize{#1}}}

\title[Convex modulation and Wigner distributions]{Convex modulation of the bilinear Hilbert transform\\
and vertical sections of Wigner distributions}
\author{Tianchi Xiang}
\address{University of Electronic Science and Technology of China, Chengdu, China}
\newcommand{\AuthorEmail}{\detokenize{XiangMath@outlook.com}}

\email{\href{mailto:\AuthorEmail}{\AuthorEmail}}
\hypersetup{pdfauthor={\authors}}
\date{28 December 2026}
\subjclass[2020]{42B20, 42B25, 47G30}
\keywords{Bilinear Hilbert transform, maximal truncation, convexity, Wigner distribution, Weyl quantization}

\begin{document}
\begin{abstract}
We prove a maximal truncation estimate for the bilinear Hilbert transform
with frequencies in a variable interval centered on a fixed convex or
concave graph. Its width is determined by the local mass of the
distributional second derivative. Enlarging the interval by a factor
$L\ge1$ costs at most $C_{p,q}(1+\log L)$ for
$1<p,q<\infty$ and $1/\rho=1/p+1/q<3/2$.
The proof uses a localized square estimate in which the frequency and
both truncation endpoints may vary measurably with the midpoint.
As a consequence, integration of a cross-Wigner distribution along
the vertical sections of any planar convex set defines a uniformly
bounded map from $L^p\times L^{p'}$ to $L^1$.
We also give an independent proof of the unmodulated maximal estimates
by a weighted heat-flow argument on the lattice.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}\shorthead{Introduction}

Write $e(u)=\exp(2\pi\ii u)$. For $0<a<b<\infty$ and $\nu\in\R$ set
\begin{equation}\label{eq:cut}
 H_\nu^{a,b}(f,g)(y)=
 \int_{a<|t|<b}f(y-t)g(y+t)e(\nu t)\,\frac{\dd t}{t}.
\end{equation}
We ask how much the frequency in \eqref{eq:cut} may vary with
the midpoint $y$ while preserving the bounds for maximal truncations.
An affine choice $F(y)=cy+d$ can be removed exactly. Indeed, for
$P(x)=cx^2/4+dx/2$ one has $P(y+t)-P(y-t)=tF(y)$.
For a convex graph the corresponding identity holds only approximately,
on a scale that may vary substantially with $y$.

Let $F\colon\R\to\R$ be finite and convex or concave, and put
$\mu=|F''|$, the total variation of its distributional second derivative.
For nonaffine $F$ define
\begin{equation}\label{eq:crit}
 s_F(y)=\max\{s\in 2^\Z:s^2\mu([y-s,y+s])\le1\}.
\end{equation}
The closed interval includes atoms at its endpoints.
For affine $F$ put $s_F=\infty$ and $1/s_F=0$. Given $L\ge1$, define
\begin{equation}\label{eq:tube}
 \HH_{F,L}(f,g)(y)=
 \sup_{|\nu-F(y)|\le L/s_F(y)}
 \ \sup_{0<a<b<\infty}|H_\nu^{a,b}(f,g)(y)|.
\end{equation}

\begin{theorem}\label{th:sel}
Let $1<p,q<\infty$ and $1/\rho=1/p+1/q<3/2$. There exists a constant
$C_{p,q}$ such that for every graph $F$ as above, every $L\ge1$ and
all complex $f\in L^p(\R)$, $g\in L^q(\R)$,
\begin{equation}\label{eq:sel}
 \|\HH_{F,L}(f,g)\|_{L^\rho}
 \le C_{p,q}(1+\log L)\|f\|_{L^p}\|g\|_{L^q}.
\end{equation}
In particular, if $\lambda\colon\R\to\R$ is measurable and
$|\lambda-F|\le1/s_F$ almost everywhere, then
\begin{equation}\label{eq:main}
 \left\|\sup_{0<a<b<\infty}|H_{\lambda(\cdot)}^{a,b}(f,g)|\right\|_1
 \le C_{\rm sel}\|f\|_2\|g\|_2,\qquad C_{\rm sel}=C_{2,2}.
\end{equation}
\end{theorem}
In \eqref{eq:tube} we fix the graph before taking either supremum.
The constant is independent of its slopes and of the size and
distribution of its curvature. For $F(y)=\kappa y^2/2$, $\kappa>0$, the radius is
the largest dyadic number at most $(2\kappa)^{-1/3}$. For
$F(y)=\gamma|y|$, $\gamma>0$, the test in \eqref{eq:crit} becomes
$2\gamma s^2\one_{\{|y|\le s\}}\le1$. In the latter example the
ordinary second derivative vanishes almost everywhere, yet the corner
determines the frequency interval at every point.

A further pointwise supremum over $F$ would allow every frequency,
since constant graphs already suffice. The corresponding unrestricted
bilinear Hilbert--Carleson estimate with maximal truncations remains
conjectural. We make no assertion at the endpoint $\rho=2/3$.

\subsection{Vertical sections of Wigner distributions}
Write $\mathcal S(\R)$ for the Schwartz space and $p'=p/(p-1)$ for
the conjugate exponent of $1<p<\infty$. Our convention for the cross-Wigner
distribution is
\begin{equation}\label{eq:wigner}
 W(f,g)(y,\xi)=\int_\R f(y+u/2)\overline{g(y-u/2)}e(-u\xi)\dd u .
\end{equation}
For $K\subset\R^2$ write $K_y=\{\xi:(y,\xi)\in K\}$ and, initially
for Schwartz functions, set
\[
 S_K(f,g)(y)=\int_{K_y}W(f,g)(y,\xi)\dd\xi .
\]

\begin{theorem}\label{th:wig}
For every convex $K\subset\R^2$, $1<p<\infty$ and
$f,g\in\mathcal S(\R)$,
\begin{equation}\label{eq:wbound}
  \int_\R\left|\int_{K_y}W(f,g)(y,\xi)\dd\xi\right|\dd y
   \le \frac{C_{p',p}}{\pi}\|f\|_p\|g\|_{p'} .
\end{equation}
The map $S_K$ extends uniquely to a bounded sesquilinear map
$L^p(\R)\times L^{p'}(\R)\to L^1(\R)$. For $K$ of finite area
this extension is given by ordinary integration on the sections.
If $K_n$ are convex sets of finite area with $\one_{K_n}\to\one_K$
almost everywhere, then $S_{K_n}(f,g)\to S_K(f,g)$ in $L^1$
for every pair of inputs in these spaces.
\end{theorem}
For $p=2$ the constant is $C_{\rm sel}/\pi$. The placement of the
absolute value in \eqref{eq:wbound} allows an arbitrary bounded
measurable multiplier in the midpoint. Equivalently, in the Weyl
convention of Section~\ref{sec:wigner},
\[
 \|\opw(h(y)\one_K(y,\xi))\|_{L^p\to L^p}
 \le \frac{C_{p',p}}{\pi}\,\|h\|_\infty .
\]
No regularity of $h$ is required.

\subsection{Earlier work and method of proof}
Lacey and Thiele \cite{LT97,LT99} proved the bounds for the bilinear
Hilbert transform in the range $\rho>2/3$. Lacey
\cite[Theorems~1.1 and~1.5]{Lacey} treated the positive bilinear
maximal function and the supremum over both truncation endpoints.
In the unmodulated case a single increment in the variation estimate
of Zeng and Fan \cite[Theorem~1.1]{ZF} also controls the signed
maximal truncation. Recent preprints address the critical line
$\rho=2/3$ in weak type \cite{DP,Hu} and the full open range
$\rho>1/2$ for the principal value \cite{AGbht,CYYZ} and for
positive maximal averages \cite{AGmax}. The distinction between
a principal value and a pointwise supremum over signed truncations
matters here. We use the latter estimate only for $\rho>2/3$.

For a fixed polynomial phase, Christ, Li, Tao and Thiele
\cite[Theorem~2.6]{CLTT} proved a bilinear analogue of the
oscillatory singular integral theorem of Ricci and Stein \cite{RS}.
Taking $P(y,t)=2\pi t F(y)$ gives the principal-value bound for
polynomial $F$, with a constant allowed to depend on the degree
and no convexity assumption. For convex or concave polynomials
Theorem~\ref{th:sel} is uniform in the degree and allows both
truncation endpoints and the frequency within the window to vary
with the midpoint.

Benea, Bernicot, Lie and Vitturi
\cite[Theorem~1.2 and Section~1.4, item~2]{BBLV} treat maximal
modulation by positive powers of the lag other than $1$ and $2$
and single out the linear resonance as an open problem.
In \eqref{eq:cut} the phase is linear in the lag. Curvature enters
through the dependence of the central frequency on the midpoint.

The concentration problem of Flandrin \cite{Flandrin} concerns
the integral of $W(f,f)$ over a region of phase space. Flandrin's
Gaussian extremizer for a centered disc extends to centered balls
in higher dimensions by Lieb and Ostrover \cite[Theorem~1]{LO}.
Delourme, Duyckaerts and Lerner \cite[Theorem~1.2]{DDL} disproved
the upper bound $\|f\|_2^2$ for a square. Lerner proved an
$O(\sqrt N)$ operator norm bound for convex polygons with $N$
sides and asked for a uniform upper spectral bound over bounded
convex sets \cite[Theorem~7.3.2 and Conjecture~8.4.2]{Lerner}.
In the plane, Bennett, Guti\'errez, Nakamura and Oliveira
\cite[Theorem~10.1]{BGNO} proved the upper bound
$C_\varepsilon |K|^\varepsilon\|f\|_2^2$ for every $\varepsilon>0$.
Their duality argument also gives a bound for the modulus with an
arbitrarily small area loss. They observed in
\cite[Remark~10.6]{BGNO} that an unrestricted maximal modulation
estimate for the principal value would imply a uniform scalar bound.

Trapasso \cite[Theorem~1.1 and Corollary~4.9]{Trapasso} obtained a
uniform two-sided scalar bound and unweighted $L^p$ Weyl estimates
for $1<p<\infty$. His graph estimate
\cite[Proposition~3.5 and Corollary~4.9(1)]{Trapasso} is uniform
in a spatially constant truncation parameter. As explained in
\cite[Section~5]{Trapasso}, the order of integration and taking
the modulus is essential. For Schwartz inputs, Theorem~\ref{th:wig}
controls
\[
 \int_\R |S_K(f,g)(y)|\dd y
 =\sup_{\|h\|_\infty\le1}\left|\int_\R h(y)S_K(f,g)(y)\dd y\right|.
\]
The scalar form corresponds to $h=1$. Our proof shares with
\cite{Trapasso} the use of curvature measure, conjugation by a
primitive and almost orthogonality. The graph estimate needed for
\eqref{eq:tube} allows the frequency within the prescribed interval
and both truncation endpoints to depend measurably on the midpoint.

The proof of Theorem~\ref{th:sel} separates three ranges of $|t|$.
Below $s_F(y)/L$ a primitive of $F/2$ removes the modulation up to
an error controlled by a positive average. Between $s_F(y)/L$ and
$Ls_F(y)$ there are $O(1+\log L)$ dyadic annuli.
For the longer lags we prove a summable estimate even when the
frequency and the interval are chosen separately on each annulus.
The key step in Section~\ref{sec:product} is to square a product kernel
locally in a variable in which all these choices are fixed. Convexity
then supplies a bound in terms of the amount of curvature to one side
of a midpoint. Integrating that bound in the order of the midpoints
yields decay in the ratio of the two radii.
Section~\ref{sec:sum} completes the summation and the interpolation.
Section~\ref{sec:wigner} derives Theorem~\ref{th:wig} by evaluating
the Fourier integral of an interval.

For completeness we give a separate proof of the unmodulated estimates.
Section~\ref{sec:interpolation} reduces them to an estimate on a
single large subset of a finite output set. That subset must work
simultaneously for every truncation profile.
Sections~\ref{sec:heat} and~\ref{sec:local} estimate a determinant
of three heat packets whose third row may vary with time.
Sections~\ref{sec:weighted} and~\ref{sec:static} exploit the sizes
of the three supports when the coefficients are fixed.
Section~\ref{sec:moving} combines the two bounds on translated grids.
In Section~\ref{sec:gauss} the integral of the determinant recovers
the signed sums and the positive averages. This proof is independent
of the modulated estimates.

We use Lebesgue measure on Euclidean spaces and counting measure on
$\Z$. We write $\dyad=2^\Z$, and $cI$ for the interval concentric with
$I$ of length $c|I|$. The notation $A\lesssim B$ means $A\le CB$ for
an absolute constant. Subscripts indicate additional dependence.
For $0<\rho<1$ we use $\|u\|_\rho=(\int |u|^\rho)^{1/\rho}$.
All logarithms are natural unless a base is indicated.
\section{Reduction to a sum over long lags}\label{sec:small}
\shorthead{The curvature scale}
\subsection{The unmodulated estimates}

Write
\[
 \mathcal A(f,g)(y)=\sup_{b>0}\frac1{2b}\int_{-b}^b |f(y-t)g(y+t)|\dd t,
 \qquad \mathcal H_0^*(f,g)(y)=\sup_{0<a<b}|H_0^{a,b}(f,g)(y)|.
\]

\begin{proposition}[Unmodulated maximal estimates]\label{pr:line}
For $1<p,q<\infty$ and $1/\rho=1/p+1/q<3/2$,
\begin{equation}\label{eq:lacey}
 \|\mathcal A(f,g)+\mathcal H_0^*(f,g)\|_\rho
       \lesssim_{p,q}\|f\|_p\|g\|_q .
\end{equation}
\end{proposition}
The signed estimate follows by applying \cite[Theorem~1.5]{Lacey} to the principal-value kernel $1/t$ with
parameter $-1$, interchanging the inputs. The positive estimate for
$\rho\le1$ is \cite[Theorem~1.1]{Lacey}. For $\rho>1$ one can choose
conjugate exponents $a_0<p$, $b_0<q$. H\"older's inequality bounds the
average by the product of the scalar maximal functions of
$|f|^{a_0},|g|^{b_0}$ raised to the powers $1/a_0,1/b_0$, respectively.
The scalar maximal theorem and a second application of H\"older's
inequality then give the desired bound. The two estimates combine
by subadditivity of the $\min(1,\rho)$-th power of the quasi-norm.
We give an independent proof of Proposition~\ref{pr:line}
in Sections~\ref{sec:interpolation}--\ref{sec:gauss}.

We first fix a common set of midpoints on which all the integrals
in the supremum are defined.

\begin{lemma}[Absolute integrability on a common set]\label{le:cuts}
For locally integrable inputs the lag product $f(y-t)g(y+t)$ is locally
integrable in $t$ for almost every $y$. At each such $y$ the integrals
in \eqref{eq:cut} converge absolutely for every $0<a<b$ and $\nu\in\R$,
and are continuous in these three parameters.
\end{lemma}
\begin{proof}
Use Borel representatives. On the square $[-D,D]^2$ the linear map
$(y,t)\mapsto(y-t,y+t)$ has Jacobian of absolute value two. Hence
\[
 \int_{-D}^D\int_{-D}^D |f(y-t)g(y+t)|\dd t\dd y
 \le \tfrac12\|f\|_{L^1([-2D,2D])}\|g\|_{L^1([-2D,2D])}.
\]
Take $D$ through the positive integers, then apply dominated convergence
on any fixed compact set of parameters with $a$ bounded below by a
positive number. The indicators of the intervals converge off the four
boundary points of the limiting cut.
\end{proof}

Applied to a difference of two products, the square estimate gives
local $L^1(\dd y\,\dd t)$ convergence when both inputs converge locally in
$L^1$. Passing to a subsequence whose errors on the first $n$ squares
are at most $2^{-n}$ gives local $L^1(\dd t)$ convergence at almost every
$y$ by Tonelli. We use this argument when extending inequalities from
simple or smooth inputs.

\subsection{The curvature scale and conjugation}

The scale in \eqref{eq:crit} is a centered version of the curvature
test used in \cite[Sections~3.3 and~4.1]{Trapasso}. There one selects
maximal dyadic intervals $I$ satisfying $|I|^2\mu(3I)\le1$.
Here we test closed intervals centered at each midpoint. This allows
us to prescribe the frequency window pointwise, including at corners.

By complex conjugation it is enough to treat convex $F$, since replacing
$(F,f,g)$ by $(-F,\overline f,\overline g)$ preserves the maximal
function. The right derivative $p_F=F'_+$ is nondecreasing and
right-continuous. For $a<b$ we have
\[
 F(b)-F(a)=\int_a^b p_F(u)\dd u,\quad
 \mu((a,b])=p_F(b)-p_F(a),\qquad
 \mu([a,b])=p_F(b)-F'_-(a).
\]
Indeed, a finite convex function is locally absolutely continuous, so
the first identity follows by integrating its almost everywhere
derivative. Distributional differentiation of $p_F$ gives its
Stieltjes measure. The last formula uses the left limit at $a$.

If $F$ is nonaffine, this locally finite measure has positive mass on
some bounded interval. At any center $y$ the nondecreasing function
$u\mapsto u^2\mu([y-u,y+u])$ tends to zero at zero and to infinity at
infinity. Hence $s=s_F(y)$ exists, and on the dyadic grid is characterized
by
\begin{equation}\label{eq:tests}
 \mu([y-s,y+s])\le s^{-2},\qquad
 \mu([y-2s,y+2s])>1/(4s^2).
\end{equation}
For each $s$ these are Borel tests by the formula for a closed interval.
Thus $s_F$ is Borel. In \eqref{eq:tube} one may now use rational
$a,b$ and take $\nu=F(y)+uL/s_F(y)$ with
$u\in[-1,1]\cap\mathbb Q$. This countable description proves
measurability, including the case $s_F=\infty$.

Define
\[
 P(x)=\tfrac12\int_0^x F(u)\dd u,\qquad
 f_-(x)=f(x)e(-P(x)),\qquad g_+(x)=g(x)e(P(x)).
\]
In the affine case $P(y+t)-P(y-t)=tF(y)$ for every $t$, so
$\HH_{F,L}(f,g)=\mathcal H_0^*(f_-,g_+)$ and \eqref{eq:lacey}
proves \eqref{eq:sel}. We henceforth assume that
$F$ is nonaffine. Increasing $L$ to the next dyadic number changes
$1+\log L$ by at most an absolute factor, so take $L\in\dyad$, $L\ge1$.

\begin{lemma}\label{le:primitive}
At any $y$ where $f(y-t)g(y+t)$ is locally integrable in $t$, let $s=s_F(y)$ and $|\nu-F(y)|\le L/s$. Uniformly for
$0<a<b\le s/L$,
\[
 |H_\nu^{a,b}(f,g)(y)-H_0^{a,b}(f_-,g_+)(y)|
 \le 6\pi\,\mathcal A(f,g)(y).
\]
\end{lemma}
\begin{proof}
Choose a supporting slope $m$ of $F$ at $y$. Every one-sided slope on
$[y-s,y+s]$ differs from $m$ by at most $s^{-2}$ by \eqref{eq:tests}.
Integration along the segment from $y$ to $u$ gives
$0\le F(u)-F(y)-m(u-y)\le |u-y|/s^2$ on the window. Integrating
symmetrically cancels the linear term. In either orientation,
\[
 |P(y+t)-P(y-t)-t\nu|
 \le \frac{|t|^2}{2s^2}+\frac{L|t|}{s}
 \le \frac{3L|t|}{2s}\quad (|t|\le s/L).
\]
Use $|e(v)-e(w)|\le2\pi|v-w|$, cancel $|t|$ against the denominator
and enlarge the integral to $|t|\le s/L$.
\end{proof}

In the intermediate region $s/L<|t|<Ls$ there are $2\log_2 L$
dyadic annuli. On any part of $r<|t|<2r$ the integral is bounded
in modulus by $4\mathcal A(f,g)(y)$. Thus all the cuts below $Ls$ are controlled
by $\mathcal H_0^*(f_-,g_+)+C(1+\log L)\mathcal A(f,g)$. This is the only source of the
logarithm in \eqref{eq:sel}. Figure~\ref{fig:scales} shows the decomposition.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[printblue!7] (0,0) rectangle (4.6,1.04);
\fill[brown!9] (4.6,0) rectangle (9,1.04);
\fill[teal!9] (9,0) rectangle (14,1.04);
\draw[printblue,->] (0,0)--(14.35,0) node[right] {$|t|$};
\foreach \xx/\tt in {0/0,4.6/{s/L},9/{Ls},11.5/{2Ls},14/{4Ls}}{
\draw[printblue] (\xx,.07)--(\xx,-.10) node[below] {$\tt$};}
\foreach \xx in {4.6,9,11.5,14}{\draw[printblue!60,densely dashed] (\xx,0)--(\xx,1.04);}
\node[printblue] at (2.3,.54) {Primitive comparison};
\node[brown] at (6.8,.54) {Positive averages};
\node[teal] at (10.25,.54) {$M=1$};
\node[teal] at (12.75,.54) {$M=2$};
\node[printblue] at (2.3,1.39) {$O(1)$};
\node[brown] at (6.8,1.39) {$2\log_2 L$ annuli};
\node[teal] at (11.5,1.39) {Summable in $M$};
\end{tikzpicture}
\caption{The three estimates at a midpoint with $s=s_F(y)$. Widths are schematic. When $L=1$ the middle interval is empty.}\label{fig:scales}
\end{figure}

\subsection{The sum over long lags}

Set $d(y)=Ls_F(y)$. For $r\in\dyad$ let $\mathcal I_r$ consist of open
intervals contained in one of $(r,2r)$ and $(-2r,-r)$, together with
the empty interval. Define
\begin{equation}\label{eq:shell}
 A_r(f,g)(y)=
 \sup_{\substack{|\nu-F(y)|\le L/s_F(y)\\ I\in\mathcal I_r}}
 \left|\int_I f(y-t)g(y+t)e(\nu t)\,\frac{\dd t}{t}\right|.
\end{equation}
Rational endpoints and rational frequency offsets suffice. In particular,
a finite list of choices can be maximized measurably by taking the
first maximizer. A sharp annular cut intersects the two signed halves
in at most two such intervals.

\begin{proposition}[Summable large radii]\label{pr:tail}
For the exponents of Theorem~\ref{th:sel} there exists $\delta_{p,q}>0$
such that, for every integer $m\ge0$,
\begin{equation}\label{eq:tail}
 \left\|\sum_{\substack{r\in\dyad\\r\ge2^m d(\cdot)}} A_r(f,g)\right\|_\rho
 \lesssim_{p,q} 2^{-m\delta_{p,q}}\|f\|_p\|g\|_q .
\end{equation}
One can take $\delta_{2,2}=1/4$. The constant is independent of the dyadic number $L\ge1$.
\end{proposition}
The absolute value in \eqref{eq:shell} is taken after integration on
one interval. Both that interval and its frequency may be chosen
afresh on every annulus. It suffices to estimate, for $M\in\dyad$,
$M\ge1$, the contribution at $r=M d(y)$. There is exactly one such
radius at each point. Sections~\ref{sec:product} and~\ref{sec:sum}
give an estimate with decay in $M$. Since $s_F$ is dyadic, rounding
$L$ up to a dyadic number leaves the set of radii in \eqref{eq:tail}
unchanged and can only increase the supremum in \eqref{eq:shell}.
\section{Almost orthogonality from the curvature measure}\label{sec:product}
\shorthead{Product estimates}

In \cite[Sections~4.3--4.4]{Trapasso} the curvature between two
cells controls their interaction. For \eqref{eq:tube} the truncation and the
frequency may vary even at midpoints with the same curvature scale.
We therefore estimate products of the following kernels.

Fix $M\in\dyad$, $M\ge1$. Write $Y_d=\{y:d(y)=d\}$.
For each radius $r$ let $w_r$ be a complex Borel function with
$|w_r|\le\one_{Y_{r/M}}$. Choose Borel interval endpoints defining
$I_r(y)\in\mathcal I_r$ and Borel frequencies $\lambda_r(y)$ such that
\[
 |\lambda_r(y)-F(y)|\le L/s_F(y) \quad(y\in Y_{r/M}).
\]
Exceptional values can be reset to $F(y)$. There is no relation between
the choices at different radii. For real $x,z$ define the kernel
\begin{equation}\label{eq:kernel}
 T_r(x,z)=w_r(y)\one_{I_r(y)}(t)\frac{e(t\lambda_r(y))}{t},
 \qquad y=\frac{x+z}2,\quad t=\frac{z-x}2 ,
\end{equation}
with value zero at $t=0$. We use the same letter for the operator
$T_rg(x)=\int T_r(x,z)g(z)\dd z$. The kernel is bounded in modulus
by $r^{-1}\one_{\{|z-x|\le4r\}}$, so both absolute row and column
integrals are at most eight. Schur's test gives boundedness on $L^2$.
The adjoint has the same form, with $I_r$ replaced by $-I_r$ and
$w_r$ by $-\overline{w_r}$. Since $\dd y\,\dd t=\tfrac12\dd x\,\dd z$,
\begin{equation}\label{eq:bilinear}
 \int_\R w_r(y)\int_{I_r(y)} f(y-t)g(y+t)e(t\lambda_r(y))
            \,\frac{\dd t}{t}\dd y
   =\frac12\int_\R f(x)T_rg(x)\dd x .
\end{equation}
The identity is absolutely convergent for $L^2$ inputs by the same
kernel majorant.

\begin{proposition}[Uniform product bounds]\label{pr:product}
For all the preceding choices,
\begin{align}
 \|T_r\|_{2\to2}&\lesssim M^{-1/4},\label{eq:diag}\\
 \|T_rT_R^*\|_{2\to2}+\|T_r^*T_R\|_{2\to2}
 &\lesssim M^{-3/4}(r/R)^{1/4}\qquad(R\ge256r).\label{eq:cross}
\end{align}
\end{proposition}

\subsection{A localized square estimate}
The difficulty in estimating the products is that the coefficients
and the two interval endpoints are merely measurable. We parametrize
the two output variables by $x$ and $x+2k$. After a change of
integration variable the midpoints are $y$ and $y+k$. Squaring
locally in $x$ then holds the rough coefficients fixed.

Assume $r\le R$ and set $d=r/M$, $D=R/M$. Let $K=T_rT_R^*$,
with its kernel given by integrating $T_r(x,z)\overline{T_R(x',z)}$
in $z$. This formula follows by Fubini on bounded compactly supported
test functions and extends by density. Write $x'=x+2k$, $z=2y-x$.
The two midpoints are $y,y+k$ and the two lags are $y-x,y-x-k$.
Define
\begin{align*}
 E_k&=Y_d\cap(Y_D-k), & F_k(y)&=F(y+k)-F(y),\\
 G_k(y)&=\lambda_R(y+k)-\lambda_r(y),&
 J_y&=(y-I_r(y))\cap(y-k-I_R(y+k)).
\end{align*}
Here $y-I=\{y-u:u\in I\}$, and $J_y$ depends also on $k$.
At scale $d$ the frequency error and the lower bound for the curvature mass both carry a factor $L^2$.
\begin{align}
 |G_k(y)-F_k(y)|&\le L^2/d+L^2/D\le2L^2/d
                       &&(y\in E_k),\label{eq:rough}\\
 \mu([y-2d,y+2d])&> L^2/(4d^2)
                       &&(y\in Y_d).\label{eq:mass}
\end{align}
The second follows from \eqref{eq:tests} at $s_F(y)=d/L\le d$.

Define
\begin{align*}
 \mathfrak a_k(y)&=w_r(y)\overline{w_R(y+k)}
          e\big(y\lambda_r(y)-(y-k)\lambda_R(y+k)\big),\\
 \Phi_y(x)&=\frac{rR}{(y-x)(y-x-k)}\qquad (x\in J_y).
\end{align*}
Then direct substitution gives
\begin{equation}\label{eq:product}
 K(x,x+2k)=\frac{2}{rR}
   \int_{E_k} \mathfrak a_k(y)e(xG_k(y))\one_{J_y}(x)\Phi_y(x)\dd y .
\end{equation}
We extend the last product by zero off $J_y$. Also $|\mathfrak a_k(y)|\le1$.
For fixed $y,k$ all the endpoint information in the $x$ integral is
encoded by a single interval. This feature allows us to integrate by
parts without differentiating any of the choices.

\begin{lemma}[The localized square]\label{le:square}
For an interval $U$ of length $R$ put
\[
 \mathcal J_k(y)=\int_{E_k\cap[y-4r,y+4r]}
       \frac{\dd v}{1+r|G_k(y)-G_k(v)|}.
\]
Then
\begin{equation}\label{eq:square}
 \int_U|K(x,x+2k)|^2\dd x
 \lesssim\frac1{rR^2}\int_{E_k\cap 5U} \mathcal J_k(y)\dd y .
\end{equation}
The kernel vanishes unless $|k|\le4R$. If $R\ge256r$ it also
vanishes unless $|k|\ge R/2$.
\end{lemma}
\begin{proof}
On expanding the square, the variables $y,v$ leave
$x\in U\cap J_y\cap J_v$. A nonempty intersection implies
$|x-y|,|x-v|\le2r$, hence $y\in5U$ and $|y-v|\le4r$. All integrations
are now over bounded sets, with bounded integrands for fixed radii.
The intersection is an interval of length at most $r$. For $x$ in
its interior we have
\[
 |\Phi_y(x)|\le1,\qquad
 |\Phi_y'(x)|\le 1/r+1/R\le2/r,
\]
and the same inequalities hold for $\Phi_v$. With
$\omega=G_k(y)-G_k(v)$ and $P=\Phi_y\overline{\Phi_v}$ on this interval
$(a,b)$, the endpoint values are understood from within. If $\omega\ne0$,
\[
 2\pi\ii\omega\int_a^b P(x)e(x\omega)\dd x
 =[P(x)e(x\omega)]_a^b-\int_a^b P'(x)e(x\omega)\dd x .
\]
The right side has modulus at most $2+4(b-a)/r\le6$. Combining with
the bound $r$ for the integral, valid also at $\omega=0$, gives
$Cr/(1+r|\omega|)$. Multiplication by $4/(rR)^2$ proves
\eqref{eq:square}. Finally the lag restrictions give
$|k|\le2r+2R$ and $|k|\ge R-2r$.
\end{proof}

Integrating Lemma~\ref{le:square} with $x'=x+2k$ gives the
Hilbert--Schmidt estimate
\begin{equation}\label{eq:hs}
 \|\one_U K\|_{\hs}^2
 =2\int_{\mathcal K}\int_U|K(x,x+2k)|^2\dd x\dd k
 \lesssim\frac1{rR^2}\int_{\mathcal K}\int_{E_k\cap5U}\mathcal J_k(y)\dd y\dd k,
\end{equation}
where $\mathcal K=\{|k|\le4R\}$, further restricted to
$|k|\ge R/2$ if $R\ge256r$. Partition the line into half-open intervals
$U_j$ of length $R$. Since $|x'-x|\le8R$ on the kernel support,
$\one_{U_j}K h=\one_{U_j}K(\one_{17U_j}h)$ almost everywhere. Hence
\begin{equation}\label{eq:localglobal}
 \|K h\|_2^2\le
 \sup_{|U|=R}\|\one_U K\|_{\hs}^2\sum_j\|\one_{17U_j}h\|_2^2
 \le18\sup_{|U|=R}\|\one_U K\|_{\hs}^2\|h\|_2^2 .
\end{equation}
This step is needed because the full product need not be Hilbert--Schmidt.

\subsection{Increments of the phase}\label{sec:geometry}

For $k\ge0$ and $a\le b$, absolute continuity gives
\begin{equation}\label{eq:inc}
 F_k(b)-F_k(a)
 =\int_a^b(p_F(u+k)-p_F(u))\dd u
 =\int_a^b\mu((u,u+k])\dd u .
\end{equation}
Thus $F_k$ is nondecreasing. We will use \eqref{eq:rough} only at
the two points being compared. In particular, no monotonicity of $G_k$
is required. To handle $k<0$, replace $F(y),\lambda_r(y),\lambda_R(y)$
by $F(-y),\lambda_r(-y),\lambda_R(-y)$. The reflected measure gives
the same radii at reflected centers, and the increment with step $-k$
at $-y$ is the original increment with step $k$ at $y$.
Consequently estimates for positive $k$ apply with $U$ reflected as well.

We first show that
\begin{equation}\label{eq:two}
 \mathcal J_k(y)\lesssim d\qquad(y\in E_k,\ |k|\ge64d).
\end{equation}
Assume $k\ge64d$ and take $a,b\in E_k$ with $b-a\ge64d$. For
$b-48d\le u\le b-3d$ the interval $(u,u+k]$ contains $[b-2d,b+2d]$.
This entire range of $u$ is in $[a,b]$. By \eqref{eq:mass} and
\eqref{eq:inc},
\[
 F_k(b)-F_k(a)\ge \frac{45L^2}{4d},\qquad
 |G_k(b)-G_k(a)|\ge \left(\frac{45}{4}-4\right)\frac{L^2}{d}.
\]
In the integral defining $\mathcal J_k(y)$, the part $|v-y|<64d$ has length
at most $128d$. On the complement the preceding bound with
$\{a,b\}=\{y,v\}$ gives a contribution at most $8r/(1+r/d)\le8d$.
This proves \eqref{eq:two}.

\begin{proof}[Proof of \eqref{eq:diag}]
Take $R=r$ in \eqref{eq:hs}. For $|k|<64d$ use $\mathcal J_k(y)\le8r$.
Elsewhere apply \eqref{eq:two}. Since $|5U|=5r$, the two contributions
give
\[
 \|\one_U T_r T_r^*\|_{\hs}^2
 \lesssim r^{-3}\big(d\cdot r\cdot r+r\cdot r\cdot d\big)
 \lesssim M^{-1}.
\]
In \eqref{eq:localglobal} this yields $\|T_r T_r^*\|_{2\to2}
\lesssim M^{-1/2}$. Now use $\|T_r\|_{2\to2}^2=\|T_rT_r^*\|_{2\to2}$.
\end{proof}

\subsection{Curvature to the right of a center}
Suppose $R\ge256r$ and $k\ge R/2$. In particular $k\ge64d$.
The estimate \eqref{eq:two} suffices when few centers occur in $5U$.
To exploit a large number of centers let
\[
 \Lambda(y)=\frac{d^2}{L^2}\mu([y+4d,y+R/4]).
\]
For $x\in[y-d,y+d]$
the interval $(x,x+k]$ contains $[y+4d,y+R/4]$. On integrating
\eqref{eq:inc} along the part of the segment from $y$ to $v$ closest to
$y$ and using nonnegativity on the rest, we get
\begin{equation}\label{eq:grow}
 |F_k(v)-F_k(y)|\ge\frac{L^2 \Lambda(y)}{d^2}\min\{|v-y|,d\}.
\end{equation}

\begin{lemma}[An averaged bound]\label{le:order}
If $R\ge256r$, $|k|\ge R/2$ and $|U|=R$, then
\begin{equation}\label{eq:order}
 \int_{E_k\cap5U} \mathcal J_k(y)\dd y \lesssim d^{3/2} R^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Take $k>0$ by reflection. We first claim that
\begin{equation}\label{eq:pk}
 \mathcal J_k(y)\lesssim \frac{d}{\sqrt{1+\Lambda(y)}}\qquad(y\in E_k).
\end{equation}
For $\Lambda(y)\le64$ this follows from \eqref{eq:two}. Otherwise write
$\Lambda=\Lambda(y)$. When $v\in E_k$ and $|v-y|\ge d/\sqrt \Lambda$, \eqref{eq:grow}
and the two errors from \eqref{eq:rough} give
\[
 |G_k(v)-G_k(y)|\ge(\sqrt \Lambda-4)L^2/d\ge\sqrt \Lambda/(2d).
\]
Hence $\mathcal J_k(y)\le2d/\sqrt \Lambda+8r/(1+r\sqrt \Lambda/(2d))$,
proving the claim.

Partition $5U$ into forty intervals of length $R/8$. On one such
interval $J$ set $E=J\cap E_k$ and let
\[
 m(y)=|E\cap[y,\infty)|.
\]
We show that $m(y)\le6d+16d\Lambda(y)$ for $y\in E$. Indeed, if
$v\in E$, $v\ge y+6d$, then
\[
 [v-2d,v+2d]\subset[y+4d,y+R/4],
\]
since $v-y\le R/8$ and $2d\le R/8$. For $E_y=E\cap[y+6d,\infty)$,
\eqref{eq:mass} and Tonelli's theorem imply
\begin{align*}
 \frac{L^2}{4d^2}|E_y|
 &\le \int_{E_y}\mu([v-2d,v+2d])\dd v\\
 &=\int_{[y+4d,y+R/4]}|E_y\cap[z-2d,z+2d]|\dd\mu(z)\\
 &\le4d\,\mu([y+4d,y+R/4]).
\end{align*}
Adding the possible length $6d$ proves the assertion.

It follows from \eqref{eq:pk} that $\mathcal J_k(y)\lesssim d^{3/2}/\sqrt{d+m(y)}$
on $E$. The function $m$ is absolutely continuous on $J$ with
$m'=-\one_E$ almost everywhere. Thus
\[
 \int_E\frac{\dd y}{\sqrt{d+m(y)}}
   =2\big(\sqrt{d+|E|}-\sqrt d\big)\le2\sqrt{|E|}.
\]
This identity also covers a disconnected $E$. Summing over the forty
intervals proves \eqref{eq:order}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:cross}]
For $R\ge256r$, every contributing $k$ satisfies $R/2\le|k|\le4R$.
Substitute \eqref{eq:order} into \eqref{eq:hs} to obtain
\[
 \|\one_U T_rT_R^*\|_{\hs}^2
 \lesssim\frac{R\,d^{3/2}R^{1/2}}{rR^2}
 = M^{-3/2}(r/R)^{1/2}.
\]
Equation~\eqref{eq:localglobal} and a square root give the first
product estimate. Applying it to the two adjoints gives the second
one, completing Proposition~\ref{pr:product}.
\end{proof}
\section{Summation and interpolation}\label{sec:sum}
\shorthead{Summation and interpolation}
\subsection{The estimate at a fixed ratio}
We apply the Cotlar--Stein lemma (Lemma~\ref{le:cotlar} in
Appendix~\ref{app:finite}) to Proposition~\ref{pr:product}.

Index $T_r$ by $j=\log_2 r$. For $|j-l|<8$ use \eqref{eq:diag}
twice. Otherwise use \eqref{eq:cross}, taking adjoints if necessary.
Since $M\ge1$, an admissible sequence is
$\gamma(h)=CM^{-1/4}2^{-|h|/8}$ for a large absolute $C$.
Consequently, for every finite $\mathcal R\subset\dyad$,
\begin{equation}\label{eq:sumT}
 \left\|\sum_{r\in\mathcal R} T_r\right\|_{2\to2}\lesssim M^{-1/4}.
\end{equation}

For fixed choices of intervals and frequencies define the bilinear map
\begin{equation}\label{eq:lin}
 B_M(f,g)(y)=\sum_{r\in\mathcal R}\one_{Y_{r/M}}(y)
   \int_{I_r(y)} f(y-t)g(y+t)e(t\lambda_r(y))\,\frac{\dd t}t .
\end{equation}
At most one summand occurs for each $y$. Testing against any Borel
function of modulus at most one, restricted in turn to the sets
$Y_{r/M}$, gives the weights of \eqref{eq:bilinear}. By
\eqref{eq:sumT} and Cauchy--Schwarz, and by taking absolute values
in a single annulus, respectively, we obtain
\begin{equation}\label{eq:dec}
 \|B_M(f,g)\|_1\lesssim M^{-1/4}\|f\|_2\|g\|_2,\qquad
 |B_M(f,g)|\le4\mathcal A(f,g).
\end{equation}
Both bounds are uniform in the interval endpoints and frequencies.

\subsection{Interpolation by finite characters}
We interpolate the two bounds in \eqref{eq:dec} using a finite
Fourier sum. The proof works also for $\rho<1$ because it uses
H\"older's inequality on positive powers of the output.

Fix the choices in \eqref{eq:lin} and write $B=B_M$. Let $D$ denote
the $L^2\times L^2\to L^1$ bound and $C=4$ the constant in the
positive majorant. For a small $a>0$ define
\[
 \frac1{p_0}=\frac{1+a}p-\frac a2,\qquad
 \frac1{q_0}=\frac{1+a}q-\frac a2,\qquad
 \frac1{\rho_0}=\frac{1+a}{\rho}-a.
\]

Choose $a$ so that $1<p_0,q_0<\infty$ and
$1/\rho_0=1/p_0+1/q_0<3/2$. This is possible by openness of the range.
For $z\ne0$ put $\ell_p(z)=\lceil\log_2(|z|^{p/2-1})\rceil$
and set $\ell_p(0)=0$. Use the same convention for $q$.

First take simple inputs of finite support measure. Label each
pair $(z,w)\in\operatorname{ran} f\times\operatorname{ran} g$ by
$n_{z,w}=\ell_p(z)+\ell_q(w)$. Choose an integer $N\ge1$ larger
than the difference between the largest and smallest labels.
For $0\le\omega<N$ put $\chi_\omega(k)=e(\omega k/N)$ and define
\[
 f_{\mathrm{lo}}(x)=|f(x)|2^{-a\ell_p(f(x))},\qquad
 f_\omega(x)=f(x)2^{\ell_p(f(x))}\chi_\omega(\ell_p(f(x))).
\]

Define $g_{\mathrm{lo}},g_\omega$ analogously.
The choice of the ceiling gives
\[
 |f_{\mathrm{lo}}|\le |f|^{p/p_0},\qquad |f_\omega|\le2|f|^{p/2}.
\]

For a fixed $y$, let $b_{z,w}$ be the contribution to $B(f,g)(y)$
from the set of $t$ for which $(f(y-t),g(y+t))=(z,w)$. Apply
Lemma~\ref{le:characters} to these numbers and their labels.
In the notation of that lemma the two quantities are
\begin{align*}
 X(y)&=\sum_{z,w}|b_{z,w}|2^{-a n_{z,w}}
        \le C\mathcal A(f_{\mathrm{lo}},g_{\mathrm{lo}})(y),\\
 Y(y)&=\frac1N\sum_{\omega=0}^{N-1}
       \left|\sum_{z,w} b_{z,w}2^{n_{z,w}}\chi_\omega(n_{z,w})\right|
       =\frac1N\sum_{\omega=0}^{N-1}|B(f_\omega,g_\omega)(y)|.
\end{align*}
Here we used the triangle inequality inside each level set for $X$
and multiplicativity of the characters for $Y$. Thus
$|B(f,g)|\le (2^a+2)X^{1-\theta}Y^\theta$, where
$\theta=a/(1+a)$. Let $A_0$ be the bound for $\mathcal A$ at the
auxiliary triple in \eqref{eq:lacey}.

The preceding estimates imply
\[
 \|X\|_{\rho_0}\le CA_0\|f\|_p^{p/p_0}\|g\|_q^{q/q_0},
 \qquad
 \|Y\|_1\le 4D\|f\|_p^{p/2}\|g\|_q^{q/2}.
\]
Raise the pointwise bound for $|B(f,g)|$ to the power $\rho$. The weights
$(1-\theta)\rho/\rho_0$ and $\theta\rho$ are positive and sum to one.
H\"older's inequality therefore gives
\[
 \|B(f,g)\|_\rho\le
 (2^a+2)(CA_0)^{1-\theta}(4D)^\theta\|f\|_p\|g\|_q.
\]
Indeed, $(1-\theta)p/p_0+\theta p/2=1$ and the same identity holds
for $q$. Thus the bound is homogeneous of degree one in each input.
Apply this estimate to \eqref{eq:dec}, with $D\lesssim M^{-1/4}$ and $C=4$.
For every fixed choice of the linearization we have
\begin{equation}\label{eq:decayp}
 \|B_M(f,g)\|_\rho\lesssim_{p,q}M^{-\theta/4}\|f\|_p\|g\|_q .
\end{equation}
For general inputs take compactly supported simple approximants. The
argument after Lemma~\ref{le:cuts} gives a single subsequence on which
the chosen integrals converge almost everywhere, since $\mathcal R$ is
finite and each interval stays away from zero. Fatou's lemma proves
\eqref{eq:decayp}. For $p=q=2$ the first estimate in \eqref{eq:dec} allows $\theta=1$.

\subsection{Maximization and convergence}

\begin{proof}[Proof of Proposition~\ref{pr:tail}]
For each $r\in\mathcal R$, maximize over a finite list in
\eqref{eq:shell}. Disjointness of $Y_{r/M}$ makes the sum of these
restricted maxima on their respective sets equal to $|B_M(f,g)|$ for
measurable choices in \eqref{eq:lin}. The bound \eqref{eq:decayp} is
independent of the lists and of $\mathcal R$. Increasing the lists and
the finite sets of radii gives
\[
 \big\|y\mapsto A_{M d(y)}(f,g)(y)\big\|_\rho
 \lesssim_{p,q} M^{-\theta/4}\|f\|_p\|g\|_q
\]
by monotone convergence. Sum over $M=2^j$, $j\ge m$, using the triangle
inequality raised to the power $\min(1,\rho)$, that is,
$\|\sum_j u_j\|_\rho^{\min(1,\rho)}
 \le\sum_j\|u_j\|_\rho^{\min(1,\rho)}$.
This proves \eqref{eq:tail} with $\delta_{p,q}=\theta/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sel}]
For nonaffine convex $F$ and dyadic $L\ge1$, split any cut at the radii
$s_F(y)/L$ and $Ls_F(y)$. Lemma~\ref{le:primitive}, the intermediate
annuli and \eqref{eq:shell} give
\[
 \HH_{F,L}(f,g)
 \le \mathcal H_0^*(f_-,g_+)+C(1+\log L)\mathcal A(f,g)
       +2\sum_{r\ge d(\cdot),\,r\in\dyad}A_r(f,g).
\]
Use \eqref{eq:lacey}, Proposition~\ref{pr:tail} with $m=0$ and invariance
of the input norms under the conjugations. The affine case, reduction
to dyadic $L$, and reflection of the sign of $F$ were dealt with in
Section~\ref{sec:small}. Taking $p=q=2$, $L=1$ proves \eqref{eq:main}.
\end{proof}

\begin{corollary}[Convergence of the truncations]\label{cor:pv}
Under the hypotheses of Theorem~\ref{th:sel}, fix a measurable
$\lambda$ with $|\lambda-F|\le L/s_F$ almost everywhere. Then
$H_{\lambda(\cdot)}^{a,b}(f,g)$ has a limit almost everywhere and in
$L^\rho$ as $a\downarrow0$ and $b\uparrow\infty$.
\end{corollary}
\begin{proof}
For smooth compactly supported inputs, subtract $f(y)g(y)$ from the
modulated numerator near zero. The subtracted term integrates to zero
on symmetric cuts and the remainder is $O_y(|t|)$. For each $y$
the numerator also vanishes for sufficiently large $|t|$.
For a general pair define the oscillation at $y$ by
\[
 \lim_{n\to\infty}\
 \sup_{\substack{0<a,a'<1/n\\ b,b'>n}}
 |H_{\lambda(y)}^{a,b}(f,g)(y)-H_{\lambda(y)}^{a',b'}(f,g)(y)|.
\]
This decreasing limit is measurable since rational endpoints suffice.
For any smooth compactly supported pair $u,v$ the oscillation is at most
$2\HH_{F,L}(f-u,g)+2\HH_{F,L}(u,g-v)$ almost everywhere.
By approximation and \eqref{eq:sel} it is zero almost everywhere.
Dominated convergence applied to the $\rho$-th power of the error,
bounded by $(2\HH_{F,L}(f,g))^\rho$, proves the norm assertion.
\end{proof}
\section{Vertical integrals and Weyl operators}\label{sec:wigner}\shorthead{Wigner distributions}
Let $1<p<\infty$, $f\in L^p$ and $g\in L^{p'}$. We write
$C_p^{\rm W}=C_{p',p}/\pi$ and take the pairing to be linear in its
first argument.

\subsection{Integration over an interval}

The interval reduction appears in \cite[Remark~10.6]{BGNO} and,
in terms of graph operators, in \cite[Lemma~3.4]{Trapasso}.
We keep the midpoint fixed and use the same truncation at the two
frequency endpoints.

For each $y$ put $q_y(t)=f(y+t)\overline{g(y-t)}$. We have
\[
 \int_\R |q_y(t)|\dd t\le\|f\|_p\|g\|_{p'},\qquad
 W(f,g)(y,\xi)=2\int_\R q_y(t)e(-2t\xi)\dd t .
\]
In particular \eqref{eq:wigner} defines a bounded measurable function
with $\|W(f,g)\|_\infty\le2\|f\|_p\|g\|_{p'}$. For finite $a\le b$,
Fubini's theorem and the identity
\begin{equation}\label{eq:segment}
 2\int_a^b e(-2t\xi)\dd\xi
   =\frac{e(-2at)-e(-2bt)}{2\pi\ii t}\qquad(t\ne0)
\end{equation}
evaluate the integral over $[a,b]$. The right side extends continuously
to $2(b-a)$ at zero, and its modulus is bounded by $2(b-a)$.
Thus, for $n\ge2$ and $U_c^n(y)=H_{-2c}^{1/n,n}(\overline g,f)(y)$,
dominated convergence gives
\begin{equation}\label{eq:both}
 \int_a^b W(f,g)(y,\xi)\dd\xi
   =\lim_{n\to\infty}\frac{U_a^n(y)-U_b^n(y)}{2\pi\ii}.
\end{equation}
The two terms use identical truncations. Integrability at zero follows
from their difference, so the formula needs no separate principal values. Figure~\ref{fig:sign}
illustrates the two frequencies for a convex set.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}
\draw[->,thin] (-.35,0)--(6.25,0) node[below] {$y$};
\draw[->,thin] (0,-.14)--(0,3.28) node[left] {$\xi$};
\fill[teal!7] (.45,1.32) .. controls (1.62,3.55) and (4.31,3.45) .. (5.78,1.9)
 .. controls (4.31,.72) and (1.62,.25) .. (.45,1.32);
\draw[teal,thick] (.45,1.32) .. controls (1.62,3.55) and (4.31,3.45) .. (5.78,1.9)
 coordinate[pos=.55] (up);
\draw[printblue,thick] (.45,1.32) .. controls (1.62,.25) and (4.31,.72) .. (5.78,1.9)
 coordinate[pos=.55] (low);
\draw[densely dashed] (up |- 0,0) node[below] {$y_0$} -- (low);
\draw[brown,line width=1.4pt] (low)--(up);
\fill[brown] (up) circle (1.55pt) node[below left=1pt] {$b(y_0)$};
\fill[brown] (low) circle (1.55pt) node[above left=1pt] {$a(y_0)$};
\node[printblue] at (1.23,1.52) {$K$};
\node[teal] at (4.48,3.13) {$b$ concave};
\node[printblue] at (4.67,.6) {$a$ convex};
\end{scope}
\begin{scope}[shift={(7.3,0)}]
\draw[->,thin] (-.35,3.42)--(6.25,3.42) node[above] {$y$};
\draw[->,thin] (0,-.16)--(0,3.75) node[above] {$\nu$};
\draw[teal,thick] (.45,2.1) .. controls (1.62,-.13) and (4.31,-.03) .. (5.78,1.52)
 coordinate[pos=.55] (bphase);
\draw[printblue,thick] (.45,2.1) .. controls (1.62,3.17) and (4.31,2.7) .. (5.78,1.52)
 coordinate[pos=.55] (aphase);
\draw[brown,densely dashed] (bphase)--(aphase);
\fill[brown] (aphase) circle (1.55pt);
\draw[densely dashed] (aphase)--(aphase |- 0,3.42) node[above] {$y_0$};
\fill[brown] (bphase) circle (1.55pt);
\node[printblue,fill=white,inner sep=1pt] at (3,3.09) {$-2a$ concave};
\node[teal] at (3,.04) {$-2b$ convex};
\end{scope}
\end{tikzpicture}
\caption{A vertical interval and the two frequencies in \eqref{eq:both}.
Multiplication by $-2$ reverses the order and convexity of its boundaries.
The right panel uses half the vertical scale of the left panel.}\label{fig:sign}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:wig}]
First suppose $K$ is compact and has positive area. Its projection
onto the $y$-axis is a closed interval $[c,d]$, and its vertical
sections over the interior are closed intervals $[a(y),b(y)]$.
A convex combination of two points on the lower boundary lies in
$K$, hence above the lower boundary at the interpolated abscissa.
This proves convexity of $a$. Using the upper boundary gives concavity
of $b$. The two frequencies in \eqref{eq:both} are therefore the
concave function $-2a$ and the convex function $-2b$.

Fix $J=[c',d']\subset(c,d)$ with $c'<d'$. A finite convex function on
$(c,d)$ extends from $J$ to a finite convex function on $\R$ by
continuing along a supporting line at each endpoint of $J$. Indeed the
left slope is at most every secant slope in $J$, and the right slope
is at least every such slope. The slopes across the junctions are
weighted averages of the slopes of the constituent segments, so the
secant criterion for convexity holds on the line. Apply the construction
to $a$ and $-b$, then multiply by the required constants. Neither
endpoint of the original projection needs a finite supporting slope.

By \eqref{eq:both} the absolute value of the section over $J$ is bounded
by $1/(2\pi)$ times the sum of the two maximal truncations with these
extended frequencies and inputs $\overline g,f$. Applying
Theorem~\ref{th:sel} with exponents $p',p$ bounds its integral over $J$
by $C_p^{\rm W}\|f\|_p\|g\|_{p'}$. Exhaust $(c,d)$ by such intervals and
use monotone convergence. The two endpoints have measure zero. This
proves the section estimate for compact convex sets of positive area.
For zero area it follows from Fubini's theorem.

We use the completion of Lebesgue measure. A convex set of empty
interior in the plane lies in a line, unless it is empty. A convex set
of nonempty interior agrees almost everywhere with its closure.
Indeed, contractions of its closure toward an interior point by any
factor less than one lie in the interior, by convexity and the presence
of an open ball there. For bounded sets compare their areas as the
factor tends to one. For unbounded sets apply the bounded argument
after intersection with successively larger closed squares containing
the ball. We can therefore use a closed representative, with agreement
of the sections almost everywhere by Fubini.

For Schwartz $f,g$, the distribution $W(f,g)$ is Schwartz by the
linear substitution in \eqref{eq:wigner} and partial Fourier
transformation. Intersecting the closed representative with
$[-n,n]^2$ gives compact convex sets $K_n$ and yields the section estimate on $K$ because
\begin{equation}\label{eq:sectionconv}
 \|S_{K_n}(f,g)-S_K(f,g)\|_1
 \le\iint_{\R^2}|\one_{K_n}-\one_K|\,|W(f,g)|\dd y\dd\xi
 \longrightarrow0 .
\end{equation}
The convergence holds for any approximating sequence in the theorem
on this dense class.

The uniform estimate extends $S_K$ uniquely to $L^p\times L^{p'}$.
In detail, for Schwartz data $f,g,u,v$ one has
\begin{equation}\label{eq:stability}
 \|S_K(f,g)-S_K(u,v)\|_1
 \le C_p^{\rm W}\big(\|f-u\|_p\|g\|_{p'}+\|u\|_p\|g-v\|_{p'}\big).
\end{equation}
Thus approximating sequences are Cauchy in the target, with the
same limit for every choice of approximation. On a set of finite
area, the uniform bound for the Wigner distribution gives the same
continuity estimate for ordinary integration with constant $2|K|$.
This identifies the extension there. Finally, apply \eqref{eq:stability}
to $K_n$ and $K$ with one common Schwartz approximation, use
\eqref{eq:sectionconv} on that approximation and then send its error
to zero. This proves the claimed $L^1$ convergence.
\end{proof}

Integrating $S_K(f,g)$ in $y$ gives the associated scalar form.
For sets of infinite area this specifies a limit independent of the
chosen convex exhaustion. It agrees with the ordinary integral whenever
$W(f,g)$ is absolutely integrable on $K$, by using nested intersections
in \eqref{eq:sectionconv}. For general inputs we make no assertion of
absolute integrability over an infinite-area set. For $p=2$,
\cite[Section~5]{Trapasso} gives the scalar limit along convex
exhaustions and an example of failure of absolute integrability on
a half-plane. Theorem~\ref{th:wig} gives convergence in $L^1$ of
the section functions themselves for all $1<p<\infty$.

\subsection{Midpoint weights and perturbations of the boundary}
For a bounded measurable symbol $a$ define its Weyl form on Schwartz
inputs by
\[
 \langle\opw(a)f,g\rangle=\iint_{\R^2} a(y,\xi) W(f,g)(y,\xi)\dd y\dd\xi .
\]
For smooth compactly supported $a$, substitution of $z=y+u/2$ and
$x=y-u/2$ gives the kernel
$\int a((x+z)/2,\xi)e((x-z)\xi)\dd\xi$ acting on $f(z)$ at $x$.

\begin{corollary}\label{cor:weyl}
For every convex $K$, $h\in L^\infty(\R)$ and $1<p<\infty$,
\[
 \|\opw(h(y)\one_K)\|_{L^p\to L^p}\le C_p^{\rm W}\|h\|_\infty .
\]
If $0\le a\le A$ is measurable and $\{a>u\}$ agrees almost everywhere
with a convex set for almost every $u\in(0,A)$, then
$\|\opw(h(y)a)\|_{L^p\to L^p}\le A C_p^{\rm W}\|h\|_\infty$.
\end{corollary}
\begin{proof}
Pair $h$ with $S_K(f,g)$ and use $L^p$ duality. Conversely the supremum
over $|h|\le1$ is precisely the section norm, by choosing the complex
sign of the conjugate section. For the second assertion apply the first
to $a=\int_0^A\one_{\{a>u\}}\dd u$ by Fubini on Schwartz inputs, then
use density. The unweighted superposition argument is also used in
\cite[Corollaries~1.2 and~4.9(3)]{Trapasso}.
\end{proof}

\begin{corollary}[Perturbed sections]\label{cor:band}
Let $J\subset\R$ be measurable, $L\ge1$, and let $a\le b$ be finite
measurable functions on $J$. Suppose that for each of the two
functions $c=a,b$ there exists a finite convex or concave $F_c$ on
$\R$ such that
\[
 |-2c(y)-F_c(y)|\le L/s_{F_c}(y)\quad\text{for almost every }y\in J .
\]

Then, for $1<p<\infty$, $f\in L^p$ and $g\in L^{p'}$,
\[
 \int_J\left|\int_{a(y)}^{b(y)} W(f,g)(y,\xi)\dd\xi\right|\dd y
 \le C_p^{\rm W}(1+\log L)\|f\|_p\|g\|_{p'} .
\]
\end{corollary}
\begin{proof}
Extend the two frequencies $-2c$ to the complement of $J$ by $F_c$.
Take the modulus of the difference in \eqref{eq:both} and apply
Theorem~\ref{th:sel} to the two terms with inputs $\overline g,f$.
The factor $1/(2\pi)$ from each term gives the constant stated above.
\end{proof}

\section{A discrete reduction for the unmodulated estimates}\label{sec:interpolation}
\shorthead{Reduction to the lattice}

We turn to the independent proof of Proposition~\ref{pr:line}.
Its main ingredient is a restricted estimate on the lattice in which
one subset of the output set works for both maximal functions and
for all choices of the two inputs.

For complex sequences $u,v$ on $\Z$ we use the signed maximal
truncation and the positive maximal average
\begin{align*}
 \mathsf S(u,v)(j)&=
   \sup_{1\le r\le d}\left|
   \sum_{r\le |k|\le d}\frac{u(j-k)v(j+k)}{k}\right|,\\
 \mathsf P(u,v)(j)&=
   \sup_{d\ge1}\frac{1}{2d+1}\sum_{|k|\le d}|u(j-k)v(j+k)|.
\end{align*}
Both radii $r,d$ range over positive integers. Put
$\mathsf T=\mathsf S+\mathsf P$.

The strong bounds in Proposition~\ref{pr:lattice} below are due to
Berkson, Blasco, Carro and Gillespie
\cite[Theorems~1.4 and~1.5]{BBCG}. To compare the truncations, put
\[
 D_d(j)=\sum_{0<|k|\le d}\frac{u(j-k)v(j+k)}{k},
 \qquad D_0(j)=0.
\]
Since the annular sum is $D_d-D_{r-1}$, we have
$\sup_{d\ge1}|D_d|\le\mathsf S(u,v)\le2\sup_{d\ge1}|D_d|$.
After interchanging inputs, their two operators are this prefix
maximum and $\mathsf P$. They transfer estimates from the line to
the lattice. We proceed in the opposite direction, starting from the
following restricted estimate.

\begin{theorem}[A common set for the two maximal functions]\label{th:sharp}
Let $0<a,b<1/2$ and $a+b<3/4$. For finite nonempty sets
$E_1,E_2,E_3\subset\Z$ of sizes $A,B,H$, respectively, there exists
$Z\subseteq E_3$ with $2|Z|\ge H$ such that, for every
$|u|\le\one_{E_1}$ and $|v|\le\one_{E_2}$,
\begin{equation}\label{eq:restricted}
 \sum_{j\in Z}\mathsf T(u,v)(j)
 \lesssim_{a,b}X,\qquad X=A^{2a}B^{2b}H^{1-2a-2b}.
\end{equation}
The sets may overlap.
\end{theorem}
If $2a+2b\le1$, the known strong bounds with $p=1/(2a)$ and
$q=1/(2b)$ give \eqref{eq:restricted} with $Z=E_3$ by H\"older's
inequality. If $2a+2b>1$, applying Chebyshev's inequality to a
fixed pair of inputs produces a large set that may depend on that
pair. In Theorem~\ref{th:sharp} the set is chosen before the inputs.

We first prove that Theorem~\ref{th:sharp} implies
Proposition~\ref{pr:line}. The proof of the theorem occupies
Sections~\ref{sec:heat}--\ref{sec:gauss}.

\subsection{Restricted estimates at four nearby exponents}

Write
\[
 \alpha=\frac1p,\qquad \beta=\frac1q,\qquad
 \frac1\rho=\alpha+\beta,\qquad
 0<\alpha,\beta<1,\qquad \alpha+\beta<\frac32 .
\]
The issue when $\rho<1$ is that the power of the third cardinality
in that theorem is negative. We use the cardinality of a level set
to estimate the decreasing rearrangement of the output. All norm
inequalities used in the summation will then have exponents greater
than one.

Each summand of $\mathsf T$ is
subadditive and absolutely homogeneous in each input. In particular,
for finite decompositions $u=\sum_k u_k$ and $v=\sum_l v_l$ we have
\begin{equation}\label{eq:subadd}
 \mathsf T(u,v)(j)\le \sum_{k,l}\mathsf T(u_k,v_l)(j).
\end{equation}
For finitely supported inputs the output has finite support, since
a nonzero term requires $2j$ to belong to the sum of the two supports.

For definiteness take
\[
 \zeta=\tfrac14\min\{\alpha,\beta,1-\alpha,1-\beta,
                         \tfrac32-\alpha-\beta\}>0 .
\]
The sum of the coordinates increases by at most $2\zeta$. Hence all four points
\[
 (\alpha',\beta')=(\alpha+\sigma,\beta+\tau),\qquad
 \sigma,\tau\in\{-\zeta,\zeta\},
\]
belong to the same open range as $(\alpha,\beta)$. At each point
Theorem~\ref{th:sharp} applies with $a=\alpha'/2$ and $b=\beta'/2$.
Let $C_0$ be twice the largest of the four constants, increased to at
least one. If $|u|\le \one_{E_1}$ and $|v|\le \one_{E_2}$ with
$|E_1|=A$ and $|E_2|=B$, then for every $\lambda>0$,
\begin{equation}\label{eq:weak}
 \lambda\,\big|\{j\in\Z\mid \mathsf T(u,v)(j)>\lambda\}\big|^{\alpha'+\beta'}
 \le C_0 A^{\alpha'}B^{\beta'} .
\end{equation}
Indeed, if the level set has cardinality $H>0$, use it as $E_3$ in
the theorem. The sum over the resulting $Z$ is at least $\lambda H/2$,
while the theorem gives at most
$(C_0/2)A^{\alpha'}B^{\beta'}H^{1-\alpha'-\beta'}$.
Division proves \eqref{eq:weak}. Empty sets give the inequality
directly.

In particular, given any real number $m>0$, outside a set of at most
$m$ indices we have
\begin{equation}\label{eq:budget}
 \mathsf T(u,v)\le C_0\left(\frac A m\right)^{\alpha'}
                         \left(\frac B m\right)^{\beta'}.
\end{equation}
For $m<1$ the exceptional set is empty. We will use very small values
of $m$ for the pairs of input blocks far from the output rank.

\subsection{Summation by rank}

\begin{proposition}[Strong bounds on the lattice]\label{pr:lattice}
For the exponents of Proposition~\ref{pr:line} and complex sequences $u\in\ell^p(\Z)$,
$v\in\ell^q(\Z)$,
\begin{equation}\label{eq:lattice}
 \left(\sum_{j\in\Z}\mathsf T(u,v)(j)^\rho\right)^{1/\rho}
 \le D_{p,q}\|u\|_{\ell^p}\|v\|_{\ell^q}.
\end{equation}
\end{proposition}
\begin{proof}
First suppose the inputs have finite support. List the nonzero values
of $|u|$ in decreasing order, with repetitions, and continue the list
by zeros. Denote the value of rank $n\ge1$ by $u^*(n)$. Break ties
arbitrarily when assigning ranks to sites. Let $u_k$ be the restriction
of the original complex sequence to sites of ranks
$2^k\le n<2^{k+1}$, for $k\ge0$. Use the same convention for $v_l$.
Set
\[
 U_k=2^{k\alpha}u^*(2^k),\qquad V_l=2^{l\beta}v^*(2^l).
\]
Then $|\operatorname{supp} u_k|\le 2^k$ and
$\|u_k\|_\infty\le 2^{-k\alpha}U_k$, and likewise for $v_l$.
For $k\ge1$ the preceding block gives
\[
 U_k^p=2^k u^*(2^k)^p
 \le 2\sum_{n=2^{k-1}}^{2^k-1}u^*(n)^p.
\]
Including the first rank separately yields
\begin{equation}\label{eq:rankmass}
 \sum_{k\ge0}U_k^p\le3\|u\|_{\ell^p}^p,\qquad
 \sum_{l\ge0}V_l^q\le3\|v\|_{\ell^q}^q.
\end{equation}

Fix an output rank $H=2^j$, $j\ge0$. Choose $\omega>0$ and $0<c<1$
depending only on the exponents such that
\[
 \omega(\alpha+\beta+2\zeta)\le \frac{\zeta}{2},
 \qquad c\left(\sum_{n\in\Z}2^{-\omega|n|}\right)^2\le\frac12 .
\]
For the pair $(k,l)$ take
\[
 D_{kl}=|k-j|+|l-j|,\qquad m_{kl}=cH\,2^{-\omega D_{kl}} .
\]
The sum of all $m_{kl}$ is at most $H/2$. For this pair choose the
signs of the corner so that
\[
 \sigma(k-j)=-\zeta|k-j|,\qquad
 \tau(l-j)=-\zeta|l-j|.
\]
Either choice is valid when the corresponding difference vanishes.
Divide each nonzero input block by its height bound, apply
\eqref{eq:budget} with $m=m_{kl}$, and restore the heights.
For all but at most $m_{kl}$ indices the resulting estimate is
\begin{align*}
 \mathsf T(u_k,v_l)
 &\le C_0\,2^{-k\alpha-l\beta}U_k V_l
   \left(\frac{2^k}{m_{kl}}\right)^{\alpha+\sigma}
   \left(\frac{2^l}{m_{kl}}\right)^{\beta+\tau}\\
 &\le C_1 H^{-1/\rho}U_k V_l
    2^{\sigma(k-j)+\tau(l-j)+
        \omega D_{kl}(\alpha+\beta+\sigma+\tau)}\\
 &\le C_1 H^{-1/\rho}U_k V_l\, 2^{-\zeta D_{kl}/2},
\end{align*}
where $C_1=C_0 c^{-(\alpha+\beta+2\zeta)}$. A zero block contributes
nothing and needs no exceptional indices.

Extend $U,V$ by zero to negative indices and put
$K(n)=2^{-\zeta|n|/2}$ for $n\in\Z$. Outside the union of
the exceptional sets, \eqref{eq:subadd} gives
\[
 \mathsf T(u,v)\le C_1 H^{-1/\rho}(K*U)(j)(K*V)(j).
\]
This union contains strictly fewer than $H$ sites. Consequently, if
$w^*$ denotes the decreasing rearrangement of $\mathsf T(u,v)$, then
\begin{equation}\label{eq:outrank}
 2^{j/\rho}w^*(2^j)\le C_1(K*U)(j)(K*V)(j).
\end{equation}
The exceptional sets may depend on $j$, since the conclusion only
concerns the value of one rank.

Monotonicity on each rank block and \eqref{eq:outrank} imply
\begin{align*}
 \sum_{n\ge1} w^*(n)^\rho
 &\le \sum_{j\ge0}2^j w^*(2^j)^\rho\\
 &\le C_1^\rho\sum_{j\ge0}(K*U)(j)^\rho (K*V)(j)^\rho\\
 &\le C_1^\rho\|K*U\|_{\ell^p}^{\rho}\|K*V\|_{\ell^q}^{\rho}.
\end{align*}
The last step is H\"older's inequality with conjugate exponents
$p/\rho,q/\rho>1$. Young's inequality bounds the two convolution
norms by $\|K\|_{\ell^1}\|U\|_{\ell^p}$ and
$\|K\|_{\ell^1}\|V\|_{\ell^q}$, respectively. By
\eqref{eq:rankmass} we can take
$D_{p,q}=C_1\,3^{1/p+1/q}\|K\|_{\ell^1}^2$
in \eqref{eq:lattice}.
In particular, subadditivity was used pointwise before taking powers.
The argument applies unchanged for $2/3<\rho<1$.

For general sequences restrict both inputs to $[-N,N]$. At each fixed
site, every fixed signed sum and every fixed positive average agree
with their unrestricted values for all sufficiently large $N$. Taking
one radius pair and one averaging radius at a time, adding the two
quantities and then taking the supremum gives
\[
 \mathsf T(u,v)(j)\le
 \liminf_{N\to\infty}
 \mathsf T(u\one_{[-N,N]},v\one_{[-N,N]})(j).
\]
Fatou's lemma applied to the $\rho$-th powers proves the claim.
\end{proof}

\subsection{Sampling and approximation}
\begin{proof}[Proof of Proposition~\ref{pr:line} from Theorem~\ref{th:sharp}]
Take first $f,g\in C_c^\infty(\R)$ and $h=1/N$ with
$N$ a positive integer. Define
\[
 u_h(j)=f(hj),\qquad v_h(j)=g(hj),\qquad
 F_h(y)=\mathsf T(u_h,v_h)(\lfloor y/h\rfloor).
\]
The mesh cells have length $h$. By Proposition~\ref{pr:lattice}
and $\rho/p+\rho/q=1$,
\begin{align}
 \int_{\R}F_h(y)^\rho\dd y
 &= h\sum_{j\in\Z}\mathsf T(u_h,v_h)(j)^\rho \notag\\
 &\le D_{p,q}^\rho
 \left(h\sum_j |f(hj)|^p\right)^{\rho/p}
 \left(h\sum_j |g(hj)|^q\right)^{\rho/q}.
 \label{eq:mesh}
\end{align}
The right side converges to
$D_{p,q}^\rho\|f\|_p^\rho\|g\|_q^\rho$ by Riemann integration.

Fix $y\in\R$ and write $j_h=\lfloor y/h\rfloor$,
$y_h=hj_h$ and $P_x(t)=f(x-t)g(x+t)$. For $0<a<b$ set
\[
 r_h=\lfloor a/h\rfloor+1,\qquad d_h=\lceil b/h\rceil-1.
\]
These indices satisfy $1\le r_h\le d_h$ for all sufficiently small $h$.
The signed expression for this pair of cuts is exactly
\begin{equation}\label{eq:cutmesh}
 \sum_{r_h\le |k|\le d_h}\frac{u_h(j_h-k)v_h(j_h+k)}{k}
 = h\sum_{a<|kh|<b}\frac{P_{y_h}(kh)}{kh}.
\end{equation}
For any $s>0$, put $m_h=\lfloor s/h\rfloor$, which is eventually at
least one. The positive average at radius $m_h$ equals
\begin{equation}\label{eq:avgmesh}
 \frac{1}{2m_h+1}\sum_{|k|\le m_h}|P_{y_h}(kh)|
 =\frac{h\sum_{|kh|\le s}|P_{y_h}(kh)|}{h(2m_h+1)} .
\end{equation}
The denominator on the right tends to $2s$.

To justify the moving centers, let $\omega_f(h)$ and $\omega_g(h)$
be the uniform moduli of continuity of the two inputs. Then
\[
 \sup_t |P_{y_h}(t)-P_y(t)|
 \le \|g\|_\infty\omega_f(h)+\|f\|_\infty\omega_g(h)
 =\varepsilon_h\longrightarrow0 .
\]
Replacing $y_h$ by $y$ costs at most $(2b+h)\varepsilon_h/a$ in
\eqref{eq:cutmesh} and at most $\varepsilon_h$ in
\eqref{eq:avgmesh}. The remaining sums are Riemann sums on fixed
bounded intervals, with at most finitely many discontinuities from the
cutoffs. Their limits are $H_0^{a,b}(f,g)(y)$ and the average of
$|P_y|$ over $[-s,s]$, respectively.

The sum of the modulus of \eqref{eq:cutmesh} and
\eqref{eq:avgmesh} is bounded by $F_h(y)$. Thus for every fixed
triple of endpoints,
\[
 |H_0^{a,b}(f,g)(y)|+\frac1{2s}\int_{-s}^s|P_y(t)|\dd t
 \le \liminf_{N\to\infty} F_{1/N}(y).
\]
The two suprema on the left are independent. Taking the supremum
over rational triples gives their sum, since the integrals are
continuous in the positive endpoints. This also proves measurability
by countable approximation. Fatou's lemma and \eqref{eq:mesh} give
\eqref{eq:lacey} for the smooth pair.

Finally, take smooth compactly supported pairs $(f_n,g_n)$ converging
to $(f,g)$ in $L^p\times L^q$. By the argument after
Lemma~\ref{le:cuts} a subsequence satisfies
\[
 \int_{-D}^D|f_n(y-t)g_n(y+t)-f(y-t)g(y+t)|\dd t\longrightarrow0
\]
for almost every $y$ and every positive integer $D$.
For $D>\max(b,s)$ the errors in the signed integral and in the average
are at most $1/a$ and $1/(2s)$ times this integral, respectively.
Thus on the same set of full measure all fixed cuts and averages
converge. Taking the two suprema and applying Fatou's lemma to the
$\rho$-th powers proves \eqref{eq:lacey}.
\end{proof}
\section{Three heat packets and an energy estimate}\label{sec:heat}
\shorthead{Heat packets and energy}

To prove Theorem~\ref{th:sharp} we encode the relation
$(j-k)+(j+k)=2j$ by an angular integral. The determinant of
three translated heat packets then produces a difference of
Gaussians in the lag $k$. Integrating in the heat radius will
recover the factor $1/k$. The outer and inner radii must be chosen
independently at each output site, so a bound for a single fixed
truncation would not suffice.

Gaussian telescoping also occurs in the work of Durcik, Kova\v{c}
and Thiele on the simplex Hilbert transform \cite{DKT}. A closer
parallel for the moving endpoints is the treatment of the maximal
triangular Hilbert transform in \cite[Sections~4--5]{OAT}, where
a matrix energy dissipates between changes of the truncation profile
and its jumps are estimated separately. Here the inputs are sequences
on $\Z$ and the energy must control a determinant subject to the
midpoint relation.

We need two estimates for the determinant. The first, proved here and in Section~\ref{sec:local},
allows the third input to vary with time. It depends on the $\ell^2$
norms of the first two inputs and improves when the third packet is
uniformly small. The second, proved in
Sections~\ref{sec:weighted}--\ref{sec:static}, takes all three inputs
independent of time and uses the sizes of all three supports.

We write $t$ for heat time and $\omega$ for normalized angular measure,
reserving $\mu$ for the curvature measure of Section~\ref{sec:small}.
The frequencies $-n_1,-n_2,2n_3$ sum to zero precisely when $n_3$ is
the midpoint of $n_1,n_2$. The choice of heat speeds below also cancels
the contribution of a common phase derivative.

Let $f_1,f_2$ be finitely supported complex sequences on $\Z$. The
third input $f_3(t,n)=\mathfrak h_t(n)$ is supported in a fixed finite set of
sites. As a function of $t\ge1$ it is right continuous and piecewise
constant with finitely many jumps. Write
$\Delta \mathfrak h_\gamma(n)=\mathfrak h_{\gamma+}(n)-\mathfrak h_{\gamma-}(n)$ at a jump $\gamma>1$.
We assume
\[
 |\mathfrak h_t(n)|\le1,\qquad
 \sum_{\gamma}|\Delta \mathfrak h_\gamma(n)|\le2\quad(n\in\Z).
\]
In particular each site may carry a fixed coefficient of modulus at
most one on its own time interval and vanish elsewhere. The variation
bound is imposed separately at each site.

Put $p_t(x)=(4\pi t)^{-1/2}\exp(-x^2/(4t))$, $\sigma=\sqrt t$,
$(\alpha_1,\alpha_2,\alpha_3)=(1,1,-2)$ and $d_i=\alpha_i^{-2}$.
On the circle $\R/(2\pi\Z)$ take $\dmu=\dd\xi/(2\pi)$. Define
\begin{equation}\label{heat:packet}
 U_i(x,\xi,t)=\sum_{n\in\Z}f_i(t,n)\,p_{d_it}(x-n)
                         \e^{-\ii\alpha_i\xi n},
\end{equation}
where $f_i(t,n)=f_i(n)$ for $i=1,2$. The packets are periodic in $\xi$.
We shall control the real parts of the spatial logarithmic derivatives.
For the imaginary parts, we first divide the derivative in row $i$
by $\alpha_i$ and then take pairwise differences. This removes any
common shift of the three normalized phase derivatives.

Write $s=\sqrt t$ for the radius and $h_j(s)=\mathfrak h_{s^2}(j)$ for the
coefficient at site $j$ in the radius variable. Set
$(v_1,v_2,v_3)=(v,-v,0)$, with $|v|\le1$. For $0<\tau\le1$ put
\begin{equation}\label{eq:pack}
 \begin{aligned}
 \Delta_h(s,x,\xi)&=
 \det\left[U_i\big(x+s(v_i+\ell\tau/\alpha_i),\xi,s^2\big)\right]
 _{i=1,2,3\,;\ \ell=-1,0,1},\\
 \mathcal I(h)&=\int_1^\infty\int_{\R}\int_0^{2\pi}
       |\Delta_h(s,x,\xi)|\dd\xi\dd x\dd s.
 \end{aligned}
\end{equation}
For fixed $f_1,f_2$ the determinant is linear in the third input.
The angular integral in $\mathcal I$ uses Lebesgue measure. Thus
$\dd s=\sigma\dd t/(2t)$ gives
\begin{equation}\label{eq:measure}
 \mathcal I(h)=\pi\int_1^\infty\iint
         \sigma|\Delta_h(\sigma,x,\xi)|\dmu\dd x\,\frac{\dd t}{t},
 \qquad \sigma=\sqrt t .
\end{equation}
Changing the values at the finitely many jump
times leaves both integrals unchanged.

\subsection{Normalization and angular moments}

The first two packets share a normalizer $B$. Its spatial decay must
be slow enough to compare its values at points a distance $\sqrt t$
apart. Averaging heat kernels over a range of speeds gives such a
normalizer and retains a useful differential identity.

For $0\le\epsilon\le1$ define
\[
 \begin{gathered}
 r=\frac{399}{200},\qquad b=\frac2r,\qquad
 N_\epsilon=\|f_1\|_{\ell^2}^2+\|f_2\|_{\ell^2}^2+\epsilon^2,\\
 L(n)=|f_1(n)|^r+|f_2(n)|^r+\epsilon^r\one_{\{n=0\}} .
 \end{gathered}
\]
Assume $N_\epsilon>0$. Let $\nu$ be the probability measure on
$(0,\infty)$ with density $c\lambda^{-13/2}\e^{-12/\lambda}$, and set
\[
 Z_\lambda(x,t)=\sum_n L(n)p_{\lambda t}(x-n),\quad
 Y=\int Z_\lambda\dd\nu,\quad J=\int\lambda Z_\lambda\dd\nu,\quad
 B=C_0Y^{1/r}.
\]
Here $C_0$ is a fixed absolute constant chosen below. Direct integration,
using $u=(12+x^2/(4t))/\lambda$, gives
\[
 Y(x,t)=\sum_n L(n)K_t(x-n),\qquad
 K_t(x)=\frac{c\,\Gamma(6)}{2\sqrt\pi\,12^6\,\sigma}
                  \left(1+\frac{x^2}{48t}\right)^{-6}.
\]
The same substitution gives the kernel
$\frac{12}{5}(1+x^2/(48t))K_t(x)$ for $J$. Since
$\partial_t Z_\lambda=\lambda\partial_{xx} Z_\lambda$, we have
$\partial_tY=\partial_{xx}J$. The exponential decay at $\lambda=0$
and integrable power at infinity justify differentiation under the
integral locally for $t>0$. By the triangle inequality,
\[
 \left(1+\frac{(y-n)^2}{48t}\right)^{1/2}
 \le \left(1+\frac{(x-n)^2}{48t}\right)^{1/2}
      (1+|x-y|/\sigma).
\]
Applying this to each summand of $Y$ gives
\begin{equation}\label{heat:compare}
 B(x,t)^2\lesssim B(y,t)^2(1+|x-y|/\sigma)^{12b}.
\end{equation}

\begin{lemma}[Maximal and entropy bounds]\label{heat:normal}
With constants independent of the data and $\epsilon$ one has
\begin{align}
 \int_\R\sup_{t\ge1}B(x,t)^2\dd x+
 \sum_{n\in\Z}\sup_{t\ge1}B(n,t)^2 &\lesssim N_\epsilon ,
 \label{heat:max}\\
 \int_1^\infty\!\int_\R B^2
 \left(\frac{Y_x^2}{Y^2}+\frac{J_x^2}{Y^2}\right)\dd x\dd t
 &\lesssim N_\epsilon .\label{heat:entropy}
\end{align}
\end{lemma}
\begin{proof}
Set $F(x)=L(n)$ on $[n-1/2,n+1/2)$. Since $\sigma\ge1$, values of
$K_t$ at points a distance at most one apart are comparable. Thus
$Y$ is comparable to $K_t*F$. Let $MF$ be the centered maximal function
of $F$. The part of the convolution with $|x-y|\le\sigma$ is
$O(MF(x))$, and the part with
$2^j\sigma<|x-y|\le2^{j+1}\sigma$ is $O(2^{-11j}MF(x))$ for $j\ge0$.
Consequently $\sup_{t\ge1} Y(x,t)\lesssim MF(x)$.

For $a>0$ cover a compact subset of $\{MF>a\}$ by finitely many open
intervals on which the average of $F$ exceeds $a$. Selecting disjoint
intervals in decreasing order of length gives a family whose triples
cover the compact set. On each selected interval $I$,
$\int_I F\one_{\{F>a/2\}}\ge a|I|/2$. Taking the supremum over compact
subsets gives $|\{MF>a\}|\le6a^{-1}\int_{\{F>a/2\}}F$.
Integration against $ba^{b-1}\dd a$ now gives
\[
 \int_\R(MF)^b\lesssim\int_\R F^b=\sum_n L(n)^b\lesssim N_\epsilon ,
\]
since $b>1$ and $rb=2$. This proves the integral bound in
\eqref{heat:max}. For the sum, compare $B(n,t)$ to $B(x,t)$ on the
unit interval about $n$ by \eqref{heat:compare}, then take the
supremum in $t$ and integrate in $x$.

To prove \eqref{heat:entropy}, apply Cauchy--Schwarz in $\lambda$ to
the factors $Z_\lambda^{(2-b)/2}$ and
$Z_\lambda^{(b-2)/2}(1,\lambda)\partial_x Z_\lambda$. The first
factor has squared norm at most $Y^{2-b}$ by concavity of $z^{2-b}$.
Hence
\[
 Y^{b-2}(Y_x^2+J_x^2)
 \le\int(1+\lambda^2)Z_\lambda^{b-2}|\partial_x Z_\lambda|^2\dd\nu .
\]
For fixed $\lambda$, integration by parts gives
\[
 -\frac{d}{dt}\int_\R Z_\lambda^b\dd x
 =\lambda b(b-1)\int_\R Z_\lambda^{b-2}|\partial_xZ_\lambda|^2\dd x .
\]
Indeed, on compact time intervals $Z_\lambda$ decays at a Gaussian
rate and $|\partial_x Z_\lambda|/Z_\lambda$ grows at most linearly
in $|x|$, by the finite sum formula. These bounds justify
differentiation and the vanishing of the boundary terms. Integrate
from $1$ to $T$ and discard the nonnegative terminal integral.
Weighted H\"older bounds the initial integral by
\[
 \int_\R Z_\lambda(x,1)^b\dd x
 \le \left(\sup_x\sum_n p_\lambda(x-n)\right)^{b-1}\sum_n L(n)^b
 \lesssim (1+\lambda^{-1/2})^{b-1}N_\epsilon .
\]
Here the Gaussian sum is bounded by comparing the terms on either
side of a nearest integer with the peak value and the Gaussian integral.
After division by $\lambda b(b-1)$ the resulting weight in the speed
integral is a constant times
$(1+\lambda^2)(1+\lambda^{-1/2})^{b-1}/\lambda$, which is integrable
against $\nu$. Tonelli's theorem, $B^2=C_0^2Y^b$ and passage to the
limit $T\to\infty$ give \eqref{heat:entropy}.
\end{proof}

We regularize each packet by adding a second component. Put
\[
 V_i=(U_i,\epsilon p_{d_it}(x)),\qquad R_i=\|V_i\|_{\C^2},\qquad
 B_1=B_2=B,\quad B_3=C_0,\qquad X_i=R_i/B_i .
\]
The second component is the packet of a point mass at zero. It
satisfies the same heat and angular identities as the first between
jumps and makes $R_i$ strictly positive for $\epsilon>0$. Choose $C_0$
so that
\begin{equation}\label{heat:pay}
 \frac{\e^{16}|\alpha_i|}{2\sqrt\pi\,\sigma}
 \sum_n\bigl(|f_i(t,n)|+\epsilon\one_{\{n=0\}}\bigr)
 \e^{-\alpha_i^2(x-n)^2/(8t)}\le B_i(x,t).
\end{equation}
Indeed, the Gaussian comparison used above gives a uniform bound on
the sum of the weights $\sigma^{-1}\e^{-\alpha_i^2(x-n)^2/(8t)}$, and
each is at most a constant times $K_t(x-n)$. For $i=1,2$, weighted
H\"older bounds the left side by a constant times $Y^{1/r}$.
For $i=3$ the coefficients are bounded by two. Thus $X_i\le1$.
The weaker Gaussian decay and the factor $\e^{16}$ in \eqref{heat:pay}
allow complex spatial translates in Section~\ref{sec:local}.

\begin{lemma}[Angular moments]\label{heat:frequency}
For every $q>r/(r-1)=399/199$,
\begin{equation}\label{heat:moment}
 \sigma\int X_i^q\dmu\lesssim_q 1
\end{equation}
uniformly in $x,t$ and $\epsilon$.
\end{lemma}
\begin{proof}
Write $V_i/B_i=\sum_n w_n v_n \e^{-\ii\alpha_i\xi n}$, where
$w_n=p_{d_it}(x-n)$ and
$v_n=(f_i(t,n),\epsilon\one_{\{n=0\}})/B_i$. The kernel bounds give
$\sum_n w_n\|v_n\|^r\le C_1$ for an absolute $C_1\ge1$.
For $0<u\le1$ set $A=(2C_1/u)^{1/(r-1)}$. The terms with
$\|v_n\|>A$ contribute at most $C_1A^{1-r}=u/2$ in norm, uniformly
in $\xi$. By orthogonality of the distinct integer frequencies,
the remaining sum has squared $L^2(\omega)$ norm
\[
 \sum_{\|v_n\|\le A} w_n^2\|v_n\|^2
 \le (\sup_n w_n) A^{2-r}\sum_n w_n\|v_n\|^r
 \lesssim \sigma^{-1}A^{2-r}.
\]
If $X_i>u$, the remaining sum has norm greater than $u/2$.
Chebyshev's inequality gives
\[
 \omega\{\xi:X_i>u\}\lesssim\sigma^{-1}u^{-2}A^{2-r}
 \lesssim \sigma^{-1}u^{-r/(r-1)} .
\]
Integrating against $q u^{q-1}\dd u$ on $(0,1)$ proves the claim.
\end{proof}

\subsection{The energy and its dissipation for fixed inputs}

Take the complex inner product linear in its first variable and set
\[
 z_i=a_i+\ii b_i=\frac{\langle V_{i,x},V_i\rangle}{R_i^2},
 \qquad c_i=\frac{b_i}{\alpha_i},\qquad
 H_i=\frac{\|V_{i,x}\|^2}{R_i^2}-|z_i|^2\ge0,
\]
where the inequality follows from Cauchy--Schwarz. At $R_i=0$ set
$z_i=c_i=H_i=0$. When $\epsilon=0$ and $U_i\ne0$, the quotient
$z_i=U_{i,x}/U_i$ is the spatial logarithmic derivative. Put
\[
 m_1=m_2=\frac{14}{5},\qquad m_3=\frac{301}{100},\qquad
 m_{ij}=\max(m_i,m_j),\qquad p_\circ=\frac{17}{10}.
\]
Let $\Phi_m(v,w)=(vw)^{p_\circ}(v+w)^{m-2p_\circ}$ for positive $v,w$, extended by
zero on the axes. Write $\Phi_{ij}=\Phi_{m_{ij}}(X_i,X_j)$. Define
\begin{equation}\label{heat:density}
 \mathcal D_\epsilon=
 \sum_i X_i^{m_i}a_i^2+
 \sum_{i<j}\Phi_{ij}\bigl(a_i^2+a_j^2+(c_i-c_j)^2\bigr).
\end{equation}

\begin{proposition}[Integrated dissipation]\label{heat:global}
If $N_0>0$, then for the scalar packets and the normalizer at $\epsilon=0$,
\begin{equation}\label{heat:diss}
 \int_1^\infty\int_\R\int_0^{2\pi}
 \sigma B^2\mathcal D_0\dmu\dd x\dd t
 \lesssim N_0 .
\end{equation}
\end{proposition}
We first take $0<\epsilon\le1$ and hold the third input fixed at $h$.
Write $\iint$ for integration against $\dd x\dmu$. Set
\[
 K=2(3208\cdot32^4+2),\qquad
 \mathcal V=B^2\left(K\sum_i X_i^{m_i}+\sum_{i<j}\Phi_{ij}\right),
 \qquad \mathcal E_t(h)=\iint\sigma\mathcal V .
\]
In the derivative of this energy, the three single powers absorb
the mixed spatial terms. The pair potentials supply the squares of
$c_i-c_j$. The exponents meet three further requirements. The choice
$r<2$ gives $b>1$ in \eqref{heat:entropy}, while $m_3-1>r/(r-1)$
allows us to apply the angular moment bound to the changes in $h$.
Finally, Lemma~\ref{loc:weighted} bounds the product of the three row
sizes by a geometric mean of two pair weights times a positive power
of the smallest row size.

For these fixed inputs let $\ell_i=\log R_i$.
Termwise differentiation of \eqref{heat:packet} gives
\[
 V_{i,t}=d_i V_{i,xx},\qquad
 V_{i,\xi}=-\ii\alpha_i(x V_i+2d_it V_{i,x}).
\]
It follows that
\begin{align}
 \ell_{i,x}=a_i,\qquad \ell_{i,\xi}&=2t c_i,\nonumber\\
 \ell_{i,t}&=d_i(\ell_{i,xx}+a_i^2-b_i^2-H_i),\label{heat:law}\\
 d_i\ell_{i,xx}+\frac{\ell_{i,\xi\xi}}{4t^2}
 &=-\frac1{2t}+2d_i H_i .\label{heat:lap}
\end{align}
Indeed, for $u=x,\xi,t$ we have
$\partial_u\ell_i=\operatorname{Re}\langle V_{i,u},V_i\rangle/R_i^2$.
This gives the two first derivatives in $x,\xi$. Differentiating
the quotient defining $z_i$ gives
\begin{align*}
 \partial_xz_i&=\frac{\langle V_{i,xx},V_i\rangle}{R_i^2}
 +\frac{\|V_{i,x}\|^2}{R_i^2}-2a_i z_i,\\
 \partial_\xi z_i&=-\ii\alpha_i(1+2d_it\,\partial_xz_i)
                         +4\ii\alpha_i d_it H_i.
\end{align*}
Taking the real part of the first identity gives \eqref{heat:law} by
the heat equation. The imaginary part of the second gives
$\partial_\xi c_i=-1-2d_it\,\partial_xa_i+4d_it H_i$, which proves
\eqref{heat:lap}.

Consider a single summand $\Psi=B^2\Phi$ with $\Phi=X_i^{m_i}$
or $\Phi=\Phi_{ij}$ and let $m$ be the degree of $\Phi$.
Write $\Psi_i,\Psi_B$ for partial derivatives in $\ell_i,\log B$,
holding the other logarithmic variables fixed. Use double subscripts
for second derivatives. Euler's identity gives $\sum_i\Psi_i=m\Psi$.
For a pair set $\theta=X_i/(X_i+X_j)$ and $\beta=2p_\circ-m$. Then
\begin{align*}
 \Psi_i/\Psi&=L_\theta=p_\circ-\beta\theta,\\
 \Psi_{ii}/\Psi&=D_\theta=L_\theta^2-\beta\theta(1-\theta),\\
 \Psi_{ij}/\Psi&=P_\theta=L_\theta L_{1-\theta}+\beta\theta(1-\theta).
\end{align*}
Interchanging $i,j$ replaces $\theta$ by $1-\theta$.
These formulas follow from $\partial_{\ell_i}\theta
=-\partial_{\ell_j}\theta=\theta(1-\theta)$. In particular
$\Psi_i\ge0$. Also $\Psi_B=2\Psi-\Psi_1-\Psi_2$, so the first and second
derivatives in these coordinates have modulus at most $C\Psi$.

To differentiate $\sigma\Psi$, substitute \eqref{heat:law} for
$\ell_{i,t}$. The factor $\sigma$ contributes $\Psi/(2t)$ after
division by $\sigma$. To eliminate this term, multiply
\eqref{heat:lap} by $\Psi_i/m$ and sum over $i$. By Euler's identity
the second derivatives in $\partial_t(\sigma\Psi)/\sigma$ now have
the form
\[
 (1-1/m)\sum_i d_i\Psi_i\ell_{i,xx}
 -\frac{1}{4mt^2}\sum_i\Psi_i\ell_{i,\xi\xi}.
\]
The coefficient of $\sum_i d_i\Psi_iH_i$ is $2/m-1<0$, so this
term may be discarded in an upper bound. Integrate the second
derivatives by parts in $x$ and $\xi$. For the contribution of
$\partial_t\log B=J_{xx}/(rY)$ integrate once by parts in $x$.
The result is
\begin{equation}\label{heat:qw}
 \frac{d}{dt}\iint\sigma\Psi\le\iint\sigma(Q_\Psi+W_\Psi),
\end{equation}
where
\begin{align*}
 Q_\Psi&=\sum_i d_i\Psi_i(a_i^2-b_i^2)
 -(1-1/m)\sum_{i,j}d_i\Psi_{ij}a_i a_j
 +\frac1m\sum_{i,j}\Psi_{ij}c_i c_j,\\
 W_\Psi&=-(1-1/m)\sum_i d_i\Psi_{iB}a_i\,\partial_x\log B
          -\frac1r\,\partial_x(\Psi_B/Y)J_x .
\end{align*}

For fixed $\epsilon>0$ all these operations are justified by
Gaussian decay. On a compact time interval in $[1,\infty)$, each
component of $V_i$ and its derivatives used above are bounded by
a polynomial in $|x|$ times $\exp(-\alpha_i^2x^2/(4t)+C|x|)$,
uniformly in $\xi$. The second component bounds $R_i$ below by
$c\epsilon\exp(-\alpha_i^2x^2/(4t))$. Thus the derivatives of $\ell_i$
grow at most exponentially in $|x|$. The normalizer, its reciprocal and
their derivatives grow at most polynomially, by the explicit kernels
and positivity of the source. Since $\Phi_m(v,w)\le(v+w)^m$, each
$\Psi$ decays at a Gaussian rate. Its derivatives and all terms in
the integration by parts therefore have integrable majorants, and the
spatial boundary terms vanish. Periodicity cancels the angular boundary terms.

The following estimate for the principal quadratic forms is algebraic.
In particular it applies to any positive amplitudes $X_i\le1$ with
the same degrees and speeds.

\begin{lemma}[Control of the quadratic forms]\label{heat:compensate}
Let $Q_{\mathcal V}$ be the sum of the forms $Q_\Psi$ with the
coefficients in $\mathcal V$, using the degree of each summand in
its own form. Then
\[
 Q_{\mathcal V}\le-\frac1{100}B^2\mathcal D_\epsilon .
\]
\end{lemma}
\begin{proof}
For $\Phi=X_i^{m_i}$ the angular terms cancel since $d_i b_i^2=c_i^2$.
The remaining quotient $Q_\Psi/\Psi$ is
$-m_i(m_i-2)d_i a_i^2\le-a_i^2/2$, as $d_i\ge1/4$.
For a pair let $\gamma=1-1/m$ and $A_\theta=L_\theta-\gamma D_\theta$.
Since $D_\theta+P_\theta=m L_\theta$, the exact quotient is
\begin{align*}
 Q_\Psi/\Psi={}&d_iA_\theta a_i^2+d_jA_{1-\theta}a_j^2
 -\gamma(d_i+d_j)P_\theta a_i a_j
 -\frac{P_\theta}{m}(c_i-c_j)^2 .
\end{align*}
The angular terms combine into the square of a difference because
$d_i b_i^2=c_i^2$ and the two row sums of the matrix
$(\Psi_{kl}/\Psi)_{k,l\in\{i,j\}}$ are $m L_\theta$ and $m L_{1-\theta}$.
Now $0<\beta\le3/5$, $11/10\le L_\theta\le17/10$ and
$1\le P_\theta\le4$. Thus $D_\theta>0$ and $A_\theta\le2$.
For $\theta\le1/32$ we have the stronger estimate
\[
 A_\theta\le\frac{17}{10}
 -\frac9{14}\left[\left(\frac{17}{10}-\frac3{160}\right)^2
                    -\frac3{160}\right]<-\frac1{10}
\]
by $\gamma\ge9/14$ and $\beta\theta\le3/160$. Put
$T_i=\one_{\{\theta>1/32\}}a_i^2$ and
$T_j=\one_{\{1-\theta>1/32\}}a_j^2$. It follows that
$d_iA_\theta a_i^2\le-a_i^2/40+3T_i$, and likewise for $j$.
Relabel the pair so that $\theta\le1/2$. Then $T_j=a_j^2$ and the
mixed term is bounded above by
$8|a_i a_j|\le a_i^2/100+1600a_j^2$. Consequently
\[
 Q_\Psi/\Psi\le1604(T_i+T_j)
 -\frac{a_i^2+a_j^2}{100}-\frac{(c_i-c_j)^2}{4}.
\]
When $T_i\ne0$, one has $X_i+X_j\le32X_i$ and
$\Phi_{ij}\le(32X_i)^m\le32^4X_i^{m_i}$, since $X_i\le1$ and
$m\ge m_i$. The same holds with $i,j$ interchanged. Each index occurs
twice among the pairs. The total positive coefficient of
$B^2X_i^{m_i}a_i^2$ is therefore at most $3208\cdot32^4$.
The single powers contribute at most $-K/2$ to that coefficient,
leaving at most $-2$. This proves the claim.
\end{proof}

\begin{lemma}[Differential inequality between jumps]\label{heat:between}
Let $0<\epsilon\le1$ and let $h$ be finitely supported with
$|h|\le1$. For every $t>1$,
\begin{equation}\label{heat:derivative}
 \frac{d}{dt}\mathcal E_t(h)+\frac1{200}
 \iint\sigma B^2\mathcal D_\epsilon
 \le \mathcal R(t),\qquad
 \mathcal R(t)=C\int_\R B^2\frac{Y_x^2+J_x^2}{Y^2}\dd x .
\end{equation}
Here $C$ is absolute and $\int_1^\infty\mathcal R(t)\dd t\lesssim N_\epsilon$.
\end{lemma}
\begin{proof}
By the chain rule,
$\partial_x\Psi_B=\sum_i\Psi_{Bi}a_i+\Psi_{BB}Y_x/(rY)$.
Let $I$ be the set of indices occurring in $\Phi$. The logarithmic
derivative bounds and Young's inequality give, for any $\delta>0$,
\[
 |W_\Psi|\le\delta\Psi\sum_{i\in I}a_i^2+
 C_\delta\Psi\frac{Y_x^2+J_x^2}{Y^2}.
\]
After summation the first terms are at most
$\delta K B^2\mathcal D_\epsilon$. Take $\delta=1/(200K)$ and use
Lemma~\ref{heat:compensate} in \eqref{heat:qw}. For the other terms,
$\sigma\int\mathcal V\dmu\lesssim B^2$ by \eqref{heat:moment},
since $\Phi_{ij}\le(X_i+X_j)^{m_{ij}}$ and both degrees exceed $399/199$.
This proves \eqref{heat:derivative}, with the integrated bound following
from \eqref{heat:entropy}.
\end{proof}

\subsection{Jumps in the third input and passage to scalar packets}

\begin{proof}[Proof of Proposition~\ref{heat:global}]
The angular bound $\sigma\int\mathcal V\dmu\lesssim B^2$ and
\eqref{heat:max} give $\mathcal E_1(\mathfrak h_1)\lesssim N_\epsilon$.
At a jump time $\gamma$ only $X_3$ changes. Its one-sided values
$X_3^\pm$ satisfy, by the reverse triangle inequality,
\[
 |X_3^+-X_3^-|\le C_0^{-1}\sum_n|\Delta \mathfrak h_\gamma(n)|p_{\gamma/4}(x-n).
\]
For a pair involving $X_3$, its degree is $m_3$ and
$|\partial_w\Phi_{m_3}(v,w)|\lesssim(v+w)^{m_3-1}$.
Indeed $w\partial_w\log\Phi_{m_3}$ is bounded and
$(vw)^{p_\circ}/w\le(v+w)^{2p_\circ-1}$ since $p_\circ>1$.
The single power has the corresponding bound. The mean value theorem
therefore bounds $|\Delta\mathcal V|$ by a constant times
\[
 B^2|X_3^+-X_3^-|
 (X_1+X_2+X_3^++X_3^-)^{m_3-1}.
\]
The jump bound for $X_3$ is independent of $\xi$. Since
$m_3-1=201/100>399/199$, \eqref{heat:moment} applied to the four
amplitudes absorbs the factor $\sigma$ in the angular integral. Thus
\begin{align*}
 |\mathcal E_\gamma(\mathfrak h_{\gamma+})-\mathcal E_\gamma(\mathfrak h_{\gamma-})|
 &\lesssim\sum_n|\Delta \mathfrak h_\gamma(n)|
       \int_\R B(x,\gamma)^2 p_{\gamma/4}(x-n)\dd x\\
 &\lesssim\sum_n|\Delta \mathfrak h_\gamma(n)| B(n,\gamma)^2 .
\end{align*}
The second inequality uses \eqref{heat:compare} and the finite
Gaussian moments after the substitution $x=n+\sqrt\gamma\,u$. Sum
over the jump times in $(1,T]$ at each site, then over the sites.
The variation assumption gives
\begin{align*}
 \sum_{1<\gamma\le T}\sum_n|\Delta \mathfrak h_\gamma(n)|B(n,\gamma)^2
 &\le \sum_n\sup_{t\ge1} B(n,t)^2\sum_{1<\gamma\le T}|\Delta \mathfrak h_\gamma(n)|\\
 &\le 2\sum_n\sup_{t\ge1}B(n,t)^2\lesssim N_\epsilon
\end{align*}
by \eqref{heat:max}, uniformly in $T$ and the number of jumps.

The domination used for \eqref{heat:qw} makes each frozen energy
continuously differentiable up to both endpoints of its time interval.
On integrating \eqref{heat:derivative} between successive jumps in
$[1,T]$, the sum of the energy decreases is
\[
 \mathcal E_1(\mathfrak h_1)-\mathcal E_T(\mathfrak h_T)
 +\sum_{1<\gamma\le T}
   \big(\mathcal E_\gamma(\mathfrak h_{\gamma+})-\mathcal E_\gamma(\mathfrak h_{\gamma-})\big).
\]
The sum includes a possible jump at $T$ because $\mathfrak h_T$ is the right
limit. Discarding the nonnegative terminal energy and using the
bounds for the jumps and $\mathcal R$ gives
\[
 \int_1^T\iint \sigma B^2\mathcal D_\epsilon\dd t
 \lesssim N_\epsilon .
\]
Here $\mathcal D_\epsilon$ uses the time-dependent data $\mathfrak h_t$.
Monotone convergence allows $T\to\infty$.

Finally let $\epsilon\downarrow0$ along a sequence. The normalizers
converge pointwise to strictly positive limits since $N_0>0$.
Each summand of \eqref{heat:density} whose scalar packets are all
nonzero converges to the corresponding scalar expression. At a zero
of any participating packet the limiting summand is defined to be
zero and is bounded above by the lower limit of its nonnegative
regularizations. This argument applies separately to every summand,
retaining the terms that involve only nonvanishing packets.
Fatou's lemma now proves \eqref{heat:diss}.
\end{proof}

If $N_0=0$, the first two packet rows vanish identically and so
does the determinant. In all applications of \eqref{heat:diss} the
packets are scalar, with $\epsilon=0$.
\section{A local determinant estimate and its space--time integral}\label{sec:local}
\shorthead{A local determinant estimate}

This section converts the bound for the logarithmic derivatives
in \eqref{heat:diss} into an integral estimate for the determinant of
translates of \eqref{heat:packet}. Take $\epsilon=0$, $\sigma=\sqrt t$
and $(\alpha_1,\alpha_2,\alpha_3)=(1,1,-2)$. We use the shifts
$(v_1,v_2,v_3)=(v,-v,0)$ and the column step $\tau$ of
\eqref{eq:pack}, with $|v|\le1$ and $0<\tau\le1$.

The shifts depend on the row frequencies for a specific reason.
If the profiles in the scaled spatial variable $X$ are multiples
of $\exp(\ii\alpha_i c X)$ for a common $c\in\R$, the rows are
geometric progressions with the same ratio $\exp(\ii c\tau)$.
The matrix then has rank at most one. By multilinearity the
determinant vanishes to at least second order at such a matrix.
We quantify this cancellation in terms of the squares in
\eqref{heat:density}.

\subsection{A weighted determinant inequality}

Let $0<M_i\le1$, and set
\[
 M_* = \min_i M_i,\qquad T=1+\log(1/M_*),\qquad
 P_{ij}=\Phi_{m_{ij}}(M_i,M_j)\quad (i\ne j).
\]
Here $m_{12}=14/5$, $m_{13}=m_{23}=301/100$ and
$\Phi_m(a,b)=(ab)^{17/10}(a+b)^{m-17/5}$ for $a,b>0$.
Let $\beta_i=(\beta_{i0},\beta_{i1},\beta_{i2})$ be complex rows with
$|\beta_{i\ell}|\le1$. For each unordered pair choose a number
$\omega_{ij}$ of modulus one. Write $x_+=\max(x,0)$ and define
\begin{equation}\label{loc:error}
 e_{ij}=\max_{k\in\{i,j\}}
 \max\left\{(1/2-|\beta_{k0}|)_+,\,
 |\beta_{k1}-\beta_{k0}\omega_{ij}|,\,
 |\beta_{k2}-\beta_{k0}\omega_{ij}^2|\right\}.
\end{equation}
Allowing a separate ratio $\omega_{ij}$ for each pair lets us use
the three pair terms of the dissipation independently. The first
entry in the maximum controls the case when elimination would
require division by a small number.

\begin{lemma}[Weighted row elimination]\label{loc:weighted}
For all the choices above,
\begin{equation}\label{loc:weighted-estimate}
 \big|\det(M_1\beta_1,M_2\beta_2,M_3\beta_3)\big|
 \lesssim M_*^{1/40}\sum_{i<j}P_{ij} e_{ij}^2 .
\end{equation}
\end{lemma}
\begin{proof}
Fix a permutation $(i,j,k)$ of the indices. For $\ell=1,2$ set
\[
 L_{ij,\ell}
 =\beta_{i0}\beta_{j\ell}-\beta_{j0}\beta_{i\ell}
 =\beta_{i0}(\beta_{j\ell}-\beta_{j0}\omega_{ij}^\ell)
 -\beta_{j0}(\beta_{i\ell}-\beta_{i0}\omega_{ij}^\ell).
\]
Thus $|L_{ij,\ell}|\le2e_{ij}$. Elimination gives
\[
 \beta_{i0}\det(\beta_i,\beta_j,\beta_k)
  =L_{ij,1}L_{ik,2}-L_{ij,2}L_{ik,1}.
\]
If $|\beta_{i0}|\ge1/4$, it follows that
$|\det(\beta_1,\beta_2,\beta_3)|\le32e_{ij}e_{ik}$.
Otherwise $e_{ij},e_{ik}\ge1/4$ and the determinant has modulus at
most six by expansion. In either case
\begin{equation}\label{loc:pivot}
 |\det(\beta_1,\beta_2,\beta_3)|\le96e_{ij}e_{ik}
\end{equation}
for every choice of $i$.

To use \eqref{loc:pivot} with the pair weights, we choose $i$ so that
\[
 \mathfrak{R}_i=\frac{(M_1M_2M_3)^2}{P_{ij}P_{ik}}\le4M_*^{1/20}.
\]
Interchange the first two rows if necessary, and write
$a=M_1\ge b=M_2$, $c=M_3$. Since $-1<m_{ij}-17/5<0$,
\[
 P_{ij}\ge\tfrac12\min(M_i,M_j)^{17/10}
                    \max(M_i,M_j)^{m_{ij}-17/10}.
\]
For $c\le a$ this gives
\[
 \mathfrak{R}_1\le4a^{-41/100}(bc)^{3/10}
 \le4(bc)^{19/200}\le4M_*^{1/20},
\]
using $bc\le a^2$ and $bc\le M_*$. If $a\le c$, then $M_*=b$ and
\[
 \mathfrak{R}_1\le4a^{-4/5}b^{3/10}c^{69/100},\qquad
 \mathfrak{R}_3\le4(ab)^{3/10}c^{-31/50}.
\]
Taking the geometric mean of these two estimates yields
\[
 \min(\mathfrak{R}_1,\mathfrak{R}_3)\le\sqrt{\mathfrak{R}_1\mathfrak{R}_3}
 \le4a^{-1/4}b^{3/10}c^{7/200}\le4b^{1/20}.
\]
In either case the chosen index satisfies
$M_1M_2M_3\le2M_*^{1/40}\sqrt{P_{ij}P_{ik}}$.
Multiply \eqref{loc:pivot} by $M_1M_2M_3$ and apply
\[
 2\sqrt{P_{ij}P_{ik}}e_{ij}e_{ik}\le
 P_{ij}e_{ij}^2+P_{ik}e_{ik}^2
\]
to obtain \eqref{loc:weighted-estimate}.
\end{proof}

\subsection{Local control of the amplitudes and phases}

Put $I=[-3,3]$ and $Q=[-5,5]^2$. Let $F_i$ be entire functions
bounded in modulus by one on $|z|\le4$. Define
\begin{equation}\label{loc:packet}
 u_i(X,V)=\exp(-V^2/4-\ii\alpha_i XV/2)
 F_i(X-\ii V/\alpha_i).
\end{equation}
Let $Z_i$ be measurable real functions on $Q$ with $Z_i\ge L^{-1}$
for a fixed $L\ge1$. On this square define
\[
 y_i=Z_i|u_i|,\qquad
 A_i=\operatorname{Re}\frac{\partial_X u_i}{u_i},\qquad
 C_i=\frac1{\alpha_i}\operatorname{Im}\frac{\partial_X u_i}{u_i},
\]
where $A_i=C_i=0$ at zeros of $u_i$. The weights $Z_i$ enter only
the amplitudes $y_i$ and need not be differentiable.
Set
\begin{align}
 \mathfrak d
 &=\sum_i y_i^{m_i} A_i^2+
 \sum_{i<j}\Phi_{m_{ij}}(y_i,y_j)
 \big(A_i^2+A_j^2+(C_i-C_j)^2\big),\label{loc:density}\\
 \mathcal J&=\int_Q\mathfrak d(X,V)\dd X\dd V.\notag
\end{align}
As in \eqref{heat:density}, the pair weight is zero on the axes.

\begin{proposition}[Three sampled analytic profiles]\label{loc:analytic}
Let $s_i+\ell h_i\in I$ for $\ell=0,1,2$ and suppose the numbers
$\alpha_i h_i$ have a common value $\tau$. Put $M_i=\max_{s\in I}|F_i(s)|$
and $M_*=\min_i M_i$. Then
\begin{equation}\label{loc:analytic-bound}
 \left|\det\big[F_i(s_i+\ell h_i)\big]_
 {\substack{i=1,2,3\\\ell=0,1,2}}\right|\lesssim_L M_*^{1/80}\mathcal J .
\end{equation}
When $M_*=0$ the assertion means that the determinant vanishes.
\end{proposition}
A zero maximum gives a zero row. For positive $M_i$ retain the
notation $T,P_{ij}$ of Lemma~\ref{loc:weighted} and set
\[
 g_i=F_i/M_i,\qquad \mathcal{H}_i=\{s\in I:|g_i(s)|\ge1/2\}.
\]
Each $g_i$ has maximum modulus one on $I$, but the disk bound for
$g_i$ is only $M_i^{-1}$.

Since $M_i^{-1}\le \e^T$, Lemma~\ref{loc:slit} gives
$|g_i(z)|\le \e^6$ at distance at most $1/(2T^2)$ from $I$,
including the two endpoint neighborhoods.
With $\rho=1/(2T^2)$ set
\begin{equation}\label{loc:delta}
 \delta=\frac{\rho}{100\e^6},\qquad
 Q_\delta(s)=[s-\delta,s+\delta]\times[-\delta,\delta].
\end{equation}
For $s\in\mathcal H_i$ and $|z-s|\le3\delta$, the circle of radius
$\rho/2$ about $z$ lies within distance $\rho$ of $I$. Cauchy's
estimate gives $|g_i'(z)|\le2\e^6/\rho$. Integrating from $s$ to $z$
yields $|g_i(z)|\ge1/2-6/100\ge1/4$. Since
$|X-\ii V/\alpha_i-s|\le2\delta$ on $Q_\delta(s)$, the function
$u_i$ is nonzero on a neighborhood of this square. By
\eqref{loc:packet} and $Z_i\ge L^{-1}$,
\begin{equation}\label{loc:lower}
 y_i(X,V)\ge (4Le^{1/4})^{-1}M_i
 \qquad\big((X,V)\in Q_\delta(s),\ s\in \mathcal{H}_i\big).
\end{equation}

Wherever $u_i\ne0$, let $q_i$ denote the value of $g_i'/g_i$ at
$X-\ii V/\alpha_i$. Logarithmic differentiation of \eqref{loc:packet}
gives
\[
 A_i=\operatorname{Re} q_i,\qquad C_i=\alpha_i^{-1}\operatorname{Im} q_i-V/2.
\]
The Cauchy--Riemann equations for $g_i'/g_i$ imply
\begin{equation}\label{loc:CR}
 d_i\partial_X^2 A_i+\partial_V^2 A_i=0,\qquad
 \partial_X C_i=\partial_V A_i,\qquad
 \partial_V C_i=-d_i\partial_X A_i-1/2,
 \qquad d_i=\alpha_i^{-2}.
\end{equation}
The constant $-1/2$ cancels in $\partial_V(C_i-C_j)$ even when
$d_i\ne d_j$. This permits a pointwise estimate for the phase
difference using interior harmonic estimates only for the $A_i$.

\begin{lemma}[Interior estimates]\label{loc:center}
For $s\in \mathcal{H}_i$ one has
\begin{equation}\label{loc:harmonic}
 \sup_{Q_{\delta/2}(s)}\big(|A_i|+\delta|\nabla A_i|\big)
 \lesssim\delta^{-1}\|A_i\|_{L^2(Q_\delta(s))}.
\end{equation}
For $s\in \mathcal{H}_i\cap \mathcal{H}_j$, with $D=C_i-C_j$, one has
\begin{equation}\label{loc:phase}
 |D(s,0)|\lesssim\delta^{-1}
 \big(\|D\|_{L^2(Q_\delta(s))}+\|A_i\|_{L^2(Q_\delta(s))}
                            +\|A_j\|_{L^2(Q_\delta(s))}\big).
\end{equation}
\end{lemma}
\begin{proof}
In the coordinates $(X,V/\alpha_i)$, the function $A_i$ is harmonic.
Each point in the image of $Q_{\delta/2}(s)$ has a disk of radius
$\delta/8$ about it contained in the image of $Q_\delta(s)$, since
$1\le|\alpha_i|\le2$. Choose a smooth radial function $\varphi$
supported in the unit disk with integral one and put
$\varphi_r(z)=r^{-2}\varphi(z/r)$. By the mean value property the
harmonic function agrees locally with its convolution with
$\varphi_{\delta/8}$. Applying Cauchy--Schwarz to this formula and
to its derivative, with the derivative on the kernel, gives
\eqref{loc:harmonic} after returning to the original coordinates.
Here we used $\|\varphi_r\|_2\lesssim r^{-1}$ and
$\|\nabla\varphi_r\|_2\lesssim r^{-2}$.

By \eqref{loc:CR} the gradient of $D$ has components
$\partial_V A_i-\partial_V A_j$ and
$-d_i\partial_X A_i+d_j\partial_X A_j$. Integrate the gradient along
the segment from $(s,0)$ to a point of $Q_{\delta/2}(s)$ and average
over that square. By Cauchy--Schwarz,
\[
 |D(s,0)|\lesssim\delta^{-1}\|D\|_{L^2(Q_\delta(s))}
       +\delta\sup_{Q_{\delta/2}(s)}|\nabla D|.
\]
Applying \eqref{loc:harmonic} to both rows gives \eqref{loc:phase}.
The difference $D$ itself need not be harmonic.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{loc:analytic}]
It suffices to consider $\mathcal J<\infty$ and $M_*>0$.
Let $\beta_{i\ell}=g_i(s_i+\ell h_i)$. Fix a pair and order its
indices so that $M_i\ge M_j$. Write $P=P_{ij}$. We claim that for
some $\omega_{ij}$ of modulus one, the error in \eqref{loc:error}
satisfies
\begin{equation}\label{loc:pair}
 e_{ij}\lesssim_L E_{ij},\qquad
 E_{ij}=\delta^{-2}\big(\mathcal J/P\big)^{1/2}.
\end{equation}
Since $M_j\le M_i\le1$ and $m_{ij}-17/5<0$,
$P\le M_i^{m_{ij}}\le M_i^{m_i}$. For $s\in\mathcal H_i$ the lower
bound \eqref{loc:lower} and the single power in \eqref{loc:density}
therefore imply
\[
 P\int_{Q_\delta(s)} A_i^2\lesssim_L\mathcal J .
\]
For $s\in\mathcal H_i\cap\mathcal H_j$ the pair term gives
\[
 P\int_{Q_\delta(s)}\big(A_i^2+A_j^2+(C_i-C_j)^2\big)
 \lesssim_L\mathcal J .
\]
In fact $\Phi_m$ is homogeneous of degree $m$ and increasing in
each argument, by the factorization
\[
 \Phi_m(a,b)=(ab)^{m-17/10}
 \left(\frac{ab}{a+b}\right)^{17/5-m}.
\]
Thus on such a square $\Phi_{m_{ij}}(y_i,y_j)\gtrsim_L P$.
Both estimates use the inclusion $Q_\delta(s)\subset Q$.

By Lemma~\ref{loc:center} and \eqref{loc:CR} there is a constant
$K_L\ge1$ such that, with $e=K_L E_{ij}$,
\begin{align*}
 |A_i(s,0)|&\le e &&(s\in \mathcal{H}_i),\\
 |A_j(s,0)|+|C_i(s,0)-C_j(s,0)|+|\partial_X C_i(s,0)|
 &\le e &&(s\in \mathcal{H}_i\cap \mathcal{H}_j).
\end{align*}
The derivative bound uses $\partial_X C_i=\partial_V A_i$ and
costs $\delta^{-2}$, whereas the values cost only $\delta^{-1}$.
If $e\ge1/12$, any unit ratio gives \eqref{loc:pair}, since
$e_{ij}\le2$. Suppose $e<1/12$. On $\mathcal H_i$ one has
\[
 \left|\frac{\mathrm d}{\mathrm d s}|g_i(s)|\right|
 =|g_i(s)|\,|A_i(s,0)|\le e.
\]
Start at a point of modulus one. A first decrease to $1/2$ in
either direction along $I$ would imply $1/2\le6e$, since
$|I|=6$. Thus $\mathcal H_i=I$. The second estimate now controls
$A_j$ everywhere on $\mathcal H_j$, so the same argument gives
$\mathcal H_j=I$.

Set $c=C_i(0,0)$. Integrating the derivative bound from $0$ to
$s\in I$ gives $|C_i(s,0)-c|\le3e$, hence $|C_j(s,0)-c|\le4e$.
For $k=i,j$ we obtain
\[
 |g_k'(s)-\ii\alpha_k c\,g_k(s)|
   =|g_k(s)|\,|A_k(s,0)+\ii\alpha_k(C_k(s,0)-c)|\le9e .
\]
Integrating the derivative of $\exp(-\ii\alpha_k c s)g_k(s)$
between $s_k$ and $s_k+\ell h_k$ gives
\[
 |\beta_{k\ell}-\beta_{k0}\exp(\ii c\ell\tau)|\le54e,
 \qquad \ell=1,2,
\]
because $\alpha_k h_k=\tau$. Since $|\beta_{k0}|\ge1/2$, this proves
\eqref{loc:pair} with $\omega_{ij}=\exp(\ii c\tau)$.

Each row of the matrix in \eqref{loc:analytic-bound} is $M_i\beta_i$.
Substituting \eqref{loc:pair} for the three pairs into
\eqref{loc:weighted-estimate} and using \eqref{loc:delta} bounds
the determinant in modulus by
\[
 C_L M_*^{1/40}\delta^{-4}\mathcal J
 \lesssim_L M_*^{1/40}\big(1+\log(1/M_*)\big)^8\mathcal J.
\]
For $r=\log(1/M_*)\ge0$, the inequality $1+r\le640\exp(r/640)$ gives
$(1+r)^8\le640^8M_*^{-1/80}$. This proves \eqref{loc:analytic-bound}
with the remaining power $1/80$.
\end{proof}

\subsection{Integration over space, frequency and time}

\begin{theorem}[Integrated determinant with a varying third input]\label{loc:integral}
For the inputs of Section~\ref{sec:heat} the determinant
\eqref{eq:pack} satisfies
\begin{equation}\label{loc:global}
 \int_1^\infty\int_{\R}\int_{\R/(2\pi\Z)}
 \sigma|\Delta_h(\sigma,x,\xi)|\dmu\dd x\,\frac{\dd t}{t}
 \lesssim \|f_1\|_{\ell^2}^2+\|f_2\|_{\ell^2}^2 .
\end{equation}
The implied constant is independent of $v$, $\tau$, the finite
supports and the number and locations of the jumps.
\end{theorem}
\begin{proof}
If either of the first two inputs vanishes, the determinant is zero.
Otherwise $B(x,t)>0$. Fix $(x,\xi,t)$ and extend the finite Gaussian
sums to entire functions of the spatial variable. Freeze each
denominator at the central point and put
\[
 F_i(z)=B_i(x,t)^{-1}U_i(x+\sigma z,\xi,t),
 \qquad (B_1,B_2,B_3)=(B,B,C_0).
\]
For $a=(n-x)/\sigma$ one has
\[
 \operatorname{Re}\big(-\alpha_i^2(z-a)^2/4\big)
 \le\alpha_i^2|z|^2/4-\alpha_i^2 a^2/8,
\]
since the difference is $\alpha_i^2(2\operatorname{Re} z-a)^2/8$.
On the disk $|z|\le4$ the first term on the right is at most $16$.
As $p_{d_i t}$ has prefactor $|\alpha_i|/(2\sqrt\pi\,\sigma)$,
\eqref{heat:pay} at $\epsilon=0$ yields $|F_i(z)|\le1$.

Set $x'=x+\sigma X$ and $\xi'=\xi+V/(2\sigma)$. Expanding the
Gaussian exponent in \eqref{loc:packet} gives
\begin{equation}\label{loc:rescaling}
 u_i(X,V)=
 \e^{\ii\alpha_i V x/(2\sigma)}
 \frac{U_i(x',\xi',t)}{B_i(x,t)}.
\end{equation}
Indeed, in the $n$th term the extra exponential is
$\exp(\ii\alpha_i V(x-n)/(2\sigma))$. Take
$Z_i(X,V)=B_i(x,t)/B_i(x',t)$. As $|x-x'|\le5\sigma$ on $Q$,
\eqref{heat:compare} bounds these weights below by an absolute
positive constant. Neither the prefactor nor the denominator in
\eqref{loc:rescaling} depends on $X$. Thus
\[
 y_i=X_i(x',\xi',t),\qquad
 A_i=\sigma a_i(x',\xi',t),\qquad C_i=\sigma c_i(x',\xi',t)
\]
with the same zero convention on both sides. In particular
$\mathfrak d(X,V)=t\mathcal D_0(x',\xi',t)$.

Apply Proposition~\ref{loc:analytic} with $s_i=v_i-\tau/\alpha_i$
and $h_i=\tau/\alpha_i$. All three samples of each row lie in
$[-2,2]\subset I$. The product of the three denominators is
$C_0B(x,t)^2$. Comparing $B(x,t)$ with $B(x',t)$ once more and
using $M_*^{1/80}\le1$ gives
\[
 |\Delta_h(\sigma,x,\xi)|
 \lesssim t\int_Q
 B(x+\sigma X,t)^2
 \mathcal D_0\big(x+\sigma X,\xi+V/(2\sigma),t\big)\dd X\dd V .
\]
Multiply by $\sigma/t$ and integrate in $x,\xi,t$. For fixed
$t,X,V$ the map $(x,\xi)\mapsto(x',\xi')$ preserves $\dd x\dmu$
on $\R\times(\R/(2\pi\Z))$. By Tonelli's theorem the result is at
most a constant times
\[
 |Q|\int_1^\infty\iint\sigma B(x,t)^2
       \mathcal D_0(x,\xi,t)\dmu\dd x\dd t .
\]
The last integral is bounded by \eqref{heat:diss}, proving
\eqref{loc:global}.
\end{proof}

For the moving truncations we need the additional power in
\eqref{loc:analytic-bound} when the third row is sparse. The next
lemma quantifies this improvement uniformly in the intervals on
which the coefficients are nonzero.

\begin{lemma}[Small local density]\label{le:thin}
Suppose $|f_i|\le\one_{E_i}$ and $|E_i|\le R$ for $i=1,2$. At
each site $j$, let $h_j(s)$ equal a fixed complex number of modulus
at most one on an interval of radii and vanish off it. Assume only
finitely many sites have nonzero coefficients. If $0<\delta\le1$
and
\[
 \#\{j\in[z,z+s):h_j(s)\ne0\}\le2\delta s
 \quad(s\ge1,\ z\in\R),
\]
then $\mathcal I(h)\lesssim R\delta^{1/80}$.
It suffices that the counting bound hold for almost every $s$,
simultaneously for all $z$.
\end{lemma}
\begin{proof}
The conclusion is immediate if either of the first two inputs
vanishes. At each site the variation in heat time is at most two.
Taking right limits at the finitely many interval endpoints leaves
the integral unchanged and preserves the counting bound almost
everywhere. The hypotheses of \eqref{heat:diss} are now satisfied.
Fix a radius $s$ for which the counting bound holds for
all $z$. Partition the line into $[x+ms,x+(m+1)s)$, $m\in\Z$. The
kernel of the third packet is $(s\sqrt\pi)^{-1}\exp(-(x-j)^2/s^2)$.
It follows that
\[
 |U_3(x,\xi,s^2)|\le
 \frac{2\delta}{\sqrt\pi}\sum_{m\in\Z}
 \exp\big(-(|m|-1)_+^2\big)\lesssim\delta .
\]
The bound holds for every real translate of $x$. Since $B_3=C_0$,
the normalized third profile in the proof of
Theorem~\ref{loc:integral} satisfies $M_3\lesssim\delta$.
In \eqref{loc:analytic-bound} we can therefore use
$M_*^{1/80}\le M_3^{1/80}\lesssim\delta^{1/80}$ uniformly in $x,\xi$
at almost every radius. With this uniform bound in place, the same
translations and integrations as in Theorem~\ref{loc:integral} give,
by \eqref{eq:measure},
\[
 \mathcal I(h)\lesssim\delta^{1/80}
 \big(\|f_1\|_{\ell^2}^2+\|f_2\|_{\ell^2}^2\big)
 \le 2R\delta^{1/80}.\qedhere
\]
\end{proof}
\section{The weighted heat inequality}\label{sec:weighted}
\shorthead{Weighted heat flow}

The right side of \eqref{loc:global} depends only on the two input
norms. To obtain a bound that reflects the sizes of all three
supports, we allow a different normalization for each row.
Proposition~\ref{pr:integrated} gives the resulting energy
inequality. Proposition~\ref{pr:bridge} converts it into a bound for
the determinant. The conversion uses two estimates, according to the
relative sizes of the normalized packets.

\subsection{Normalization and choice of potential}

In this section $t\ge1$, $\sigma=\sqrt t$, and the three sequences in
\eqref{heat:packet} are independent of $t$. Each has modulus at most
one and vanishes outside a prescribed finite nonempty set $E_l$ in row $l$. Zero
coefficients are allowed at any of its sites. For a nonnegative
finitely supported sequence $(m_n^0)_{n\in\Z}$ let $F$ equal $m_n^0$ on
$[n-1/2,n+1/2)$. Using the probability measure
$\dd\nu(\ell)=c\ell^{-13/2}\exp(-12/\ell)\dd\ell$ on $(0,\infty)$, set
\[
 Z_\ell=p_{\ell t}*F,\qquad Y=\int Z_\ell\dd\nu,\qquad
 J=\int\ell Z_\ell\dd\nu .
\]
The kernel calculation in Section~\ref{sec:heat} gives
$Y=K_t*F$ with $K_t(x)=c_1\sigma^{-1}(1+x^2/(48t))^{-6}$.
Here the convolution averages over the full unit cells.
The heat equation at each speed implies $Y_t=J_{xx}$. Indeed
$\|\partial_x^2p_{\ell t}\|_1\lesssim(\ell t)^{-1}$, so after
multiplication by $\ell$ the bound is uniform in the speed on every
compact time interval in $(0,\infty)$.

Designate one row $k$ and label the others $i,j$, preserving each
row's speed $d_l=\alpha_l^{-2}$. We call $k$ the sparse row and $i,j$
the dense rows. These labels describe the choice of weights and
impose no ordering on the sizes of the supports. Fix
$0<\varepsilon\le1/4$ and $0<\eta\le\varepsilon/200$.
Here $\eta$ is an exponent parameter. The step in the determinant
\eqref{eq:pack} is denoted by $\tau$ throughout. We use either
column of the following table, with the absolute constant $C$ fixed
by Lemma~\ref{le:caps}.
\begin{equation}\label{eq:table}
\begin{array}{c|cc}
 &\text{Designated support}&\text{Large output set}\\ \hline
 S &\lambda_0+Y &1+Y\\
 z&S/2&u\\
 (B_i,B_j,B_k)/C &(1,1,S)&(\sqrt{wS},\phi,uS)\\
 W&S^{1-\varepsilon}&u^{1-\varepsilon}\sqrt w\, S^{3/2}\phi
\end{array}
\end{equation}
Write $\chi_E$ for the indicator of the union of the unit cells
centered at sites of $E$. In the first column $0<\lambda_0\le1$,
$F=\chi_{E_k}$ for the prescribed support $E_k$ of the sparse row,
and we set $d=0$, $\phi=1$. The inequalities $0\le Y\le1$ give $0<z\le1$.
In the second column $0<u\le w\le1$, and for the three prescribed
supports we require
\[
 F\ge w^{-1}\chi_{E_i},\qquad F\ge\chi_{E_j},\qquad
 F\ge u^{-1}\chi_{E_k}.
\]
Assume also that $E_j$ lies in a nonempty closed set $G$ with
$|G^c|<\infty$. Define
\[
 d(x)=\operatorname{dist}(x,G),\qquad
 \phi(x,t)=\left(\frac{t}{\max(t,d(x)^2)}\right)^5 .
\]
In Section~\ref{sec:static} we choose $G$ before fixing any
coefficients. Both normalizations are designed to give the product
identity
\begin{equation}\label{eq:normalizers}
 B_iB_jB_k=C^3 z^\varepsilon W
 \begin{cases}
  2^\varepsilon &\text{in the first column},\\
  1 &\text{in the second column}.
 \end{cases}
\end{equation}

Choose $n_l\in E_l$ in each row. As in Section~\ref{sec:heat}, we add
a second component to prevent zeros during differentiation. For
$0<\kappa\le1$ let
\[
 V_l=\left(U_l,\ \kappa p_{d_lt}(x-n_l)\e^{-\ii\alpha_l n_l\xi}\right),
 \quad X_l=\|V_l\|/B_l,\quad
 (A,B,D)=(X_i,X_j,X_k).
\]
We also use the adjusted denominators
$\widetilde B_i=B_i$, $\widetilde B_j=B_j$ and
$\widetilde B_k=B_k/z$. Thus $\widetilde B_k$ equals $2C$ or $CS$.
The adjusted amplitudes $Y_l=\|V_l\|/\widetilde B_l$ are
$A,B,zD$ in that order. The symbol $Y$ without an index always
denotes the heat mixture.

\begin{lemma}[Uniform bounds for the normalized packets]\label{le:caps}
The constant $C$ in \eqref{eq:table} can be chosen so that
$X_l\le1$ and
\begin{equation}\label{eq:angle}
 \sigma\int\big(A^2+B^2+(zD)^2\big)\dmu\le 3 .
\end{equation}
The scalar functions $\zeta\mapsto U_l(x+\sigma\zeta,\xi,t)/B_l(x,t)$
have modulus at most one on $|\zeta|\le4$.
For $|x-x'|\le5\sigma$ all the denominators, $W$ and $z$ at $x$ and
$x'$ are comparable with absolute constants.
\end{lemma}
\begin{proof}
Put $k_\sigma(y)=\sigma^{-1}(1+y^2/(48t))^{-6}$. Since $\sigma\ge1$,
the values of $k_\sigma$ on any unit interval are comparable. Hence
\[
 \sum_{n\in E}k_\sigma(x-n)\lesssim(k_\sigma*\chi_E)(x)
 \lesssim \min\{1,c_E Y(x,t)\}
 \quad\text{if }\chi_E\le c_E F.
\]
The bound by a constant holds also for $E=\Z$, by integration of
$k_\sigma$. With $a=(n-x)/\sigma$ we have
\[
 \operatorname{Re}(-\alpha_l^2(\zeta-a)^2/4)
 \le\alpha_l^2|\zeta|^2/4-\alpha_l^2a^2/8 .
\]
For $|\zeta|\le4$ this bounds the norm of each vector summand at
$x+\sigma\zeta$ by a constant times
$k_\sigma(x-n)\exp(-(x-n)^2/(16t))$. Here we used
$1\le|\alpha_l|\le2$ and absorbed the polynomial factor in the
Gaussian. For $n\in G$ the exponential is bounded by
$\exp(-d(x)^2/(16t))\lesssim\phi^2$. Thus in the first column the
sums of the norms in rows $i,j,k$ are bounded by constant multiples
of $1,1,Y$, respectively. In the second they are bounded by
constant multiples of $\min(1,wS),\phi^2,uS$. Since
$\min(1,wS)\le\sqrt{wS}$ and $\phi^2\le\phi$, these bounds prove
both pointwise assertions for sufficiently large $C$.

Let $E$ be the prescribed support of row $l$, so that $n_l\in E$
even if its scalar coefficient vanishes. Orthogonality in $\xi$ gives
\[
 \sigma\int\|V_l\|^2\dmu
 \le2\sigma\sum_{n\in E}p_{d_lt}(x-n)^2
 \le2\sum_{n\in E}p_{d_lt}(x-n).
\]
The last inequality uses $\sigma p_{d_lt}\le|\alpha_l|/(2\sqrt\pi)
\le1$. The same bounds on the sums apply to the positive Gaussians
on the right, by taking every scalar coefficient equal to one.
In the first column the adjusted denominators are $C,C,2C$.
In the second their squares are $C^2wS,C^2\phi^2,C^2S^2$, and
$uS\le S^2$. Dividing gives \eqref{eq:angle} after increasing $C$
once. Finally, $|K_t'|\lesssim K_t/\sigma$ gives
$|\partial_x\log S|\lesssim1/\sigma$. The distance function is
$1$-Lipschitz, so $\log\phi$ is locally absolutely continuous with
$|\partial_x\log\phi|\le10/\sigma$ almost everywhere. Integrating
over intervals of length at most $5\sigma$ proves the comparisons.
\end{proof}

The potential has two parts. The first uses the full sparse amplitude
$D$, always paired with a dense row. The second consists of the six
terms of Section~\ref{sec:heat} at the adjusted amplitudes.
Set
\[
 m=2+\eta,\quad p_*=2-\eta/2,\quad b_*=17/10,\quad E=2p_*-m,
 \quad K_0=3208\cdot32^4+2 .
\]
Let $P(A,B)=(AB)^{p_*}(A+B)^{-E}$, $Q(A,D)=A^mD^{b_*}$, and set
$K=\big(1214+2(10+14400/\eta)\big)/\eta$.
With the original $m_l,m_{lr},\Phi$ of \eqref{heat:density}, define
\begin{equation}\label{eq:potential}
\begin{aligned}
 \mathcal V={}& K(A^m+B^m)+P(A,B)+Q(A,D)+Q(B,D)\\
 &+2K_0\sum_lY_l^{m_l}+\sum_{l<r}\Phi_{m_{lr}}(Y_l,Y_r).
\end{aligned}
\end{equation}
We extend all terms continuously to the axes. For $\kappa>0$ put
\[
 \ell_l=\log\|V_l\|,\quad a_l=\partial_x\ell_l,\quad
 c_l=(2t)^{-1}\partial_\xi\ell_l,\quad
 H_l=\|V_{l,x}\|^2/\|V_l\|^2-
      |\langle V_{l,x},V_l\rangle|^2/\|V_l\|^4 .
\]
The dissipation $\mathcal D_\kappa^{\,w}$ is the sum obtained from
\eqref{eq:potential} as follows. For each single power omit its
numerical coefficient and multiply the power by $a_l^2$. Multiply
each pair term on rows $l,r$ by $a_l^2+a_r^2+(c_l-c_r)^2$.
Thus the amplitudes include the denominators, while the derivatives
$a_l,c_l$ are those of the packets alone. Define
\[
 \mathcal E_\kappa(t)=\iint\sigma W\mathcal V\dmu\dd x,\qquad
 \mathcal B=(S_x/S)^2+(J_x/S)^2+(\phi_x/\phi)^2+|\phi_t/\phi|.
\]

\begin{proposition}[Integrated weighted inequality]\label{pr:integrated}
For either choice in \eqref{eq:table} and $1\le t_0<t_1<\infty$,
\begin{equation}\label{eq:integrated}
 \mathcal E_\kappa(t_1)
 +\frac{\eta}{200}\int_{t_0}^{t_1}\iint
  \sigma W\mathcal D_\kappa^{\,w}\dmu\dd x\dd t
 \le \mathcal E_\kappa(t_0)
 + C_\eta \int_{t_0}^{t_1}\int_\R W\mathcal B\dd x\dd t .
\end{equation}
The constant depends only on $\eta$.
\end{proposition}

\subsection{Fluxes and the integrated inequality}

\begin{proof}[Proof of Proposition~\ref{pr:integrated}]
We first separate the derivatives of the packets from those of the
normalizing factors. Let $\Psi$ be any term in $W\mathcal V$,
including its coefficient. Label the participating rows $1,2$
locally, retaining their speeds. Let $s_0=\log S$,
$r_0=\log\phi$. Write $b_1^\sharp,b_2^\sharp$ for the logarithms
of the participating denominators and $w_0$ for the logarithm of
the common weight including the coefficient. These are affine
functions of $s_0,r_0$. An adjusted sparse row uses $B_k/z$ as
denominator. Put $U=\ell_1-b_1^\sharp$, $V=\ell_2-b_2^\sharp$.
The general form is
\[
 \log\Psi=w_0+p_1U+p_2V-E_0\log(\e^U+\e^V).
\]
For a single power use $p_2=E_0=0$, so that the choice of the second
row is immaterial. For a mixed power $Q$ use $E_0=0$. Set
\[
 \theta=\frac{\e^U}{\e^U+\e^V},\quad
 L=p_1-E_0\theta,\quad R=p_2-E_0(1-\theta),\quad
 k_0=E_0\theta(1-\theta),\quad M=L+R .
\]
The degree $M=p_1+p_2-E_0$ is constant and the two logarithmic row
derivatives are $\lambda_1=L,\lambda_2=R$. For coordinates $h,l$
among $\ell_1,\ell_2,s_0,r_0$ put
$u_h=(\partial_h\Psi)/\Psi$ and
$H_{hl}=(\partial_h\partial_l\Psi)/\Psi$.
Differentiation gives
\begin{equation}\label{eq:hess}
 u_h=(w_0)_h+LU_h+RV_h,\qquad
 H_{hl}=u_hu_l-k_0(U_h-V_h)(U_l-V_l).
\end{equation}
In particular the row block has entries $L^2-k_0, LR+k_0, R^2-k_0$
and its row sums are $M\lambda_l$. In subscripts below we abbreviate
$s_0,r_0$ by $s,r$ and index the two row coordinates by $1,2$.

Set $\gamma=1-1/M$ and $j_0=J_x/S$. Introduce fluxes
\[
 \mathcal X_\Psi=\sigma\Psi\Big(\gamma\sum_l d_l\lambda_l a_l+u_sj_0\Big),
 \qquad
 \mathcal Z_\Psi=\frac{\sigma\Psi}{2Mt}\sum_l\lambda_l c_l.
\]
All sums are over the participating rows. Wherever $s_0,r_0$ are
differentiable, the local identity is
\begin{equation}\label{eq:flux}
 \frac{\partial_t(\sigma\Psi)-\partial_x\mathcal X_\Psi+
       \partial_\xi\mathcal Z_\Psi}{\sigma\Psi}
 =\mathfrak q_\Psi+\mathfrak e_\Psi+
       (2/M-1)\sum_l d_l\lambda_l H_l ,
\end{equation}
where $H_l$ with one subscript is the nonnegative row quantity above, and
\begin{align}
 \mathfrak q_\Psi={}&d_1\big[L-\gamma(L^2-k_0)\big]a_1^2+
 d_2\big[R-\gamma(R^2-k_0)\big]a_2^2\notag\\
 &-\gamma(d_1+d_2)(LR+k_0)a_1a_2
       -\frac{LR+k_0}{M}(c_1-c_2)^2,\label{eq:principal}\\
 \mathfrak e_\Psi={}&-\gamma\sum_l d_l a_l
    \big(H_{ls}\partial_xs_0+H_{lr}\partial_xr_0\big)+u_r\partial_tr_0\notag\\
 &+j_0\Big((u_s-H_{ss})\partial_xs_0-H_{sr}\partial_xr_0
        -\sum_l H_{ls}a_l\Big).\label{eq:external}
\end{align}
To verify the identity, observe that \eqref{heat:law} and
\eqref{heat:lap} hold for $V_l$ since the auxiliary Gaussian has
frequency $-\alpha_l n_l$. The quantity $b_l$ in \eqref{heat:law}
satisfies $d_l b_l^2=c_l^2$. Differentiating the two fluxes uses
$\partial_h(\Psi\lambda_l)=\Psi H_{lh}$ for each coordinate $h$.
The second derivatives of the row logarithms that remain on the
left of \eqref{eq:flux} are
\[
 \frac1M\sum_l\lambda_l\left(d_l\ell_{l,xx}
                             +\frac{\ell_{l,\xi\xi}}{4t^2}\right).
\]
By \eqref{heat:lap} and $\sum_l\lambda_l=M$, their constant part
cancels $\sigma'/\sigma$. Adding the remaining part to
$-\sum_l d_l\lambda_l H_l$ gives the last term of \eqref{eq:flux}.
It is nonpositive since $M>2$ and $p_1,p_2\ge E_0$ for each term.
The row sums of the Hessian block reduce the angular quadratic form to
\[
 -\sum_l\lambda_l c_l^2+M^{-1}\sum_{l,m'}H_{lm'}c_lc_{m'}
 =-M^{-1}(LR+k_0)(c_1-c_2)^2.
\]
The spatial quadratic form follows from the row block of
\eqref{eq:hess}, with the two mixed derivatives contributing
$-\gamma(d_1+d_2)H_{12}a_1a_2$. Finally,
$\partial_t s_0=J_{xx}/S=\partial_x j_0+j_0\partial_xs_0$.
The term $u_s\partial_x j_0$ cancels its counterpart in the spatial
flux. The derivative of $\Psi u_s$ contributes
$-j_0(\sum_l H_{ls}a_l+H_{ss}\partial_xs_0+H_{sr}\partial_xr_0)$,
giving \eqref{eq:external}. This choice of spatial flux avoids
second derivatives of the distance function.

\emph{The principal quadratic forms.}
We prove
\begin{equation}\label{eq:comp}
 \sum_\Psi\Psi\mathfrak q_\Psi
       \le -(\eta/100)W\mathcal D_\kappa^{\,w}.
\end{equation}
For the last six terms of \eqref{eq:potential}, apply the algebra
of Lemma~\ref{heat:compensate} with $X_l$ replaced by $Y_l$.
Indeed, the quotients in \eqref{eq:principal} agree with those of
the lemma, and the coefficient of each single power is $2K_0$.
Since $0<Y_l\le1$, these terms give the stronger factor $1/100$.
For the first five terms we suppress the common factor $W$.

Consider first $P(A,B)$. With $\theta=A/(A+B)$ we have $M=m$,
$0\le L,R\le2$, $p_*-E=3\eta/2$ and
\[
 LR+k_0=p_*(p_*-E)+(E^2+E)\theta(1-\theta)\in[\eta,6].
\]
In particular the coefficient of the relative phase square is at
most $-\eta/m$. For the first diagonal coefficient at $\theta=0$
we have $\gamma p_*-1=\eta(1-\eta)/(2(2+\eta))$, whence
$p_*-\gamma p_*^2\le-\eta/10$. Its change before multiplication
by $d_1$ is
\[
 -E\theta+\gamma E\theta(p_*+L+1-\theta)\le10\theta .
\]
As $1/4\le d_l\le1$, the two diagonal coefficients are therefore at
most $-\eta/40+10\theta$ and $-\eta/40+10(1-\theta)$.
Bound the mixed term by $12|a_1a_2|$ and split this bound in
proportions $\theta$ and $1-\theta$. For the first part use
\[
 12|a_1a_2|\le(14400/\eta)a_1^2+(\eta/400)a_2^2,
\]
and for the second interchange the two variables.
Since $\eta/40-\eta/400\ge\eta/100$, we can retain $\eta/100$
of each of the three squares in the dissipation. The remaining
positive terms are bounded by
\[
 (10+14400/\eta)P\big(\theta a_1^2+(1-\theta)a_2^2\big)
 \le (10+14400/\eta)(A^m a_1^2+B^m a_2^2).
\]
Indeed $P\theta/A^m=\theta^{p_*+1-m}(1-\theta)^{p_*}\le1$
since $p_*+1-m=1-3\eta/2>0$, and the other estimate is symmetric.

For $Q(A,D)$ take $L=m$, $R=b_*$ and $k_0=0$ with the sparse row
second. Then $\gamma=1-1/(m+b_*)\ge7/10$. The first diagonal
coefficient is nonpositive, the second is at most
$b_*(1-7b_*/10)/4\le-8/100$, and the phase coefficient
$-mb_* /(m+b_*)$ is at most $-1/2$. The mixed term is bounded by
\[
 11|a_1a_2|\le605a_1^2+a_2^2/20 .
\]
After retaining $\eta/100$ of each square the remainder is at most
$606 A^m a_1^2$, since $Q(A,D)\le A^m$. The same bound with $B$
holds for the other mixed pair.

For a dense single power \eqref{eq:principal} reduces to
$-m\eta d_l a_l^2\le-(\eta/2)a_l^2$. Upon adding all five terms,
the coefficient of each dense power times its radial square, apart
from the dissipation already retained for the pairs, is at most
\[
 -K\eta/2+606+(10+14400/\eta)=-1.
\]
This proves \eqref{eq:comp}.

\emph{Derivatives of the normalizing factors.}
For $h,g\in\{s,r\}$ the table gives $|(w_0)_h|\le2$ and
$|(b_l^\sharp)_h|\le1$. Using $|L|,|R|,|k_0|\le4$ in
\eqref{eq:hess} yields $|u_h|\le10$, $|H_{lh}|\le48$ for a row
coordinate $l$, and $|H_{hg}|\le116$. For $\delta_0>0$ use
$48|xy|\le\delta_0 x^2+576y^2/\delta_0$ on the six row products in
\eqref{eq:external}. Each radial square appears at most three times,
and each external spatial square at most twice. The two remaining
spatial products are bounded together by
\[
 126|j_0|(|\partial_xs_0|+|\partial_xr_0|)
 \le126(j_0^2+|\partial_xs_0|^2+|\partial_xr_0|^2).
\]
The time term satisfies $|u_r\partial_t r_0|\le10|\phi_t/\phi|$. Thus
\[
 \mathfrak e_\Psi\le
 3\delta_0\sum_{l}a_l^2+
 (126+1152/\delta_0)\mathcal B .
\]
For a single power only one row occurs in the sum.
Choose $\delta_0=\eta/(600K_*)$, where $K_*=\max(1,K,2K_0)$.
By the definition of $\mathcal D_\kappa^{\,w}$, summing the first
term with weights $\Psi$ gives at most
$3\delta_0 K_* W\mathcal D_\kappa^{\,w}
=(\eta/200)W\mathcal D_\kappa^{\,w}$.
Thus \eqref{eq:flux} and \eqref{eq:comp}, with
$\mathcal X=\sum_\Psi\mathcal X_\Psi$ and
$\mathcal Z=\sum_\Psi\mathcal Z_\Psi$, give
\begin{equation}\label{eq:local}
 \partial_t(\sigma W\mathcal V)-\partial_x\mathcal X+
 \partial_\xi\mathcal Z+\frac{\eta}{200}\sigma W\mathcal D_\kappa^{\,w}
 \le C_\eta\sigma W\mathcal V\mathcal B .
\end{equation}
This holds for almost every $(x,t)$ simultaneously for all angles.

\emph{Integration of the flux inequality.}
To estimate the right side of \eqref{eq:local}, observe that
\begin{equation}\label{eq:potbound}
 \mathcal V\lesssim_\eta A^2+B^2+(zD)^2.
\end{equation}
In fact $P=P\theta+P(1-\theta)\le A^m+B^m$,
$Q(A,D)+Q(B,D)\le A^m+B^m$, and
$\Phi_{m_{lr}}(Y_l,Y_r)\le(Y_l+Y_r)^{m_{lr}}$.
All degrees exceed two and all amplitudes are at most one.
Since $W$ and $\mathcal B$ are independent of $\xi$,
\eqref{eq:angle} now gives
\[
 \int \sigma W\mathcal V\mathcal B\dmu
 \lesssim_\eta W\mathcal B.
\]

Fix $\kappa>0$ and integrate on
$[-N,N]\times[0,2\pi]\times[t_0,t_1]$. On this box the auxiliary
components bound the packet norms away from zero. The cutoff and
its logarithm are Lipschitz, even across the graph $t=d(x)^2$,
which has measure zero by Fubini's theorem. The spatial flux
contains $J_x/S$ and no derivative of $d$. Thus its sections in
$x$ and the time sections of the energy density are absolutely
continuous. We may integrate each derivative in \eqref{eq:local}
by the fundamental theorem of calculus. Periodicity cancels the
angular flux. The remaining boundary term on the right is
\[
 \int_{t_0}^{t_1}\int
 \big(\mathcal X(N,\xi,t)-\mathcal X(-N,\xi,t)\big)\dmu\dd t .
\]

To pass to the line, use Young's inequality and
$\|\partial_xp_{\ell t}\|_1\lesssim(\ell t)^{-1/2}$ to obtain, for
$p=2,\infty$,
\[
 \|Y_x(\cdot,t)\|_p+\|J_x(\cdot,t)\|_p
 \lesssim t^{-1/2}\|F\|_p
 \int_0^\infty(\ell^{-1/2}+\ell^{1/2})\dd\nu(\ell).
\]
The speed integral is finite.
On the time slab, $S$ is bounded below by $\lambda_0$ or by $1$, and
$Y\le\|F\|_\infty$. In the second column $d(x)\le |G^c|$,
so $\phi$ is bounded away from zero. Thus $J_x/S$, the denominators,
their reciprocals and $W$ are bounded for fixed data.
On this slab each packet and its spatial derivative are bounded
uniformly in angle by a constant depending on the data and $t_1$
times $\exp(-x^2/(16t_1))$, by finite support. Every pair weight is
bounded by each participating amplitude. For example
\[
 P/A=A^{p_*-1}B^{p_*}(A+B)^{-E}
 \le A^{p_*-1}B^{p_*-E}\le1 .
\]
The same argument applies to $\Phi_{m_{lr}}$, since
$17/10-(17/5-m_{lr})>0$. For $Q$ both exponents exceed one.
Consequently $\|V_l\||a_l|\le\|\partial_x V_l\|$ gives the same
Gaussian decay for the spatial flux. The boundary integral tends
to zero. Monotone convergence applies to the energy, dissipation
and error over the increasing boxes. The derivative estimate with $p=2$ bounds the part of
the error involving $S_x$ and $J_x$. The logarithmic derivatives of
$\phi$ are bounded and supported in $G^c$, of finite measure.
The initial energy is finite by the same Gaussian bounds. The
resulting inequality therefore proves finiteness also on the left
of \eqref{eq:integrated}.
\end{proof}

\subsection{The determinant estimate}

\begin{proposition}[Weighted determinant estimate]\label{pr:bridge}
For the determinant in \eqref{eq:pack} with fixed coefficients,
either normalization in \eqref{eq:table} gives
\begin{equation}\label{eq:weightedbridge}
 \mathcal I(h)\lesssim_\eta
 \liminf_{\kappa\downarrow0}\mathcal E_\kappa(1)
 +\int_1^\infty\int_\R W\mathcal B\dd x\dd t .
\end{equation}
The bound is uniform for $|v|\le1$ and $0<\tau\le1$.
\end{proposition}
\begin{proof}
Define $\mathcal D_0^{\,w}$ term by term using the scalar packets.
When any participating packet vanishes, assign zero to that term.
Elsewhere the term is the limit of its regularizations. In
\eqref{eq:integrated} take $t_0=1$, discard the terminal energy
and let $\kappa\downarrow0$ along a sequence realizing the lower
limit in \eqref{eq:weightedbridge}. The terms in the dissipation are
nonnegative, so Fatou's lemma and then monotone convergence as
$t_1\to\infty$ give
\[
 \int_1^\infty\iint\sigma W\mathcal D_0^{\,w}\dmu\dd x\dd t
 \lesssim_\eta \liminf_{\kappa\downarrow0}\mathcal E_\kappa(1)
 +\int_1^\infty\int_\R W\mathcal B\dd x\dd t .
\]

It remains to prove a local estimate at fixed $(x,\xi,t)$. Freeze
the denominators at $(x,t)$ in the entire profiles
\[
 F_l(\zeta)=U_l(x+\sigma\zeta,\xi,t)/B_l(x,t).
\]
Let $M_l=\max_{[-3,3]}|F_l|$. For the rest of this proof use
$A,B,D$ for these maxima, ordering the two dense rows so that
$M_i=A\ge B=M_j$ and writing $M_k=D$. The labels move with the
denominators and the original speeds. The determinant changes at most
by a sign under this relabeling. By Lemma~\ref{le:caps} the maxima
are at most one, and we may assume all are positive since a zero
maximum gives a zero row. Write
\[
 x'=x+\sigma X,\qquad \xi'=\xi+V/(2\sigma),\qquad
 \mathcal J_w=t\int_{[-5,5]^2}
       \mathcal D_0^{\,w}(x',\xi',t)\dd X\dd V .
\]
We will prove the local bound
\begin{equation}\label{eq:target}
 z^\varepsilon\frac{|\Delta_h|}{B_iB_jB_k}\lesssim_\eta\mathcal J_w.
\end{equation}

The factors $z,B_i,B_j,B_k$ on the left are evaluated at $(x,t)$. We may assume $\mathcal J_w<\infty$.
With the profiles above take the weights of \eqref{loc:density} to be
$Z_l(X,V)=B_l(x,t)/B_l(x',t)$. These ratios are bounded above and
below by positive absolute constants. By \eqref{loc:rescaling},
\[
 y_l=X_l(x',\xi',t),\qquad A_l=\sigma a_l(x',\xi',t),\qquad
 C_l=\sigma c_l(x',\xi',t)
\]
for the scalar packets, with the same convention at zeros. In
particular the local squares carry exactly the factor $t$ in
$\mathcal J_w$. Differentiation in $X$ acts on the profile with
its denominator held fixed.

\emph{Case $A\ge z^{160}$.}
Use the normalized samples
\[
 \beta_{lq}=F_l\big(v_l+(q-1)\tau/\alpha_l\big)/M_l,\qquad q=0,1,2.
\]
All sample points lie in $[-2,2]$, and the step times $\alpha_l$
equals $\tau$ in every row. Put $T=1+\log(1/\min(B,D))$ and
$\delta=(200\e^6 T^2)^{-1}$ as in \eqref{loc:delta}. We claim that
for the pairs $AB$ and $AD$ we can choose separate unit ratios in
\eqref{loc:error} such that
\begin{equation}\label{eq:pairs}
  P(A,B)e_{AB}^2+Q(A,D)e_{AD}^2\lesssim T^8\mathcal J_w.
\end{equation}
The key point is to start both comparisons with row $i$, even if
$D>A$. Indeed $P(A,B)\le A^m$ by $B\le A$ and $E\ge0$, and
$Q(A,D)\le A^m$ by $D\le1$. Both functions increase in each argument.
For $P$ this follows from
\[
 P(A,B)=(AB)^{3\eta/2}
                 \left(\frac{AB}{A+B}\right)^{2-2\eta}.
\]
Put $\mathcal P_{ij}=P(A,B)$ and $\mathcal P_{ik}=Q(A,D)$.
Fix $l\in\{j,k\}$ and, as in Section~\ref{sec:local}, let
$\mathcal H_r=\{s\in[-3,3]\mid |F_r(s)|\ge M_r/2\}$ for each row $r$.
By \eqref{loc:lower} we have $y_r\gtrsim M_r$ on $Q_\delta(s)$
whenever $s\in\mathcal H_r$. The single power of row $i$ in the
dissipation therefore gives
\[
 \mathcal P_{il}\int_{Q_\delta(s)} A_i^2\dd X\dd V\lesssim\mathcal J_w
 \qquad(s\in\mathcal H_i).
\]
For $s\in\mathcal H_i\cap\mathcal H_l$, monotonicity and homogeneity of
the pair weight, of degree at most four, give
\[
 \mathcal P_{il}\int_{Q_\delta(s)}
 \big(A_i^2+A_l^2+(C_i-C_l)^2\big)\dd X\dd V\lesssim\mathcal J_w .
\]
These bounds apply on every such square since $Q_\delta(s)\subset[-5,5]^2$.
By Lemma~\ref{loc:center} and \eqref{loc:CR} we have
$|A_i(s,0)|\le e$ on $\mathcal H_i$ and
\[
 |A_l(s,0)|+|C_i(s,0)-C_l(s,0)|+|\partial_X C_i(s,0)|\le e
 \quad(s\in\mathcal H_i\cap\mathcal H_l),
\]
where $e=C_1\delta^{-2}(\mathcal J_w/\mathcal P_{il})^{1/2}$ with an absolute
$C_1$. If $e<1/12$, the modulus of $F_i/M_i$ cannot drop from one to
$1/2$ on an interval of length six, since its derivative up to the
first such drop is bounded by $e$. Thus $\mathcal H_i=[-3,3]$.
Applying the second bound now gives $\mathcal H_l=[-3,3]$ as well.
Integrating along the real axis as in \eqref{loc:pair} gives error
$O(e)$ with ratio $\exp(\ii\tau C_i(0,0))$. If $e\ge1/12$, any
unit ratio gives error at most $2$. Squaring these estimates and
using $\delta^{-4}\lesssim T^8$ proves \eqref{eq:pairs}.

Taking row $i$ as the pivot in \eqref{loc:pivot} bounds the left
side of \eqref{eq:target} by
\[
 96 z^\varepsilon ABD\,e_{AB}e_{AD}
 \lesssim z^\varepsilon T^8\frac{ABD}{\sqrt{P(A,B)Q(A,D)}}\mathcal J_w .
\]
Since $A+B\le2A$,
\[
 \frac{(ABD)^2}{P(A,B)Q(A,D)}
 = A^{2-p_*-m} B^{2-p_*}D^{2-b_*}(A+B)^E
 \le 4A^{-5\eta/2}B^{\eta/2}D^{3/10}.
\]
Now $A\ge z^{160}$ and $200\eta\le\varepsilon$ imply
$z^\varepsilon A^{-5\eta/4}\le z^{\varepsilon-200\eta}\le1$.
The remaining factor is bounded by
$2T^8\min(B,D)^{\eta/4}\lesssim_\eta1$, as required.

\emph{Case $A<z^{160}$.}
Replace $F_k$ by $z(x,t)F_k$, leaving the two dense profiles
unchanged. The new profiles still satisfy the unit bound on the
disk of radius four. Use the original row order and the ratios
$Z_l(X,V)=\widetilde B_l(x,t)/\widetilde B_l(x',t)$, which satisfy
the same uniform comparison by Lemma~\ref{le:caps}.
Then $y_l=Y_l(x',\xi',t)$, including
$y_k=z(x',t)X_k(x',\xi',t)$. The logarithmic derivatives are
unchanged. Thus the integral in \eqref{loc:density} is precisely
the contribution of the six adjusted terms to $\mathcal J_w$.
Since $\min(A,B,zD)\le A<z^{160}$, Proposition~\ref{loc:analytic}
gives
\[
 z\,\frac{|\Delta_h|}{B_iB_jB_k}
 \lesssim \min(A,B,zD)^{1/80}\mathcal J_w\le z^2\mathcal J_w .
\]
Multiplying by $z^{\varepsilon-1}$ proves \eqref{eq:target}.

For both cases \eqref{eq:normalizers} now gives
$|\Delta_h|\lesssim_\eta W(x,t)\mathcal J_w$.
By Lemma~\ref{le:caps}, $W(x,t)\lesssim W(x',t)$ throughout the
square. Apply \eqref{eq:measure} and use Tonelli's theorem.
The factor $t$ in $\mathcal J_w$ cancels the denominator in
$\dd t/t$, and for fixed $t,X,V$ the translation
$(x,\xi)\mapsto(x',\xi')$ preserves Lebesgue measure times the
normalized angular measure. Hence
\[
 \mathcal I(h)\lesssim_\eta
 \int_1^\infty\iint\sigma W\mathcal D_0^{\,w}\dmu\dd x\dd t ,
\]
which completes the proof.
\end{proof}
\section{Static estimates and the common output set}\label{sec:static}\shorthead{Static estimates}

A moving truncation will require estimates for many choices of the
third coefficient on the same set. We first take $h$ independent of
scale. Theorem~\ref{th:static} selects an output set before the
coefficients are chosen and gives a second bound that improves as
the support of $h$ decreases.

Let $E_1,E_2,E_3\subset\Z$ be finite and nonempty. From now on
$A,B,H$ denote their cardinalities in this order. Put
\[
 R=\max(A,B,H),\qquad \lambda=\frac{\min(A,B,H)}{R}.
\]
Use \eqref{eq:pack} with $|f_i|\le\one_{E_i}$ for $i=1,2$ and
$|h|\le\one_{E_3}$. All estimates are uniform for $|v|\le1$ and
$0<\tau\le1$. We keep $0<\varepsilon\le1/4$ and set
$\eta=\varepsilon/200$. As in \eqref{eq:measure}, $\mathcal I(h)$
uses $\dd s\dd x\dd\xi$ with $s=\sqrt t$, whereas the heat
inequality uses $\dmu=\dd\xi/(2\pi)$ on a period.

\subsection{Entropy and the estimate for a designated support}

Let $M_i(x)$ be the angular mean of $Y_i^2$ at $t=1$, including the
auxiliary component. For a row with prescribed support $E$ and
auxiliary site in $E$, orthogonality gives
\begin{equation}\label{eq:rowmass}
 M_i(x)\le \frac{2}{\widetilde B_i(x,1)^2}
                \sum_{n\in E}p_{\alpha_i^{-2}}(x-n)^2 .
\end{equation}
Indeed, the frequencies $-\alpha_i n$ are distinct within a row, and
the squared norm of the coefficient at a site is at most two.
Since the unadjusted sparse amplitude in \eqref{eq:potential}
occurs only with a dense power, \eqref{eq:potbound} gives
\[
 \int_0^{2\pi}\mathcal V(x,\xi,1)\dmu
       \lesssim_\eta \sum_{i=1}^3 M_i(x).
\]
By Proposition~\ref{pr:bridge} it suffices to bound the two quantities
\begin{equation}\label{eq:twocosts}
 \int_\R W(x,1)\sum_{i=1}^3 M_i(x)\dd x
 \quad\text{and}\quad
 \int_1^\infty\int_\R W\mathcal B\dd x\dd t .
\end{equation}
The bound on the first must be uniform in $0<\kappa\le1$.
In the second the angular integral in \eqref{eq:angle} has
already removed the heat radius.

The two choices of $W$ will use the single-speed dissipation
bound of Lemma~\ref{lem:speed} in Appendix~\ref{app:analytic}. Recall the notation of
Section~\ref{sec:weighted} for the heat averages $Z_\ell,Y,J$.
In particular $\int Z_\ell\dd x=\int Y\dd x=\int F\dd x$.
The density $c\ell^{-13/2}\exp(-12/\ell)$ of $\nu$ gives
\begin{equation}\label{eq:moments}
 \int_0^\infty \ell^\gamma\dd\nu(\ell)<\infty
                  \qquad(\gamma<11/2).
\end{equation}
At zero the exponential absorbs every power. At infinity the integrand
against $\dd\ell$ is $O(\ell^{\gamma-13/2})$. Since
$\|\partial_x p_{\ell t}\|_1\lesssim(\ell t)^{-1/2}$,
these moments justify taking the first spatial derivatives through
both averages for $t\ge1$.

We first use the column of \eqref{eq:table} with $\phi=1$.
For this estimate $R$ may be any common upper bound for the three
cardinalities, which will allow us to restrict one support without
changing $R$.

\begin{proposition}[One designated support]\label{prop:small}
Designate any row, let $L>0$ be the cardinality of its prescribed
support and put $\vartheta=L/R$. Then
\begin{equation}\label{eq:small}
 \mathcal I(h)
 \lesssim_\varepsilon R\vartheta^{1-\varepsilon}
                        \big(1+\log(1/\vartheta)\big)
 \lesssim_\varepsilon R\vartheta^{1-2\varepsilon}.
\end{equation}
\end{proposition}
\begin{proof}
Let $F$ be the indicator of the union of the unit cells of the
designated support, so $0\le Z_\ell,Y\le1$ and
$\int_\R Y(x,t)\dd x=L$. Take $\lambda_0=\vartheta$,
$S=\vartheta+Y$ and $W=S^{1-\varepsilon}$. All three adjusted
denominators are absolute constants. Integrating the Gaussian squares
in \eqref{eq:rowmass} gives $\int_\R\sum_i M_i\lesssim R$,
while \eqref{eq:angle} at $t=1$ gives $\sum_i M_i\le3$ pointwise.
Since $W\le\vartheta^{-\varepsilon}(\vartheta+Y)$, we can use the
integral bound for the term with $\vartheta$ and the pointwise bound
for the term with $Y$. This yields
\[
 \int_\R W(x,1)\sum_i M_i(x)\dd x
 \lesssim\vartheta^{-\varepsilon}(\vartheta R+L)
 \lesssim R\vartheta^{1-\varepsilon}.
\]

For the second integral in \eqref{eq:twocosts}, use the shifted entropy
\[
 \Psi_\vartheta(y)=(\vartheta+y)\log(1+y/\vartheta)-y,\qquad
 \Psi_\vartheta''(y)=\frac1{\vartheta+y}.
\]
Its derivative is $\log(1+y/\vartheta)$, so
$0\le\Psi_\vartheta(y)\le y\log(1+1/\vartheta)$ for $0\le y\le1$.
Lemma~\ref{lem:speed} gives
\[
 \int_1^\infty\int_\R
     \frac{|\partial_x Z_\ell|^2}{\vartheta+Z_\ell}\dd x\dd t
 \le \frac{L}{\ell}\log(1+1/\vartheta).
\]
For $j=0,1$ the weighted Cauchy--Schwarz inequality yields
\[
 \left|\int \ell^j\partial_x Z_\ell\dd\nu\right|^2
 \le S\int \ell^{2j}
           \frac{|\partial_x Z_\ell|^2}{\vartheta+Z_\ell}\dd\nu .
\]
The same $S$ occurs in both inequalities, since
$\int(\vartheta+Z_\ell)\dd\nu=S$. Adding, using $S\ge\vartheta$ and applying
Tonelli's theorem gives
\begin{align*}
 \int_1^\infty\int_\R W\mathcal B\dd x\dd t
 &=\int_1^\infty\int_\R
      S^{-1-\varepsilon}(Y_x^2+J_x^2)\dd x\dd t\\
 &\le \vartheta^{-\varepsilon}L\log(1+1/\vartheta)
                 \int_0^\infty(\ell^{-1}+\ell)\dd\nu(\ell).
\end{align*}
The integral is finite by \eqref{eq:moments}. Substituting $L=\vartheta R$
proves the first bound in \eqref{eq:small}. The second follows from
$\log(1/\vartheta)\le(\vartheta^{-\varepsilon}-1)/\varepsilon$.
\end{proof}

\subsection{Selection and estimates when the output set is largest}

Return to $R=\max(A,B,H)$. Suppose $A\le B\le H$ and put
$u=A/H$, $w=B/H$. We seek the extra factor $\sqrt w$ from the
second column of \eqref{eq:table}. With the unit-cell indicators
of Section~\ref{sec:weighted}, take
\[
 F=u^{-1}\chi_{E_1}+w^{-1}\chi_{E_2}+\chi_{E_3},
 \qquad \int_\R F=3H .
\]
Each summand has mass $H$. We use the whole set $E_3$ to form $F$,
even after restricting $h$ to a subset. Define
\[
 MF(y)=\sup_{r>0}\frac1{2r}\int_{y-r}^{y+r}F(x)\dd x,\quad
 G=\{y\in\R\mid MF(y)\le192\},\quad Z=E_3\cap G .
\]

\begin{lemma}\label{lem:retained}
The set $G$ is closed and nonempty, $|G^c|\lesssim H$ and
$\#Z\ge H/2$.
\end{lemma}
\begin{proof}
Each average at fixed radius is continuous in the center. Thus $G$
is closed and every superlevel set $\{MF>\lambda'\}$ is open.
The covering estimate in the proof of Lemma~\ref{heat:normal}
gives $|\{MF>\lambda'\}|\le 6(\lambda')^{-1}\int_\R F$
for $\lambda'>0$. In particular $|G^c|\lesssim H$, so
$G\ne\varnothing$.

If an open unit cell centered at $n$ contains a point $y$ with
$MF(y)\le48$, then $MF(n)\le192$. For radii below $1/2$ the average
at $n$ is the constant cell value, bounded by $96$ since the whole
cell is contained in $[y-1,y+1]$. For $r\ge1/2$ the interval of
radius $r$ at $n$ lies in the interval of radius $2r$ at $y$, again
giving an upper bound of $96$. Thus each discarded integer accounts
for a disjoint open cell in $\{MF>48\}$. Their number is at most
$6(3H)/48=3H/8\le H/2$.
\end{proof}

Let $d(x)=\operatorname{dist}(x,G)$ and take
\[
 S=1+Y,\qquad
 \phi(x,t)=\left(\frac{t}{\max(t,d(x)^2)}\right)^5,\qquad
 W=u^{1-\varepsilon}\sqrt w\,S^{3/2}\phi .
\]
We claim that
\begin{equation}\label{eq:majorerror}
 S^{3/2}\phi\lesssim1,\qquad
 \int_1^\infty\int_\R S^{3/2}\phi\,\mathcal B\dd x\dd t
       \lesssim H .
\end{equation}
Both bounds must be uniform in $\|F\|_\infty$, which may be as large
as a constant times $1/u$.

For every $y\in G$ and $q>0$ we have $(p_{q^2}*F)(y)\lesssim1$.
Indeed on $|z-y|\le q$ the kernel is $O(q^{-1})$ and the mass
is at most $384q$. On $2^jq<|z-y|\le2^{j+1}q$, $j\ge0$, the
corresponding bounds are $O(q^{-1}\e^{-4^j/4})$ and $384\cdot2^{j+1}q$.
These products are summable.

Given $x$, choose $y\in G$ with $|x-y|=d(x)$. Set $r=\sqrt{\ell t}$
and $q=\sqrt2(r+d(x))$. The inequality
$|z-y|^2\le2|z-x|^2+2d(x)^2$ implies
\[
 p_{r^2}(x-z)\le \e^{1/4}\frac{q}{r}\,p_{q^2}(y-z).
\]
Thus for every $\ell>0$,
\[
 1+Z_\ell(x,t)\lesssim1+\frac{d(x)}{\sqrt{\ell t}},
 \qquad S(x,t)\lesssim1+\frac{d(x)}{\sqrt t},
\]
where the second estimate uses \eqref{eq:moments}. Since
$\phi(1+d(x)/\sqrt t)^2\le4$, these inequalities imply
\begin{equation}\label{eq:localentropy}
 \phi S^2\lesssim1,\qquad
 \phi(1+Z_\ell)^2\lesssim1+\ell^{-1}.
\end{equation}
Since $S\ge1$, this proves the pointwise assertion of
\eqref{eq:majorerror}.

To control the spatial derivatives of $Y$ and $J$ we need an entropy
with linear growth, so that its integral depends only on the mass of
the source. Take
\[
 \Psi(y)=y-\log(1+y),\qquad
 0\le\Psi(y)\le y,\qquad \Psi''(y)=(1+y)^{-2}.
\]
By Lemma~\ref{lem:speed} the integral of
$|\partial_x Z_\ell|^2/(1+Z_\ell)^2$ over the entire region $t>1$
is at most $3H/\ell$. Jensen's inequality in the speed variable and
\eqref{eq:localentropy} now give
\begin{align*}
 S^{-1/2}\phi(Y_x^2+J_x^2)
 &\le\phi\int (1+\ell^2)|\partial_x Z_\ell|^2\dd\nu(\ell)\\
 &\lesssim\int (1+\ell^2)(1+\ell^{-1})
           \frac{|\partial_x Z_\ell|^2}{(1+Z_\ell)^2}\dd\nu(\ell).
\end{align*}
After integration in space and time the right side is bounded by
a constant times
$H\int(1+\ell^2)(1+\ell^{-1})\ell^{-1}\dd\nu(\ell)$, finite by
\eqref{eq:moments}. This controls the part of the error involving
$S_x$ and $J_x$.

It remains to bound the derivatives of the cutoff. The distance
is $1$-Lipschitz, and the graph $t=d(x)^2$ has measure zero.
Above the graph the derivatives of $\phi$ vanish. Below it we have
almost everywhere
\[
 \left|\frac{\phi_x}{\phi}\right|\le\frac{10}{d(x)},
 \qquad \frac{\phi_t}{\phi}=\frac5t .
\]
Write $q_0=t/d(x)^2<1$ in this region. Then $S^2\lesssim q_0^{-1}$
by the estimate for $S$ above, so $S^{3/2}\phi\lesssim
q_0^{17/4}\le q_0^4$. Hence
\[
 S^{3/2}\phi\left(\frac{\phi_x^2}{\phi^2}
                       +\frac{|\phi_t|}{\phi}\right)
 \lesssim q_0^4\left(\frac1{d(x)^2}+\frac1t\right)
 \lesssim \frac1{d(x)^2}.
\]
For fixed $x$ the times below the graph have length at most $d(x)^2$
and occur only for $x\in G^c$. Thus the integral of these terms is
$O(|G^c|)=O(H)$, proving \eqref{eq:majorerror}.

\begin{proposition}[The largest output set]\label{prop:major}
If $A\le B\le H$ and $Z$ is chosen above, then for every
$|h|\le\one_Z$,
\begin{equation}\label{eq:major}
 \mathcal I(h)\lesssim_\varepsilon H (A/H)^{1-\varepsilon}(B/H)^{1/2}.
\end{equation}
For $B\le A\le H$ the estimate holds with $A,B$ interchanged.
\end{proposition}
\begin{proof}
Use the second column of \eqref{eq:table} with
$(i,j,k)=(2,3,1)$ and prescribed supports $(E_2,Z,E_1)$, in that
order. Thus every site of row $j$, including the auxiliary site,
belongs to $G$. Since $Z\subseteq E_3$, the density $F$ satisfies
all three required lower bounds. By \eqref{eq:majorerror} the
error integral in \eqref{eq:twocosts} is
$O(u^{1-\varepsilon}\sqrt w\,H)$.

In the original row order, the adjusted denominators are
$CS,C\sqrt{wS},C\phi$. In the first row the factor $u$ in the
unadjusted denominator cancels against $z=u$. As $S\ge1$,
integration of \eqref{eq:rowmass} gives
\[
 \int_\R M_1(x)\dd x\lesssim A,\qquad
 \int_\R M_2(x)\dd x\lesssim B/w=H .
\]
In the third row $d(x)\le|x-n|$ for every $n\in Z$. Hence at $t=1$,
\[
 \phi(x,1)^{-2}p_{1/4}(x-n)^2
 \lesssim (1+|x-n|^{20})\e^{-2|x-n|^2}
 \lesssim \e^{-|x-n|^2}.
\]
It follows that $\int M_3\lesssim\#Z\le H$. The pointwise bound in
\eqref{eq:majorerror} supplies the common factor
$u^{1-\varepsilon}\sqrt w$ for all three integrals. This proves
\eqref{eq:major} by Proposition~\ref{pr:bridge}. Interchanging the input rows changes only the
sign of the determinant and replaces $v$ by $-v$. The density $F$
and hence $Z$ are unchanged under that interchange.
\end{proof}

\subsection{Simultaneous estimates and exponent margins}

\begin{theorem}[Simultaneous estimates for fixed coefficients]\label{th:static}
Suppose $0<a,b<1/2$ and $a+b<3/4$. Set
\begin{equation}\label{eq:margin}
 10\varepsilon=\min\{2a,2b,1-2a,1-2b,3/2-2a-2b\},
 \qquad \beta=1-2\varepsilon .
\end{equation}
Then $0<\varepsilon\le1/4$ and $\beta\ge1/2$. For any three
nonempty finite sets as above let $X=A^{2a}B^{2b}H^{1-2a-2b}$.
There is a set $Z\subseteq E_3$ depending only on the three sets,
with $2\#Z\ge H$, and a constant $K\ge0$ such that
\begin{equation}\label{eq:savings}
 \mathcal I(h)\le K\quad (|h|\le\one_Z),\qquad
 K\lambda^{-\varepsilon}\lesssim_{a,b} X,\qquad
 R\lambda^{2-\varepsilon}\le X .
\end{equation}
In addition, for every $F'\subseteq Z$,
\begin{equation}\label{eq:subsets}
 \mathcal I(h)\le C_\varepsilon R
        \left(\frac{\#F'}{R}\right)^\beta
            \quad\text{whenever } |h|\le\one_{F'} .
\end{equation}
All these estimates hold simultaneously for the input coefficients,
shifts and steps specified at the start of the section.
\end{theorem}
\begin{proof}
Whenever $H=R$, including ties, order the two input sets by cardinality
and take $Z$ from Lemma~\ref{lem:retained}. When $H<R$ take $Z=E_3$.
In either case the selection is independent of the coefficients.
For every nonempty $F'\subseteq Z$, use $F'$ as the prescribed third
support and retain the original $R$ as a common upper bound.
Proposition~\ref{prop:small} with the third row designated and
$\vartheta=\#F'/R$ gives \eqref{eq:subsets}. If $F'=\varnothing$,
the third row vanishes.

To prove \eqref{eq:savings}, suppose first that $R=A>H$.
Designate a row of minimum cardinality in \eqref{eq:small} and
take $K=C_\varepsilon R\lambda^{1-2\varepsilon}$. With $x=B/A$ and
$y=H/A$ we have $\lambda=\min(x,y)$ and
\[
 X/R=x^{2b}y^{1-2a-2b}.
\]
If $1-2a-2b\ge0$, replacing both bases by $\lambda$ gives
$X/R\ge\lambda^{1-2a}$. If $1-2a-2b<0$, then $y^{1-2a-2b}\ge1$
and $X/R\ge\lambda^{2b}$. In either case \eqref{eq:margin}
implies $X/R\ge\lambda^{1-10\varepsilon}$. This dominates both
$\lambda^{1-3\varepsilon}$ and $\lambda^{2-\varepsilon}$.
The case $R=B>H$ follows by interchanging $(A,a)$ and $(B,b)$.

Finally let $A\le B\le H=R$. We have $\lambda=u\le w\le1$, and
\eqref{eq:major} allows $K=C_\varepsilon R u^{1-\varepsilon}\sqrt w$.
We claim
\[
 X/R=u^{2a}w^{2b}\ge u^{1-10\varepsilon}\sqrt w .
\]
For $2b\le1/2$ this follows from $2a\le1-10\varepsilon$. Otherwise
$w^{2b-1/2}\ge u^{2b-1/2}$, and the claim follows from
$2a+2b-1/2\le1-10\varepsilon$. The claimed lower bound dominates
both $u^{1-2\varepsilon}\sqrt w$ and
$u^{3/2-10\varepsilon}\ge u^{2-\varepsilon}$. This proves
\eqref{eq:savings}. If $B\le A\le H$, interchange the two input
pairs as before.
\end{proof}
\section{Moving truncations on two translated grids}\label{sec:moving}
\shorthead{Moving truncations}

The third coefficient at each site may now have its own upper cutoff
in the radius. Ordering the sites by these cutoffs and estimating
maximal partial sums directly would introduce a dependence on the
number of sites. Instead we assign labels using the spatial density
of the sites at the scale of each cutoff. The sum of the labels will
be small enough to apply the subset estimate \eqref{eq:subsets}
to sites with large labels.

\begin{theorem}[Independent upper cutoffs]\label{th:moving}
Let $0<a,b<1/2$ and $a+b<3/4$. For finite nonempty sets
$E_1,E_2,E_3\subset\Z$ of cardinalities $A,B,H$, respectively, write
\[
 R=\max(A,B,H),\qquad \lambda=\frac{\min(A,B,H)}{R},\qquad
 X=A^{2a}B^{2b}H^{1-2a-2b}.
\]
Let $Z\subseteq E_3$ be the set of Theorem~\ref{th:static}, with
$2|Z|\ge H$. In \eqref{eq:pack} take $|f_i|\le\one_{E_i}$ for
$i=1,2$, $|v|\le1$ and $0<\tau\le1$. For all complex coefficients
$|h_j|\le1$ on $Z$ and all profiles of positive integers $(r_j)_{j\in Z}$,
\[
 \mathcal I\bigl((h_j\one_{\{s\le r_j\}})_{j\in Z}\bigr)
 \lesssim_{a,b} X .
\]
The coefficients are extended by zero off $Z$. The same set $Z$
works for all profiles, coefficients, shifts and steps.
\end{theorem}
Fix the coefficients, shift and step. The convention $s\le r_j$
only affects the value at the cutoff and hence is compatible with
taking right limits in the heat estimates. Write $y=(s,x,\xi)$ and use
the product of Lebesgue measures $\dd y=\dd s\dd x\dd\xi$ on
$Y=[1,\infty)\times\R\times(0,2\pi]$. Let $\Phi_j(y)$ be the
determinant with the single third-row coefficient $h_j$ at $j$.
Linearity in that row gives the pointwise identity
\[
 \Delta_{(u_jh_j)_j}(y)=\sum_{j\in Z}u_j\Phi_j(y),
\]
even for multipliers $u_j$ depending on $y$. For each $F\subseteq Z$
define
\[
 W(F)=\max_{\sigma\in\{-1,1\}^F}
       \int_Y\left|\sum_{j\in F}\sigma_j\Phi_j(y)\right|\dd y .
\]
Let $\varepsilon$ be as in \eqref{eq:margin} and
$\beta=1-2\varepsilon\ge1/2$. Applying Theorem~\ref{th:static}
with coefficients $\sigma_jh_j$ on $F$ and zero elsewhere gives
\begin{equation}\label{eq:move-static}
 W(F)\le K,\qquad W(F)\le C_\varepsilon R(|F|/R)^\beta ,
\end{equation}
where
\begin{equation}\label{eq:move-save}
 K\lambda^{-\varepsilon}\lesssim_{a,b}X,\qquad
 R\lambda^{2-\varepsilon}\le X .
\end{equation}
Lemma~\ref{le:move-prefix} converts the fixed-sign estimates into a bound
for an initial segment of labels whose endpoint can depend on $y$.

\subsection{Two translated grids}

Fix the profile and put
\[
 M=\max_{j\in Z}r_j,\qquad N=|Z|,\qquad
 D=4096/\lambda,\qquad c=D/12,\qquad \delta=\lambda^{160}.
\]
As $s$ decreases from infinity to one, site $j$ first contributes at
$s=r_j$. Group the arrivals into blocks $q=0,\ldots,M-1$ in decreasing
order of radius, with block $q$ corresponding to the radius $M-q$.
Thus $j$ arrives at the beginning of block $q_j=M-r_j$. At radius
$s\ge1$ we use all completed blocks, including the block at $s$ if
$s$ is an integer between $1$ and $M$. Their number is
\[
 T(s)=\max\{0,M+1-\lceil s\rceil\}.
\]
In particular
\begin{equation}\label{eq:move-arrive}
 q_j<T(s)\quad\Longleftrightarrow\quad
 \lceil s\rceil\le r_j\quad\Longleftrightarrow\quad s\le r_j .
\end{equation}
All sites with the same cutoff arrive together.

For integers $n\ge1$ put $w(n)=2^{\lfloor\log_2 n\rfloor}$. Then
\[
 w(n)\le n,\qquad n+1\le2w(n),\qquad
 w(m)\mid w(n)\quad(1\le m\le n).
\]
Assign to block $q$ the integer $n_q=\max\{1,M-q-1\}$. For each of
the two origins $z_0\in\{0,2^M D/3\}$, partition the line in
this block into cells
\[
 [\,z_0+Dw(n_q)z,\ z_0+Dw(n_q)(z+1)\,),\qquad z\in\Z .
\]
Each successive partition refines the preceding one, with equality
allowed. If $T(s)>0$, the last completed block has parameter
$m=n_{T(s)-1}=\max\{1,\lceil s\rceil-1\}$. Hence
\begin{equation}\label{eq:move-current}
 1\le m\le s\le m+1\le2w(m),\qquad
 m\le n_q\le M\quad(0\le q<T(s)).
\end{equation}

Let $\mathcal G_{z_0}$ consist of those $y$ for which $x$ is at
distance at least $cs$ from every cell boundary of the grid with
origin $z_0$ in all completed blocks. This is a measurable set
by the countably many boundary conditions. Both sets contain all
points with $T(s)=0$. For $T(s)>0$, take two boundaries from
different grids, possibly in different completed blocks. Their
difference divided by $Dw(m)$ is, up to sign, an integer minus
\[
 \frac{2^M}{3w(m)}=\frac{2^{M-\lfloor\log_2 m\rfloor}}{3}.
\]
The exponent is nonnegative and no power of two is divisible by
three. Thus the separation is at least $Dw(m)/3\ge Ds/6=2cs$.
Two such boundaries cannot both lie in $(x-cs,x+cs)$. We conclude
that $\mathcal G_0\cup\mathcal G_{2^M D/3}=Y$.
Figure~\ref{fig:grids} illustrates the separation.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.87cm,y=1cm,>=Stealth,font=\small]
\fill[brown!12] (5.7,-.24) rectangle (6.7,1.40);
\draw[printblue,thick] (-.35,1.13) -- (13.4,1.13);
\draw[teal,thick] (-.35,0) -- (13.4,0);
\foreach \xx in {0,3,6,9,12}{
 \draw[printblue,very thick] (\xx,.96)--(\xx,1.30);}
\foreach \xx in {1,4,7,10,13}{
 \draw[teal,very thick] (\xx,-.17)--(\xx,.17);}
\node[left,printblue] at (-.45,1.13) {Grid 1};
\node[left,teal] at (-.45,0) {Grid 2};
\draw[brown,densely dashed] (6.2,-.24)--(6.2,1.48) node[above] {$x$};
\fill[brown] (6.2,1.13) circle (1.4pt);
\fill[brown] (6.2,0) circle (1.4pt);
\draw[<->,printblue] (0,1.63)--node[above] {$D w(m)$}(3,1.63);
\draw[<->,teal] (9,.55)--(10,.55);
\draw[printblue!65,densely dotted] (9,.96)--(9,.48);
\draw[teal!65,densely dotted] (10,.17)--(10,.62);
\node[right,teal] at (10.1,.55) {$D w(m)/3$};
\draw[<->,brown] (5.7,-.45)--(6.7,-.45);
\node[right,brown] at (6.8,-.45) {$2cs$};
\end{tikzpicture}
\caption{The two grids in the last completed block, drawn for a shift of
one third of a cell. The shaded interval $(x-cs,x+cs)$ contains a
boundary of the first grid. It misses all boundaries of the second,
including those of its coarser completed blocks.}\label{fig:grids}
\end{figure}

\subsection{Releasing sites and assigning labels}

Fix one of the two grids. We shall divide the sites that have arrived
into a sparse set of waiting sites and a set of released sites.
The release rule gives both a local density bound for the waiting
sites and a bound on the total length of the cells used for releases.

Enumerate the $N$ sites of $Z$ in any fixed order. In each block,
after all arrivals, inspect the cells containing the enumerated
sites in that order. Thus there are $N$ inspections, with repetitions
of cells allowed. Write $e=qN+i$ for the inspection at position
$0\le i<N$ in block $q$, let $J_e$ be its cell and put $n(e)=n_q$.
A site is waiting if it has arrived and has yet to be released.
If the number of waiting sites in $J_e$ exceeds $\delta n(e)$,
release them all at inspection $e$. Otherwise leave them waiting.
Each site can be released only once.

Let $\mathcal E$ consist of the inspections at which a release occurs.
For $e\in\mathcal E$ let $G_e$ be the set of sites released at $e$.
Releases in the same cell at different times have separate indices.
The sets $G_e$ are disjoint, so
\begin{equation}\label{eq:move-batches}
 |G_e|>\delta n(e)\quad(e\in\mathcal E),\qquad
 \sum_{e\in\mathcal E}n(e)\le N/\delta .
\end{equation}
Set $e_j=e$ if $j\in G_e$ and $e_j=MN$ if $j$ is never released.
The completed inspections at radius $s$ have indices $e<L_s$,
where $L_s=NT(s)$. Since $q_jN\le e_j$, \eqref{eq:move-arrive}
gives the disjoint decomposition
\[
 \{j\in Z:s\le r_j\}=\mathcal R_s\sqcup\mathcal U_s,
 \qquad
 \begin{aligned}
  \mathcal R_s&=\{j\in Z:e_j<L_s\},\\
  \mathcal U_s&=\{j\in Z:q_jN<L_s\le e_j\}.
 \end{aligned}
\]
The two sets record the released and waiting sites, respectively.

\emph{Waiting sites.}
For each $j$, the radii with $j\in\mathcal U_s$ form an interval,
possibly empty, since $s\mapsto L_s$ is nonincreasing. If $T(s)>0$,
every cell of the last completed block contains at most $\delta m$
waiting sites. Indeed, every cell meeting $Z$ was inspected, and
immediately after its first inspection it had at most $\delta m$
waiting sites. No further sites arrived in that block.
By \eqref{eq:move-current} each cell has length $Dw(m)\ge s$.
Thus every interval $[z,z+s)$ meets at most two cells and contains
at most $2\delta m\le2\delta s$ waiting sites. If $T(s)=0$ there
are none.

The coefficient $h_j\one_{\{j\in\mathcal U_s\}}$ has variation at
most two in heat time. Taking right limits at the finitely many
block boundaries preserves this bound and changes neither the
integral nor the counting hypothesis for almost every radius.
Lemma~\ref{le:thin} gives
\begin{equation}\label{eq:move-wait}
 \int_Y\left|\sum_{j\in\mathcal U_s}\Phi_j(y)\right|\dd y
 \lesssim R\delta^{1/80}.
\end{equation}
We apply the lemma on all of $Y$ before restricting to
$\mathcal G_{z_0}$. In this way the interval at each site is
independent of the spatial variable.

\emph{Released sites.}
Label $j$ by the number of earlier release cells containing it and
compare this label with the number of completed release cells
containing $x$. More precisely, set
\[
 \nu_j=\#\{e\in\mathcal E:e<e_j,\ j\in J_e\},\qquad
 d(s,x)=\#\{e\in\mathcal E:e<L_s,\ x\in J_e\}.
\]
The label counts releases even before the arrival of $j$.
It is fixed throughout the integration, whereas the threshold $d$
is a measurable function of $(s,x)$. If $j$ and $x$ belong to
exactly the same completed release cells, then
\begin{equation}\label{eq:move-agree49}
 j\in\mathcal R_s\quad\Longleftrightarrow\quad \nu_j<d(s,x).
\end{equation}
Indeed $d(s,x)$ then counts the completed release cells containing
$j$. If $e_j\ge L_s$, all these cells contribute to $\nu_j$.
If $e_j<L_s$, the completed cells include all $\nu_j$ earlier ones
and the cell at $e_j$ itself.

Since an interval of length $Dw(n(e))$ contains at most
$Dw(n(e))+1\le2Dn(e)$ integers, double counting and
\eqref{eq:move-batches} give
\begin{equation}\label{eq:move-depth}
 \sum_{j\in Z}\nu_j
 =\sum_{e\in\mathcal E}\#\{j\in Z\cap J_e:e<e_j\}
 \le 2DN/\delta .
\end{equation}
To use this bound, choose the least integer $k\ge0$ for which
$2D\le4^k\delta^2$. Then $\sum_{j\in Z}\nu_j\le4^k\delta R$.
Partition $Z$ according to
\[
 F_*=\{j\in Z:\nu_j<4^k\},\qquad
 F_i=\{j\in Z:4^{k+i}\le\nu_j<4^{k+i+1}\}\quad(i\ge0).
\]
Each $F_i$ has at most $\delta R\,4^{-i}$ sites. From
\eqref{eq:move-static} and $\beta\ge1/2$ we obtain
\[
 W(F_*)\le K,\qquad W(F_i)\le C_\varepsilon R\delta^\beta 2^{-i}.
\]
Apply Lemma~\ref{le:move-prefix} with $\ell=2k$ on $F_*$ and
$\ell=2(k+i+1)$ on $F_i$. In each application the threshold
$d(s,x)$ may be replaced by $\min(d(s,x),2^\ell)$ without
changing the selected sites. The triangle inequality gives
\begin{equation}\label{eq:move-prefix}
 \int_Y\left|\sum_{\substack{j\in Z\\ \nu_j<d(s,x)}}\Phi_j(y)\right|\dd y
 \le (2k+1)K+(4k+10)C_\varepsilon R\delta^\beta .
\end{equation}
Here only finitely many $F_i$ are nonempty, and
$\sum_{i\ge0}(2k+2i+3)2^{-i}=4k+10$.

\subsection{The error at cell boundaries}

Say that $j$ and $x$ cross $J_e$ if exactly one of them lies in
that cell. By \eqref{eq:move-agree49}, the two sums can differ
only at sites involved in such a crossing. Thus
\[
 \left|\sum_{j\in\mathcal R_s}\Phi_j(y)
       -\sum_{\nu_j<d(s,x)}\Phi_j(y)\right|
 \le \sum_{\substack{e\in\mathcal E\\ e<L_s}}
      \ \sum_{\substack{j\in Z\\ j,x\ \mathrm{cross}\ J_e}}|\Phi_j(y)|.
\]
For $y\in\mathcal G_{z_0}$ and a crossing on the right, some
endpoint $u$ of $J_e$ lies between $x$ and $j$, possibly equal to $j$.
We have
\begin{equation}\label{eq:move-cross}
 |x-j|\ge |x-u|\ge cs,\qquad
 (x-u)^2+(j-u)^2\le (x-j)^2,\qquad s\le2n(e).
\end{equation}
The first two inequalities follow from the grid condition and
$|x-j|=|x-u|+|j-u|$. For the last, use $s\le m+1\le2n(e)$
by \eqref{eq:move-current}.

\begin{lemma}[Decay away from the output site]\label{le:move-atom}
For $s\ge1$ and $|x-j|\ge s$,
\[
 \int_0^{2\pi}|\Phi_j(s,x,\xi)|\dd\xi
 \lesssim s^{-2}\exp\left(-\frac{(x-j)^2}{4s^2}\right)
\]
uniformly in the step, the shifts and the supports.
\end{lemma}
\begin{proof}
For each $\gamma>0$ we have
\begin{equation}\label{eq:move-lattice}
 \sum_{i\in\Z}\e^{-\gamma(i-z)^2/s^2}
 \lesssim_\gamma s\qquad(z\in\R,\ s\ge1).
\end{equation}
Indeed there are at most $2(s+1)$ integers in
$ms\le|i-z|<(m+1)s$ for each integer $m\ge0$, and
$\sum_{m\ge0}\e^{-\gamma m^2}$ converges. Let $P$ be any entry
in the first two rows of \eqref{eq:pack}, with input $f$ and
spatial center $z$. Orthogonality gives
\[
 \int_0^{2\pi}|P|^2\dd\xi
 =\frac{1}{2s^2}\sum_i |f(i)|^2\e^{-(i-z)^2/(2s^2)}
 \lesssim s^{-1}.
\]
Each entry of the third row has modulus bounded by
\[
 \frac{1}{\sqrt{\pi}\,s}
    \exp\left(-\frac{(j-x-s\theta)^2}{s^2}\right),
 \qquad |\theta|\le\tau/2\le1/2.
\]
Since $|x-j|\ge s$, we have $|j-x-s\theta|\ge|x-j|/2$.
Expand the determinant and use Cauchy--Schwarz in $\xi$ on the
first two factors in each of its six terms.
\end{proof}

The crossing condition and $\mathcal G_{z_0}$ are independent of
$\xi$. As $c\ge1$, we may first integrate in $\xi$ by
Lemma~\ref{le:move-atom} and then apply \eqref{eq:move-cross}
to split the decay between the two distances to $u$,
\[
 \e^{-(x-j)^2/(4s^2)}
 \le \e^{-c^2/8}\,
     \e^{-(x-u)^2/(8s^2)}\e^{-(j-u)^2/(8s^2)} .
\]
Sum over the two possible endpoints of each release cell. Enlarging
the spatial domain to $\R$ and the site set to $\Z$, we obtain for
one endpoint of one cell the bound
\begin{align*}
 &C \e^{-c^2/8}\int_1^{2n(e)} \frac{1}{s^2}
   \left(\int_\R \e^{-(x-u)^2/(8s^2)}\dd x\right)
   \left(\sum_{j\in\Z}\e^{-(j-u)^2/(8s^2)}\right)\dd s \\
 &\qquad\lesssim \e^{-c^2/8} n(e).
\end{align*}
The integral in $x$ and the sum over $j$ are both $O(s)$ by scaling
and \eqref{eq:move-lattice}, respectively. All terms are
nonnegative. Summing over releases by \eqref{eq:move-batches} gives
\begin{equation}\label{eq:move-error}
 \int_{\mathcal G_{z_0}}
 \left|\sum_{j\in\mathcal R_s}\Phi_j(y)
       -\sum_{\nu_j<d(s,x)}\Phi_j(y)\right|\dd y
 \lesssim R\delta^{-1}\e^{-c^2/8}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:moving}]
On each $\mathcal G_{z_0}$ decompose the determinant into the
waiting and released terms for that grid. Since the two regions
cover $Y$, adding \eqref{eq:move-wait}, \eqref{eq:move-prefix}
and \eqref{eq:move-error} for both origins gives
\[
 \mathcal I\bigl((h_j\one_{\{s\le r_j\}})_{j\in Z}\bigr)
 \lesssim_\varepsilon (k+1)(K+R\delta^\beta)
     +R\delta^{1/80}+R\delta^{-1}\e^{-c^2/8}.
\]
Our choices give
\[
 k=\left\lceil\log_4(8192\lambda^{-321})\right\rceil,\qquad
 k+1\lesssim 1+\log(1/\lambda)\lesssim_\varepsilon\lambda^{-\varepsilon}.
\]
Also $\delta^{1/80}=\lambda^2$ and $\delta^\beta\le\lambda^2$.
Since $\log(1/\lambda)\le\lambda^{-2}$ for $0<\lambda\le1$,
\[
 c^2/8=4096^2/(1152\lambda^2)\ge162\log(1/\lambda),
 \qquad \e^{-c^2/8}\le\lambda^2\delta .
\]
Thus the integral is bounded by a constant depending only on
$\varepsilon$ times $K\lambda^{-\varepsilon}+R\lambda^{2-\varepsilon}$.
Apply \eqref{eq:move-save} to finish the proof.
\end{proof}
\section{Recovery of sharp truncations}\label{sec:gauss}
\shorthead{Sharp truncations}

Fix the sets and exponents of Theorem~\ref{th:sharp}, and write
$X=A^{2a}B^{2b}H^{1-2a-2b}$. We apply Theorem~\ref{th:moving}
to $E_2,E_1,E_3$ and $b,a$. This leaves $X$ unchanged and fixes a
set $Z\subseteq E_3$ with $2|Z|\ge H$ before any coefficients or
radii are chosen.

The signed integral of the determinant will give an odd difference
of Gaussians. Taking one further difference in the shift gives an
even kernel. Its integral controls a positive Gaussian average,
which in turn bounds the error in replacing the odd integral by
a sharp truncation.

\subsection{Integration at a fixed midpoint}

Take arbitrary $|u|\le\one_{E_1}$, $|v|\le\one_{E_2}$ and put
$w_{jk}=u(j-k)v(j+k)$. We take $f_1=v$, $f_2=u$ so that the
positive lag occurs in the second input of $w_{jk}$.
To distinguish the shift
parameter in \eqref{eq:pack} from the second sequence $v$, we
denote the three shifts by $\zeta,-\zeta,0$. With $G(z)=\exp(-z^2/2)$ let
\[
 d_\tau(z)=2[G(z-\tau/2)-G(z+\tau/2)]-G(z-\tau)+G(z+\tau).
\]
For third-row coefficients supported on $Z$ we claim the exact identity
\begin{equation}\label{eq:readout}
 \int_\R\int_0^{2\pi}\Delta_h(s,x,\xi)\dd\xi\dd x
 =-\frac1{\sqrt6\,s^2}\sum_{j\in Z}h_j(s)
      \sum_{k\in\Z}w_{jk}\,d_\tau(k/s-\zeta).
\end{equation}
Indeed, a term in the finite expansion of the determinant has
angular frequency $-n_1-n_2+2n_3$. Integration in $\xi$ leaves
precisely $(n_1,n_2,n_3)=(j+k,j-k,j)$, with a factor $2\pi$.
Put $y=(x-j)/s$ and $z=k/s-\zeta$. For a permutation $(b_1,b_2,b_3)$
of $(-\tau,0,\tau)$, the exponent of the Gaussian product is $-1/4$
times
\[
 (y-z+b_1)^2+(y+z+b_2)^2+(-2y+b_3)^2
 =6(y-b_3/2)^2+2(z-(b_1-b_2)/2)^2 .
\]
The three Gaussian prefactors have product $2/(4\pi s^2)^{3/2}$.
Integration in $x$ contributes $s\sqrt{2\pi/3}$ from the first
square. Together with $2\pi$ this gives $1/(\sqrt6\,s^2)$.
The even permutations contribute $2G(z+\tau/2)+G(z-\tau)$ and
the odd permutations subtract $2G(z-\tau/2)+G(z+\tau)$, giving
$-d_\tau(z)$.

For a continuous kernel $K$ and real $r,t\ge1$ write
\[
 I_K(r,t;k)=\int_r^t K(k/s)\,\frac{\dd s}{s^2},\qquad
 L_\zeta(z)=d_\tau(z-\zeta).
\]
The integral is oriented, so $r$ and $t$ can occur in either order.
For any two positive integer profiles $r,t$ on $Z$, put
\[
 D_j=\sum_k w_{jk}I_{L_\zeta}(r_j,t_j;k),\qquad
 h_j=\begin{cases}\overline{D_j}/|D_j|&D_j\ne0,\\0&D_j=0.\end{cases}
\]
These phases may depend on both endpoints, but are independent of $s$.
For a profile $p$ put $h^p_j(s)=h_j\one_{\{s\le p_j\}}$.
Integrating \eqref{eq:readout} twice with the same phases and
subtracting gives
\[
 \int_1^\infty\int_\R\int_0^{2\pi}
      (\Delta_{h^t}-\Delta_{h^r})\dd\xi\dd x\dd s
 =-\frac{1}{\sqrt6}\sum_{j\in Z}h_jD_j
 =-\frac{1}{\sqrt6}\sum_{j\in Z}|D_j|.
\]
Both integrals converge absolutely by Theorem~\ref{th:moving}.
Bounding the modulus of the left side by
$\mathcal I(h^t)+\mathcal I(h^r)$ yields
\begin{equation}\label{gauss:form}
 \sum_{j\in Z}\left|\sum_k w_{jk} I_{L_\zeta}(r_j,t_j;k)\right|
 \lesssim_{a,b} X,\qquad |\zeta|\le1,\quad 0<\tau\le1 .
\end{equation}
The estimate also holds with $|w_{jk}|$ in place of $w_{jk}$ by
using $|u|,|v|$ as inputs. In particular the same $Z$ works for
both choices, for every pair of endpoint profiles.

\subsection{Two kernels at a fixed step}

We now use $h$ for the scalar step $10^{-18}$ and take $\tau=2h$.
Define
\[
 \delta_\ell f(z)=\frac{f(z+\ell)-f(z-\ell)}{2\ell},
 \qquad \mathcal T=\delta_h\delta_{h/2}\delta_{h/2}.
\]
Let $F(z)=\int_0^z G(y)\dd y$, $P=\mathcal T F$, $Q=\delta_h P$
and $c=-P(0)$. Lemma~\ref{gauss:near} gives $c\ge1/2$. Write
\[
 K_3=P'/c,\quad K_4=Q'/c,\quad
 W_3=G''',\quad W_4=G^{(4)},\quad \kappa=2h^3c .
\]
The pair $K_3,W_3$ is odd and the pair $K_4,W_4$ is even.
Expanding the differences gives
\begin{equation}\label{gauss:diff}
 K_3(z)=\frac{d_{2h}(z)}{\kappa},\qquad
 K_4(z)=\frac{d_{2h}(z+h)-d_{2h}(z-h)}{2h\kappa}.
\end{equation}
We compare their integrals by evaluating primitives at the two
endpoints. For $k\ne0$ and $\phi$ continuously differentiable,
the substitution $z=k/s$ gives
\begin{equation}\label{gauss:primitive}
 I_{\phi'}(r,t;k)=\frac{\phi(k/r)-\phi(k/t)}{k}.
\end{equation}
The normalization $P(0)/c=-1=G''(0)$ makes the primitive error
vanish at the origin. This is essential when $|k|/r$ is small.
Write $\varpi(R,k)=G(k/R)/R$ for $R>0$.

By Lemma~\ref{gauss:near} the error in replacing $K_m$ by $W_m$
in $I_{K_m}(r,t;k)$ is at most
$\tfrac14(\varpi(2r,k)+\varpi(2t,k))$ for $m=3,4$. In particular
the error depends on the two endpoint scales.

By \eqref{gauss:diff}, the three shifts $0,-h,h$ in \eqref{gauss:form}
give bounds $M_3,M_4\lesssim_{a,b}X$ such that
\begin{align*}
 \sum_{j\in Z}\left|\sum_k w_{jk}I_{K_3}(r_j,t_j;k)\right|&\le M_3,\\
 \sum_{j\in Z}\left|\sum_k |w_{jk}|I_{K_4}(r_j,t_j;k)\right|&\le M_4
\end{align*}
for all positive integer profiles $r,t$. Indeed, if the right side of
\eqref{gauss:form} is $C_{a,b}X$, we may take
$M_3=C_{a,b}X/\kappa$ and $M_4=C_{a,b}X/(h\kappa)$.
All factors involving $h$ are absolute.

\subsection{Positive averages and signed truncations}

For a positive integer profile $r$ on $Z$, define
\[
 \mathcal P(r)=\sum_{j\in Z}\sum_{k\in\Z}|w_{jk}|\varpi(r_j,k),
 \qquad \mathcal P_*=\sup_r\mathcal P(r).
\]
This supremum is finite since only finitely many products are nonzero
and $0\le\varpi(r,k)\le1$ for $r\ge1$.

\emph{The positive average.}
Since $G'''(z)=(3z-z^3)G(z)$, \eqref{gauss:primitive} gives
\[
 I_{W_4}(r,t;k)=
 (3-(k/r)^2)\varpi(r,k)-(3-(k/t)^2)\varpi(t,k).
\]
At $k=0$ both sides equal $3/r-3/t$. For real $x$ we have
$x^2G(x)\le G(x/2)$ since $\max_{z\ge0}z\e^{-3z/8}=8/(3\e)<1$.
Together with Lemma~\ref{gauss:near} this gives
\begin{equation}\label{eq:even}
 3\varpi(r,k)\le I_{K_4}(r,t;k)+\tfrac94\varpi(2r,k)+\tfrac{13}{4t}.
\end{equation}
Indeed, the quadratic term at $r$ is at most $2\varpi(2r,k)$ and
the error there is at most $\varpi(2r,k)/4$. The terms at $t$
contribute at most $3/t+1/(8t)$. This calculation includes the
diagonal $k=0$, where the product may be nonzero if the supports
overlap.

Apply \eqref{eq:even} at $r_j$ with the same terminal integer $t$
at every site. Multiply by $|w_{jk}|$ and sum over $k$, then bound
the sum involving $I_{K_4}$ by its modulus at each $j$. This gives
\[
 3\mathcal P(r)\le M_4+\tfrac94\mathcal P(2r)
              +\frac{13}{4t}\sum_{j\in Z}\sum_k|w_{jk}|.
\]
Let $t\to\infty$ and then take the supremum over $r$. Since $2r$
is an admissible profile, we obtain
\begin{equation}\label{eq:absorb}
 3\mathcal P_*\le M_4+\tfrac94\mathcal P_*,
 \qquad \mathcal P_*\le\tfrac43 M_4 .
\end{equation}
For $|k|\le d$ we have $\varpi(d,k)\ge\e^{-1/2}/d$. Consequently
\[
 \sum_{j\in Z}\mathsf P(u,v)(j)
 =\sup_r\sum_{j\in Z}\frac{1}{2r_j+1}
                  \sum_{|k|\le r_j}|w_{jk}|
 \le\e^{1/2}\mathcal P_* .
\]
The equality holds because $Z$ is finite and the radii can be
chosen independently to approximate each supremum arbitrarily
closely.

\emph{The signed truncation.}
Let $d\ge1$ be an integer and $k\in\Z$. Set $q_d(0)=0$ and
$q_d(k)=\one_{\{0<|k|\le d\}}/k$ for $k\ne0$. We claim that
\begin{equation}\label{eq:odd}
 |q_d(k)-I_{K_3}(1,d;k)|\lesssim\varpi(2,k)+\varpi(2d,k).
\end{equation}
At zero both odd expressions vanish. For $k\ne0$ we have
\[
 I_{W_3}(1,d;k)=\frac{G''(k)-G''(k/d)}{k},\qquad
 G''(x)=(x^2-1)G(x).
\]
The bound $|G''(x)|\le2G(x/2)$ and $|k|\ge1$ give
$|G''(k)|/|k|\lesssim G(k/2)$.
If $1\le|k|\le d$, Taylor's theorem at zero with $G'''(0)=0$
gives $|G''(k/d)+1|\lesssim(k/d)^2$. After division by $|k|$
the error is at most $C/d$, controlled by
$\varpi(2d,k)\ge\e^{-1/8}/(2d)$. For $|k|>d$, use
$|G''(k/d)|\lesssim G(k/(2d))$ and $|k|^{-1}\le d^{-1}$.
These bounds prove \eqref{eq:odd} with $W_3$ in place of $K_3$.
Lemma~\ref{gauss:near} gives the claim.

\begin{proof}[Completion of the proof of Theorem~\ref{th:sharp}]
For any profile $d$, sum against $w_{jk}$, taking absolute values
term by term only in the difference estimated in \eqref{eq:odd}.
We obtain
\[
 \sum_{j\in Z}\left|\sum_k w_{jk}q_{d_j}(k)\right|
 \le M_3+C\big(\mathcal P(\mathbf 2)+\mathcal P(2d)\big)
 \lesssim_{a,b}X,
\]
where $\mathbf 2$ is the constant profile of value two and the
last estimate follows from \eqref{eq:absorb}. Choose a maximizing
radius for each site, possible since the lag sets are finite.
With $q_0=0$, the kernel of the signed sum over $r\le|k|\le d$
is $q_d-q_{r-1}$. Thus the maximal signed truncation is bounded
pointwise by twice the maximal modulus of a prefix sum. Adding the
positive estimate proves \eqref{eq:restricted} for the set $Z$
fixed at the start of the section.
\end{proof}

\appendix
\section{Finite summation estimates}\label{app:finite}\shorthead{Finite summation}
The first two lemmas give the operator sum and the interpolation
inequality used in Section~\ref{sec:sum}.

\begin{lemma}[Cotlar--Stein]\label{le:cotlar}
Let $T_j$, $j\in J\subset\Z$, be a finite family of bounded operators
on a Hilbert space. Suppose $\gamma$ is nonnegative, even and summable
on $\Z$, with
$\max(\|T_jT_l^*\|,\|T_j^*T_l\|)\le\gamma(j-l)^2$ for $j,l\in J$.
Then $\|\sum_{j\in J}T_j\|\le\sum_h\gamma(h)$.
\end{lemma}
\begin{proof}
Put $T=\sum_{j\in J}T_j$. Expand $(T^*T)^n$ into words of length $2n$.
Bound a word by pairing consecutive factors starting at position one.
Bound it again by starting at position two, leaving the two outside
factors, each of norm at most $\gamma(0)$. The geometric mean is
$\gamma(0)\prod_{a=1}^{2n-1}\gamma(j_a-j_{a+1})$. Summing from the
last index inwards gives
\[
 \|T\|^{2n}=\|(T^*T)^n\|
 \le |J|\gamma(0)\Big(\sum_h\gamma(h)\Big)^{2n-1}.
\]
Take $2n$-th roots and let $n$ tend to infinity for this finite family.
\end{proof}

\begin{lemma}[Finite characters]\label{le:characters}
Let $S$ be finite, $n_i\in\Z$ for $i\in S$, and choose a positive
integer $N$ greater than every $|n_i-n_j|$. Put
$\chi_\omega(k)=e(\omega k/N)$ for $0\le\omega<N$. For $a>0$ and
complex numbers $b_i$, define
\[
 X=\sum_{i\in S}|b_i|2^{-a n_i},\qquad
 Y=\frac1N\sum_{\omega=0}^{N-1}
     \left|\sum_{i\in S} b_i 2^{n_i}\chi_\omega(n_i)\right|.
\]
Then
\begin{equation}\label{eq:characters}
 \left|\sum_{i\in S}b_i\right|
   \le (2^a+2)X^{1/(1+a)}Y^{a/(1+a)} .
\end{equation}
\end{lemma}
\begin{proof}
Write $b(k)=\sum_{n_i=k}b_i$. Multiplying the inner sum defining $Y$
by $\chi_\omega(-k)$ and averaging in $\omega$ gives $2^k b(k)$
whenever $k$ occurs. Indeed, the average of a nontrivial character
is zero and distinct labels remain distinct modulo $N$. Thus
$|b(k)|\le 2^{-k}Y$. For any $J\in\Z$, split at $k=J$ to get
\[
 \left|\sum_i b_i\right|
 \le \sum_{n_i<J}|b_i|+\sum_{k\ge J}|b(k)|
 \le 2^{aJ}X+2^{1-J}Y .
\]
When $XY>0$ take $J=\lceil\log_2(Y/X)/(1+a)\rceil$.
If $X=0$ every $b_i$ vanishes. If $Y=0$ every grouped coefficient
$b(k)$ vanishes. This also covers the empty sum.
\end{proof}

For the truncations of Section~\ref{sec:moving}, the order of
summation is determined by integer labels. The following lemma
bounds the loss caused by a variable last label.

\begin{lemma}[Maximal partial sums by labels]\label{le:move-prefix}
Let $(\Phi_j)_{j\in F}$ be a finite family in $L^1(Y)$ and let
$W(F)$ be the largest $L^1$ norm of a sum of these functions with
coefficients in $\{-1,1\}$. For integers $\ell\ge0$ and
$0\le\nu_j<2^\ell$, one has
\[
 \int_Y\max_{0\le d\le 2^\ell}
       \left|\sum_{\substack{j\in F\\ \nu_j<d}}\Phi_j(y)\right|\dd y
 \le (\ell+1)W(F),
\]
where $d$ ranges over integers. Repeated labels are allowed.
\end{lemma}
\begin{proof}
For $0\le q\le\ell$ let $\mathcal D_q$ partition $[0,2^\ell)$
into half-open dyadic intervals of length $2^q$. Set
$P_I(y)=\sum_{j\in F,\,\nu_j\in I}\Phi_j(y)$. With independent
symmetric random signs $\zeta_I$ for $I\in\mathcal D_q$, we have
\[
 P_I(y)=\mathbb E\left[\zeta_I
                 \sum_{J\in\mathcal D_q}\zeta_J P_J(y)\right].
\]
It follows that
\[
 \max_{I\in\mathcal D_q}|P_I(y)|
 \le\mathbb E\left|\sum_{J\in\mathcal D_q}\zeta_J P_J(y)\right|.
\]
The integral of the right side is at most $W(F)$, since each
realization assigns one sign to every $j\in F$.

The binary expansion of $d$ partitions $[0,d)$ into at most one
interval from each $\mathcal D_q$. Indeed, place the intervals
in order of decreasing length, starting at zero. The sum of the
preceding lengths is a multiple of each new length. This includes
the empty interval for $d=0$ and the whole interval for $d=2^\ell$.
The triangle inequality now bounds the desired maximum by the sum
of the $\ell+1$ maxima just estimated.
\end{proof}
\section{Auxiliary analytic estimates}\label{app:analytic}
\shorthead{Auxiliary estimates}
The first lemma supplies a neighborhood of the real segment on
which the normalized packets of Section~\ref{sec:local} remain
bounded. The second is the heat inequality used for each speed
in Section~\ref{sec:static}.

\begin{lemma}[Continuation near a segment]\label{loc:slit}
Let $I=[-3,3]$ and $T\ge1$. Suppose $g$ is entire, $|g|\le1$ on
$I$ and $|g|\le \e^T$ on $|z|\le4$. Then
\[
 |g(z)|\le \e^6\qquad\text{if}\qquad
 \operatorname{dist}(z,I)\le\rho:=\frac1{2T^2}.
\]
\end{lemma}
\begin{proof}
Let $J(w)=3(w+w^{-1})/2$ and $k=\lceil2T\rceil$. On $|w|=1$ the
image $J(w)$ lies in $I$. On $|w|=2$ we have $|J(w)|\le15/4$ and
$|w|^k\ge \e^T$. The maximum modulus principle applied to
$g(J(w))/w^k$ on the annulus $1\le|w|\le2$ gives
$|g(J(w))|\le|w|^k$ throughout the annulus.

For $\operatorname{dist}(z,I)\le\rho$, choose a root of $J(w)=z$
with $r_0=|w|\ge1$, possible since the two roots have product one.
Comparing $z$ with a nearest point of $I$ gives
$|z-3|+|z+3|\le6+2\rho$. The identities
$w(J(w)\pm3)=3(w\pm1)^2/2$ then yield
\[
 3(r_0^2+1)=r_0(|z-3|+|z+3|)\le r_0(6+T^{-2}).
\]
Hence $3(r_0-1)^2\le r_0/T^2$, which implies $r_0\le2$ and
then $r_0\le1+2/T$. Thus $|g(z)|\le r_0^k\le \e^{2k/T}\le \e^6$.
\end{proof}

\begin{lemma}[Entropy at one heat speed]\label{lem:speed}
Let $F$ be a bounded, compactly supported, nonnegative density on
$\R$ and $Z_\ell=p_{\ell t}*F$, where $p_t(x)=(4\pi t)^{-1/2}\e^{-x^2/(4t)}$.
Let $\Psi$ be a nonnegative, increasing convex function on $[0,\infty)$,
twice continuously differentiable on $(0,\infty)$, with $\Psi(0)=0$.
If $F$ has positive mass, then for every $\ell>0$,
\[
 \int_1^\infty\int_\R
       \Psi''(Z_\ell)|\partial_x Z_\ell|^2\dd x\dd t
 \le \frac1\ell\int_\R\Psi(Z_\ell(x,1))\dd x .
\]
\end{lemma}
\begin{proof}
For fixed $\ell$ the function $Z=Z_\ell$ is smooth and positive.
Its initial entropy is finite since convexity gives
$\Psi(y)\le y\Psi(\|F\|_\infty)/\|F\|_\infty$ on the range
$0\le y\le\|F\|_\infty$. The heat equation yields
\[
 \partial_t\Psi(Z)
 =\ell\,\partial_x\big(\Psi'(Z)Z_x\big)
      -\ell\,\Psi''(Z)|Z_x|^2 .
\]
Integrate on $[-N,N]\times[1,T]$, where $[-N,N]$ contains the support
of $F$. The sign of the derivative of each translated Gaussian gives
$Z_x(N,t)\le0\le Z_x(-N,t)$. As $\Psi'\ge0$, the boundary flux
is nonpositive. Discard the terminal entropy and let $N,T$ increase
to infinity by monotone convergence.
\end{proof}

The last estimate compares the finite differences of the Gaussian
with its derivatives. We retain the notation of
Section~\ref{sec:gauss}, in particular $G(z)=\e^{-z^2/2}$ and
$h=10^{-18}$.

\begin{lemma}[Endpoint errors]\label{gauss:near}
We have $c\ge1/2$
and $|K_4(0)-3|\le1/32$. For real $r,t\ge1$, $k\in\R$ and
$m\in\{3,4\}$,
\[
 |I_{K_m}(r,t;k)-I_{W_m}(r,t;k)|
 \le \tfrac14\big(\varpi(2r,k)+\varpi(2t,k)\big).
\]
\end{lemma}
\begin{proof}
Each centered difference averages a derivative on a symmetric
interval. Thus $P,Q,P',Q'$ are averages of $G'',G''',G''',G^{(4)}$,
respectively, at points within $3h$ of the argument.
For $2\le m\le5$ and $|y-z|\le1$,
\[
 |G^{(m)}(y)|\le 10^6 G(z/2).
\]
Indeed the polynomials multiplying $G$ have degree at most five
and absolute coefficient sum at most $26$, the last being
$-15y+10y^3-y^5$. Each polynomial is bounded in modulus by
$26(1+y^2)^3$. The inequalities $1+y^2\le16\exp(y^2/16)$ and
$z^2\le2+2y^2$ give
\[
 (1+y^2)^3G(y)\le4096\exp(-5y^2/16)\le12288G(z/2).
\]
By the mean value theorem each average differs from its central
value by at most $3h\,10^6G(z/2)$. In particular
$|c-1|\le3h\,10^6$ since $G''(0)=-1$, so $c\ge1/2$.
After division of each average by $c$, the error is at most
\[
 2(3h\,10^6)(1+10^6)G(z/2)\le G(z/2)/32.
\]
Taking $Q'$ at zero gives the asserted estimate for $K_4(0)$.

Both $P/c-G''$ and $Q/c-G'''$ vanish at zero, the first by
normalization and the second by oddness. On $[0,1]$ their derivatives
are bounded by $1/32$ in modulus, and $G(z/2)\ge7/8$ there.
Combining the mean value theorem on this interval with the preceding
estimate for $z\ge1$ and using parity, we get
\[
 \max\{|P(z)/c-G''(z)|,|Q(z)/c-G'''(z)|\}
 \le |z|G(z/2)/8\qquad(z\in\R).
\]
For $k\ne0$ apply \eqref{gauss:primitive}. The error at the first
endpoint is at most $G(k/(2r))/(8r)=\varpi(2r,k)/4$, and likewise
at the second. For fixed endpoints the integrands are continuous
on the compact set $|k|\le1$, $\min(r,t)\le s\le\max(r,t)$.
The inequality therefore holds also at $k=0$ by continuity.
\end{proof}

\section*{Formal verification and computational assistance}
\shorthead{References}
The Lean~4 formalization includes the fixed-graph estimate
(Theorem~\ref{th:sel}), the common-subset estimate
(Theorem~\ref{th:sharp}) and the bound for independent upper cutoffs
(Theorem~\ref{th:moving}). The corresponding declarations in the
namespace \id{BHC.Audit48} are \id{window}, \id{sharp_maximal} and
\id{complex_moving}. The formal proof passes through an asymmetric truncation
at an intermediate step. Corollary~\ref{cor:pv} and the Wigner
applications in Section~\ref{sec:wigner} are proved analytically
and lie outside the formalization.

Generative AI was used in developing the proofs, preparing the text
and constructing the formalization.

\end{document}